\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,xcolor,tikz}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={The Typical Number of Nash Equilibria in Gaussian Bimatrix Games},pdfauthor={Tohid Atashbar}]{hyperref}
\DeclareTextCommandDefault{\textasteriskcentered}{\ensuremath{*}}
\DeclareTextCommandDefault{\textbullet}{\ensuremath{\bullet}}
\newcommand{\paperversion}{1.5}
\newcommand{\paperdate}{18 December 2026}
\newcommand{\repourl}{https://github.com/tatashbar/typical-number-nash-equilibria-gaussian-games}
\newif\ifcheckedproof
\checkedprooftrue
\newcommand{\proofverb}{\ifcheckedproof give\else propose\fi}
\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\ \nolinkurl{#1}}}
\allowdisplaybreaks[2]
\title{The Typical Number of Nash Equilibria\\ in Gaussian Bimatrix Games}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version \paperversion, \paperdate}
\begin{document}
\maketitle
\begin{abstract}\lefthyphenmin=2 \righthyphenmin=3
Let $N_n$ count all Nash equilibria of a two-player game with $n$ actions per player and independent standard Gaussian payoffs. The expected count grows at rate $0.281644\ldots$ per action. We \proofverb{} a computer-assisted proof that $n^{-1}\log N_n$ converges to a deterministic constant in $(0.27724911574,0.27724911592)$. Three Gaussian integral equations specify the constant. For an equilibrium drawn uniformly after the game is sampled, the analysis also gives a limiting distribution of strategy weights and scores. The implied support fraction is $0.303506\ldots$, compared with $0.315916$ for the expected count. These values agree with earlier predictions from statistical mechanics. The argument prescribes two projections of each payoff matrix, proves a one-way transfer of high-probability events, and counts exact equilibria in the resulting conditional model. A Gaussian rotation turns a correlation estimate into a high-probability lower bound. A four-variable inequality gives the matching upper bound. We also derive moment bounds for the logarithm and a smoothing result. In the companion text ``Finite-Variance \mbox{Universality} for the Typical Number of Nash Equilibria'' (version 1.3, doi:\doi{10.5281/zenodo.25362771}) we prove, for independent payoffs from any absolutely continuous law of mean zero and variance one, a two-sided comparison of $n^{-1}\log N_n$ with a smooth\-ed integral and, using results of the present paper and a computer-assisted inequality, almost sure convergence to the same constant. In ``Payoff Correlation and the Typical Number of Nash Equilibria'' (version 1.4, doi:\doi{10.5281/zenodo.25363143}) we treat Gaussian payoffs correlated within each cell and identify the typical rate for small correlations under the strict comparisons proved here with computer assistance. In ``Concentration of the Number of Nash Equilibria in Gaussian Bimatrix Games Across the Full Correlation Range'' (version 1.2, doi:\doi{10.5281/zenodo.25365353}) we prove, for the same correlated payoffs, that the normalized logarithm of the count concentrates around its mean uniformly over all correlations in $[-1,1]$, including identical payoffs and zero sum; that text does not prove that the means converge. In ``The Typical Number of Nash Equilibria in Gaussian Bimatrix Games at Correlation $-9/20$'' (version 1.1, doi:\doi{10.5281/zenodo.25370097}) we prove with computer assistance that, for payoffs of within-cell correlation $-9/20$, $n^{-1}\log N_n$ converges almost surely to a constant in $(0.1981269210,0.1981269238)$, and that the same identification holds on an open interval of correlations about $-9/20$ whose length is not computed. In ``The Dimension Limit for the Number of Nash Equilibria in Gaussian Bimatrix Games'' (version 1.0, doi:\doi{10.5281/zenodo.25400153}) we prove, for Gaussian payoffs correlated within each cell, conditions that any failure of convergence of the means of $n^{-1}\log N_n$ must satisfy; that text does not prove convergence, and whether the limit exists at every correlation remains open. The paper has not yet been peer reviewed.
\end{abstract}


\section{Introduction}\label{sec:intro}

How many equilibria does a typical large game have, and how many actions does a player use at one of them? Consider two ways to sample an equilibrium. In the first, draw a game and choose uniformly among its equilibria. In the second, pool the equilibria of many independent games and draw one from the pool. A game with twice as many equilibria receives twice as much weight under the second rule. This distinction affects even the fraction of actions a player uses.

Let $A$ and $B$ be the payoff matrices of the row and column players. All $2n^2$ entries are independent standard normal variables. Write $\mathcal E_n$ for the set of Nash equilibria, $N_n=|\mathcal E_n|$ and $L_n=n^{-1}\log N_n$. The set includes pure and mixed equilibria. All logarithms are natural. One unit of size means one additional action for each player. An event holds with high probability if its probability tends to one.

\begin{theorem}[Typical count]\label{main}
For the solution of \eqref{amp:root3} specified in Lemma~\ref{amp:cert}, let $s_*$ be given by \eqref{site:rate}. Then
\[
 L_n\longrightarrow s_*,\qquad 0.27724911574<s_*<0.27724911592 .
\]
Convergence holds in probability, in every finite $L^p$ for $p\ge1$, and almost surely under any coupling of the games across sizes.
\end{theorem}

\smallskip
{\small\textit{Status.} Version \paperversion, \paperdate. Not yet peer reviewed. The programs listed in Section~\ref{sec:verif} check the stated numerical inequalities under their arithmetic and analytic assumptions. They do not check the probabilistic arguments, the symbolic reductions or the error proofs (Section~\ref{sec:howdone}).}

\subsection{What a uniformly chosen equilibrium looks like}

Write $\sigma_i$ for the probability vector of player $i$, $C_1=A$, $C_2=B^\top$ and $j=3-i$. Let $u_i=\max_k(C_i\sigma_j)_k$ be player $i$'s payoff at equilibrium. Write $k(\sigma)$ for the common support size, which exists almost surely. Section~\ref{sec:selection} gives a distributional form of the following conclusion.

\begin{theorem}[Equilibrium selection]\label{th:summaryprofile}
Let $p_*,q_1,\nu_{\rm m}$ be the support probability, second moment and tie value from Lemma~\ref{amp:cert} when the mean strategy weight is one. For any $\epsilon>0$ there is $c_\epsilon>0$ such that, with high probability, the fraction of equilibria violating any of
\[
 \left|\frac{k(\sigma)}n-p_*\right|<\epsilon,\qquad
 \big|n\|\sigma_i\|_2^2-q_1\big|<\epsilon,\qquad
 \big|\sqrt n\,u_i-\nu_{\rm m}\big|<\epsilon \quad(i=1,2)
\]
is at most $e^{-c_\epsilon n}$. Numerically,
\[
 p_*\simeq0.30350612,\qquad q_1\simeq5.20492091,\qquad
 \nu_{\rm m}\simeq1.89503035 .
\]
\end{theorem}

A game may have many equilibria on small supports and still satisfy Theorem~\ref{th:summaryprofile}. Its conclusion concerns the \emph{fraction} of exceptional equilibria inside one game. The probability of an exceptional game is a separate quantity.

For comparison, let $\mathsf P_n$ denote the ordinary law of the game and let $\mathsf P_n^{\rm pool}$ be its law when weighted by $N_n/\mathbb E N_n$. Conditional on the game, both sampling rules select uniformly. For a property $D$ of a game and one of its equilibria, write $N_n(D)$ for the corresponding count. The two probabilities are
\[
 \mathbb E\!\left[\frac{N_n(D)}{N_n}\right]
 \quad\text{and}\quad \frac{\mathbb E N_n(D)}{\mathbb E N_n}.
\]
The second quantity is available from a first moment calculation. The first requires information about the denominator in a typical game.

\subsection{Which exponent is being measured?}

The \emph{annealed} exponent is the rate of the mean count. The \emph{quenched} exponent refers here to the typical normalized logarithm. Since $0\le L_n\le\log 4$ almost surely, convergence in probability to a constant also identifies the limit of $\mathbb E L_n$. A third rate comes from conditioning on the quality vector $\mathcal G_n$, consisting of the row sums of $A$ and column sums of $B$. A fourth describes pairs.

\smallskip
\noindent{\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.394\linewidth}p{.30\linewidth}p{.247\linewidth}@{}}
\toprule
Quantity & Asymptotic value or bound & Source\\
\midrule
$n^{-1}\log\mathbb E N_n$ & $\beta\simeq0.28164438$ & \cite{MB,Roberts}\\
$n^{-1}\log\mathbb E[N_n\mid\mathcal G_n]$ & $[0.27908613,0.279088]$ & \cite{A}\\
$n^{-1}\log\mathbb E N_n^2$ & $\beta_2\ge0.5715780$ & \cite{A,S}\\
$n^{-1}\log N_n$ & $s_*\simeq0.27724912$ & Theorem~\ref{main}\\
\bottomrule
\end{tabular}\par}
\smallskip
The interval for the conditional mean is the bracket for $s_c$ reported in \cite{A}. The second-moment entry is a lower bound on its exponent. Sections~\ref{sec:cert}--\ref{sec:concentration} derive the typical rate independently of these two earlier estimates. Two later texts by the author build on the present results: \cite{U} treats independent payoffs from any absolutely continuous law of mean zero and variance one, and \cite{C} treats Gaussian payoffs correlated within each cell. A third text, \cite{K}, proves for these correlated payoffs that the normalized logarithm of the number of equilibria concentrates around its mean uniformly over all correlations in $[-1,1]$, including identical payoffs and zero sum; it does not prove that the means converge. A fourth text, \cite{E}, proves with computer assistance that for payoffs of within-cell correlation $-9/20$ the normalized logarithm of the number of equilibria converges almost surely to a constant in $(0.1981269210,0.1981269238)$, and that the same identification holds on an open interval of correlations about $-9/20$ whose length is not computed. A fifth text, \cite{D}, proves conditions that any failure of convergence of the means of $n^{-1}\log N_n$ for these correlated payoffs must satisfy; it does not prove convergence, and whether the limit exists at every correlation remains open.

\newpage
\subsection{How the bounds meet}

For a single support pair the two players' best-response conditions use independent matrices. For two different support pairs the same entries occur many times. In fact, the rates above give $\beta_2-2\beta>0.00828$. The ordinary second-moment lower bound on the probability of seeing a fixed fraction of the mean therefore shrinks exponentially. Even an exact evaluation of $\beta_2$ would leave the typical rate undetermined.

The proof uses two projections of each payoff matrix. One prescribes the scores in a direction built from candidate strategy weights. The other controls how a common direction of score changes acts on the strategies. Once those projections have been exposed, the remaining matrix is Gaussian on the orthogonal subspaces. There are two separate tasks. We have to count equilibria under this law. We also have to show that statements true with high probability under this law apply to an ordinary game.

For the second task, Section~\ref{tap:sec} starts with four independent Gaussian vectors and deforms their defining equations continuously. A determinant bound controls the expected number of solutions that meet the boundary of a typical set at any point on the path. The topological degree then ensures the existence of a solution at the end. A further bound excludes terminal solutions violating the required property. This direction of comparison is essential for both inequalities.

For the lower bound, Section~\ref{sec:sharp} counts exact equilibria after a small change in projection strength. The weights cancel the score densities and most of the Jacobians in a pair integral. An exact centering identity keeps overlaps of order $n^{-1/2}$ from producing exponential errors. At that scale the second moment has a nontrivial limit. Lemma~\ref{lem:rotation} uses the entire limiting correlation function to rule out a positive mass at zero. This is the step from positive probability to high probability.

For the upper bound, Section~\ref{sharp:sec} uses the full projection strength. A scalar constraint on the score vector and a product integral over possible strategies bound the count for every support size. Four real variables remain. Near the maximum a negative Hessian suffices. Outside that neighborhood we bound the objective on a finite collection of boxes, including the interpolation error. The strict inequalities off the maximum also yield Theorem~\ref{th:summaryprofile}.

\paragraph{Organization.}
Section~\ref{sec:literature} reviews prior work. Sections~\ref{sec:cert} and \ref{sec:site} give the counting identity, the probability argument and the scalar equations. Sections~\ref{tap:sec}--\ref{sec:selection} establish the transfer and matching bounds and examine a uniformly selected equilibrium. Section~\ref{sec:concentration} proves moment estimates and completes Theorem~\ref{main}. Section~\ref{sec:smoothing} treats smoothing separately. Section~\ref{sec:discussion} discusses the gap between sampling rules, the verification and open questions.

\smallskip
\noindent{\small\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{.26\linewidth}p{.6\linewidth}r@{}}
\toprule
Proof step & Main result or calculation & Page\\
\midrule
Probability & Analytic approximation under Gaussian rotation & \pageref{lem:rotation}\\
Scalar equations & Existence and value of the selected solution & \pageref{amp:cert}\\
Pair test & A uniform inequality up to both endpoints & \pageref{scalar:thm}\\
Change of law & Transfer to the ordinary game & \pageref{tap:transfer}\\
Lower bound & Weighted count of exact equilibria & \pageref{th:sharp}\\
Upper bound & Conditional first moment over all supports & \pageref{sharp:thm}\\
Selection & Empirical strategy and score distributions & \pageref{th:empirical}\\
Fluctuations & Moments of the centered logarithm & \pageref{th:logcon}\\
\bottomrule
\end{tabular}\par}
\newpage
\section{Literature review}\label{sec:literature}

Three questions run through the literature. Does a game admit an equilibrium with a specified kind of support? How many equilibria of that kind are there on average? How many will a single draw usually produce? The answers depend on whether one counts pure actions, small mixtures or mixtures on a positive fraction of the available actions. They also depend on the relation between the two payoff matrices.

\subsection{Pure equilibria and small mixtures}

Nash's existence theorem \cite{Nash} guarantees an equilibrium in mixed strategies for every finite game. Under independent continuous payoffs a given cell is the best response for each of the two players with probability $1/n^2$. Thus the mean number of pure equilibria is one for every $n$. The distribution is informative here. Goldberg, Goldman and Newman \cite{GGN} derived the probability of a pure equilibrium in a random rectangular game. Powers \cite{Powers} proved a Poisson limit, and Stanford \cite{Stanford} obtained an exact distribution and another proof. In the present model the probability of at least one pure equilibrium tends to $1-e^{-1}$. Rinott and Scarsini \cite{RS} show how dependence between the two payoffs at a cell can affect these limits. A player's best responses depend only on rankings for pure opponents. The magnitudes of differences matter as soon as the opponent mixes.

B\'ar\'any, Vempala and Vetta \cite{BVV} studied the algorithmic implications of small mixed supports. For independent standard normal payoffs their Corollary 12 bounds the probability of no equilibrium with two actions on each side by $O(1/\log n)$. One can often find an equilibrium by looking at very few actions even when almost all equilibria use a positive fraction of the actions. The combinatorial bound $\sum_{k\le d}\binom nk^2=\exp(o(n))$ for $d=o(n)$ already separates these two questions. Hart, Rinott and Weiss \cite{HRW} relate evolutionarily stable strategies of random games to the vertices of random polygons, and Collevecchio, Lugosi, Vetta and Zhang \cite{CLVZ} find a Nash equilibrium of a random win-lose game in expected polynomial time.

The connection with random polytopes explains the dependence on support size. Once the opponent's $d$ actions have been fixed, the $n$ payoff rows restricted to those actions are Gaussian points in $\mathbb R^d$. A winning tie among $d$ rows exposes a facet with a positive normal. Facet expectations in growing dimension are studied by B\"or\"oczky, Lugosi and Reitzner \cite{BLR}. Leroux and Rademacher \cite{LR} study facet and pair statistics when the number of points is proportional to dimension. In a game the two players' exposed faces must also be consistent with each other's supports. For pairs of equilibria there may be shared rows as well as shared columns. This explains the additional dependence in the game problem.

Let $Z_{n,d}$ count equilibria with exactly $d$ actions on each side. Atashbar \cite[Theorems 41 and 48]{A} gives, for fixed $d\ge2$, $\mathbb E Z_{n,d}\sim(\pi\log n)^{d-1}/d$ (the mean also follows from the facet counts of R\'enyi and Sulanke \cite{RenyiSulanke} and Raynaud \cite{Raynaud}) and concentration relative to that mean. For $d=\lfloor n^\iota\rfloor$ with $0<\iota<1/2$, the same paper obtains
\[
 \log\mathbb E Z_{n,d}=d\log\!\big(\pi(1-\iota)\log n\big)+o(d),
 \qquad Z_{n,d}/\mathbb E Z_{n,d}\ \xrightarrow{\mathbb P}\ 1 .
\]
The mean also follows from \cite[Theorem 1.1]{BLR}. This gives an increasing lower bound on the count. Its normalized logarithm still tends to zero. Section~\ref{sec:sharp} starts directly with $d$ proportional to $n$.

\subsection{The mean count and the sampling problem}

McLennan \cite{McL} gives a formula for expected counts on prescribed supports in a random normal-form game. McLennan's rotation-invariant model and Gaussian payoffs have the same best-response comparisons after the appropriate positive rescaling and removal of strategically irrelevant constants. McLennan and Berg \cite[Theorem 1]{MB} establish $\log\mathbb E N_n=n\beta+O(\log n)$ in the square case. Their support result concerns the proportion of the \emph{expected} count near the maximizers of a variational problem. Roberts \cite[\S5, equations (42)--(46)]{Roberts} also derives sharper Gaussian mean asymptotics in a paper primarily concerned with Cauchy games.

In fact the mean problem in this normalization reduces to one variable. With $b=\sqrt{2/\pi}$, put
\[
 V=\Phi(b)+\tfrac12 e^{-b^2/2},\qquad
 \beta=2\log V,\qquad p_{\rm pool}=\frac{e^{-b^2/2}}{2V}.
\]
Here $\Phi$ is the standard normal distribution function. We give the short maximization in Section~\ref{sec:cert}. It yields $\beta\simeq0.28164438$ and $p_{\rm pool}\simeq0.315916$. The difference from the typical rate is visible even at the support size predicted for an ordinary game (Figure~\ref{fig:means}).

\begin{figure}[htb]
\centering
\def\meanpath{(0.00000,0.34576) --
(0.07000,0.41177) --
(0.14000,0.47706) --
(0.21000,0.54161) --
(0.28000,0.60544) --
(0.35000,0.66854) --
(0.42000,0.73091) --
(0.49000,0.79255) --
(0.56000,0.85347) --
(0.63000,0.91366) --
(0.70000,0.97312) --
(0.77000,1.03185) --
(0.84000,1.08986) --
(0.91000,1.14714) --
(0.98000,1.20369) --
(1.05000,1.25952) --
(1.12000,1.31462) --
(1.19000,1.36900) --
(1.26000,1.42264) --
(1.33000,1.47557) --
(1.40000,1.52776) --
(1.47000,1.57924) --
(1.54000,1.62998) --
(1.61000,1.68000) --
(1.68000,1.72930) --
(1.75000,1.77787) --
(1.82000,1.82571) --
(1.89000,1.87283) --
(1.96000,1.91923) --
(2.03000,1.96490) --
(2.10000,2.00985) --
(2.17000,2.05407) --
(2.24000,2.09757) --
(2.31000,2.14035) --
(2.38000,2.18240) --
(2.45000,2.22373) --
(2.52000,2.26433) --
(2.59000,2.30422) --
(2.66000,2.34337) --
(2.73000,2.38181) --
(2.80000,2.41952) --
(2.87000,2.45651) --
(2.94000,2.49278) --
(3.01000,2.52832) --
(3.08000,2.56314) --
(3.15000,2.59724) --
(3.22000,2.63062) --
(3.29000,2.66327) --
(3.36000,2.69520) --
(3.43000,2.72641) --
(3.50000,2.75690) --
(3.57000,2.78667) --
(3.64000,2.81571) --
(3.71000,2.84403) --
(3.78000,2.87164) --
(3.85000,2.89852) --
(3.92000,2.92467) --
(3.99000,2.95011) --
(4.06000,2.97483) --
(4.13000,2.99882) --
(4.20000,3.02210) --
(4.27000,3.04465) --
(4.34000,3.06648) --
(4.41000,3.08759) --
(4.48000,3.10798) --
(4.55000,3.12766) --
(4.62000,3.14661) --
(4.69000,3.16483) --
(4.76000,3.18234) --
(4.83000,3.19913) --
(4.90000,3.21520) --
(4.97000,3.23055) --
(5.04000,3.24518) --
(5.11000,3.25909) --
(5.18000,3.27227) --
(5.25000,3.28474) --
(5.32000,3.29649) --
(5.39000,3.30752) --
(5.46000,3.31783) --
(5.53000,3.32742) --
(5.60000,3.33629) --
(5.67000,3.34444) --
(5.74000,3.35187) --
(5.81000,3.35858) --
(5.88000,3.36458) --
(5.95000,3.36985) --
(6.02000,3.37440) --
(6.09000,3.37824) --
(6.16000,3.38135) --
(6.23000,3.38375) --
(6.30000,3.38542) --
(6.37000,3.38638) --
(6.44000,3.38662) --
(6.51000,3.38614) --
(6.58000,3.38494) --
(6.65000,3.38302) --
(6.72000,3.38038) --
(6.79000,3.37703) --
(6.86000,3.37295) --
(6.93000,3.36816) --
(7.00000,3.36265) --
(7.07000,3.35641) --
(7.14000,3.34946) --
(7.21000,3.34180) --
(7.28000,3.33341) --
(7.35000,3.32430) --
(7.42000,3.31448) --
(7.49000,3.30393) --
(7.56000,3.29267) --
(7.63000,3.28069) --
(7.70000,3.26799) --
(7.77000,3.25457) --
(7.84000,3.24043) --
(7.91000,3.22558) --
(7.98000,3.21000) --
(8.05000,3.19371) --
(8.12000,3.17670) --
(8.19000,3.15897) --
(8.26000,3.14052) --
(8.33000,3.12135) --
(8.40000,3.10147) --
(8.47000,3.08086) --
(8.54000,3.05954) --
(8.61000,3.03750) --
(8.68000,3.01474) --
(8.75000,2.99126) --
(8.82000,2.96706) --
(8.89000,2.94215) --
(8.96000,2.91651) --
(9.03000,2.89016) --
(9.10000,2.86308) --
(9.17000,2.83529) --
(9.24000,2.80678) --
(9.31000,2.77756) --
(9.38000,2.74761) --
(9.45000,2.71694) --
(9.52000,2.68556) --
(9.59000,2.65345) --
(9.66000,2.62063) --
(9.73000,2.58709) --
(9.80000,2.55283) --
(9.87000,2.51785) --
(9.94000,2.48215) --
(10.01000,2.44573) --
(10.08000,2.40860) --
(10.15000,2.37074) --
(10.22000,2.33217) --
(10.29000,2.29287) --
(10.36000,2.25286) --
(10.43000,2.21213) --
(10.50000,2.17067) --
(10.57000,2.12850) --
(10.64000,2.08561) --
(10.71000,2.04200) --
(10.78000,1.99767) --
(10.85000,1.95262) --
(10.92000,1.90685) --
(10.99000,1.86037) --
(11.06000,1.81316) --
(11.13000,1.76523) --
(11.20000,1.71658) --
(11.27000,1.66721) --
(11.34000,1.61713) --
(11.41000,1.56632) --
(11.48000,1.51479) --
(11.55000,1.46254) --
(11.62000,1.40957) --
(11.69000,1.35589) --
(11.76000,1.30148) --
(11.83000,1.24635) --
(11.90000,1.19050) --
(11.97000,1.13393) --
(12.04000,1.07664) --
(12.11000,1.01863) --
(12.18000,0.95990) --
(12.25000,0.90044) --
(12.32000,0.84027) --
(12.39000,0.77937) --
(12.46000,0.71776) --
(12.53000,0.65542) --
(12.60000,0.59236)}
\def\maxpoint{(6.42823,3.38663)}
\def\typicalpoint{(4.69086,0.74947)}
\def\attypical{(4.69086,3.16505)}
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\small]
\foreach \a/\b in {0/0.276,1.2/0.278,2.4/0.280,3.6/0.282}{
 \draw[black!20,thin] (0,\a)--(12.6,\a);
 \node[anchor=east,text=black] at (-.07,\a){\b};
}
\foreach \a/\b in {0/0.27,2.8/0.29,5.6/0.31,8.4/0.33,11.2/0.35}{
 \draw[black] (\a,0)--(\a,-.085);
 \node[anchor=north,text=black] at (\a,-.11){\b};
}
\node[anchor=west,text=black] at (0,4.04){Exponential rate};
\draw[black] (0,0)--(12.6,0);
\draw[black,very thick,line join=round] \meanpath ;
\draw[black!60,densely dashed] \typicalpoint--\attypical;
\fill[black] \typicalpoint circle (2.5pt);
\fill[black] \maxpoint circle (2.5pt);
\draw[black,fill=white,thick] \attypical circle (2.5pt);
\node[text=black,anchor=west,font=\sffamily\footnotesize] at (6.63,3.84){Peak of the mean ($p_{\rm pool}\simeq0.3159$)};
\node[anchor=west,text=black] at (5.04,.76){Typical game ($p_*\simeq0.3035$)};
\node[text=black,align=center,font=\sffamily\footnotesize] at (7.06,2.12){Expected count by support size};
\node[text=black] at (6.3,-.85){Support fraction $p=k/n$};
\end{tikzpicture}
\caption{\small The curve gives the exponential rate of the expected number of equilibria at a fixed support fraction, from \eqref{eq:pool}. The solid lower point gives the \ifcheckedproof\else proposed \fi typical count rate and support share. At that same fraction the expected count has rate about $0.28128$ (open circle). Restricting the support size alone leaves most of the gap. The figure illustrates the formulas and is independent of the numerical proof.}
\label{fig:means}
\end{figure}

McLennan and Berg \cite[\S2, p.~270]{MB} explicitly distinguish the two sampling rules. They report the earlier statistical-mechanics predictions of roughly $0.2773$ for the typical rate and $30.35\%$ for the support share, and ask for a rigorous analysis. These predictions precede the present work. The question is whether they follow from the random game model at the level of probabilities.

\subsection{Statistical mechanics of the count}

Berg and Engel \cite{BE} analyzed random zero-sum matrix games by statistical-mechanics methods. In such games the column player's payoff matrix is the negative of the row player's. In a more recent study, Zhou \cite{Zhou} reports support fluctuations about $n/2$ for square zero-sum games with symmetric independent entries of finite positive variance. The present model draws the second matrix independently. It allows many isolated equilibria with quite different supports.

Berg and Weigt \cite[equations (7)--(9)]{BW} varied the correlation between the two payoffs and studied an annealed count. Their calculation includes an assumption about the determinant of the constraint system. Berg \cite[equations (16)--(21)]{Berg} then used replicas to study the typical count, the distribution of strategy weights and the scores of actions. Galla \cite[\S5]{Galla} related an annealed estimate to two-population replicator dynamics and obtained the earlier annealed expression in the absence of cooperation pressure. Counting rest points reached by a particular dynamics and counting all Nash equilibria are different problems. For example, Karelas, Lugosi and Zhang \cite{KLZ} study cycles of alternating pure best responses in a range of random bimatrix models. Such cycles do not enumerate the mixed equilibria studied here.

To see the difficulty with the replica argument, for real $m$ write $f_n(m)=n^{-1}\log\mathbb E N_n^m$. At every finite $n$ the derivative $f_n'(0)=\mathbb E L_n$ is well defined by the deterministic bound on $N_n$. Integer moments do not determine the derivative of a limiting function at zero without further control on the limit. There is also a choice of symmetry among the copies in a replicated integral. The scalar equations in Section~\ref{sec:site} use the independent-payoff specialization of Berg's proposal. We derive the relation to Berg's notation there. In our argument the equations select a trial law for a single action. The two bounds test that law directly against the equilibrium equations.

\subsection{Conditional means and pairs of equilibria}

The two recent preprints \cite{A,S} treat the same independent Gaussian model. In \cite[Theorems 2 and 3]{A}, conditioning on $\mathcal G_n$ yields an exponent $s_c\in[0.27908613,0.279088]$ for the conditional mean on typical quality vectors. Markov's inequality then yields an upper bound on the ordinary count strictly below the annealed rate. The same paper evaluates the replica-symmetric prediction as $0.2772491158$ \cite[\S5, Table 2]{A}. The difference between $s_c$ and this number calls for a finer account of the common randomness across equilibria. A row sum fixes that row's score against a uniform opponent. Its score against a nonuniform strategy remains random.

The first preprint also gives a variational formula for $\beta_2$ and a certified lower bound on it \cite[Theorems 1 and 14]{A}. The follow-up \cite[Theorem 1]{S}, taking that formula as given, shows that a maximizer exists with equal row and column overlaps. Its uniqueness assertion is local. Numerically the reported pair has support share about $0.32751$ and common overlap about $0.13121$, above the independent-label value $0.32751^2\simeq0.10726$. Those coordinates are numerical estimates. The argument below requires neither global uniqueness nor an exact evaluation of $\beta_2$.

This leaves two obstacles for a typical-count proof. The qualities average over too much randomness to attain the \ifcheckedproof rate $s_*$\else proposed rate\fi. Direct counts of pairs place too much weight on games with many equilibria. The projection used here is selected from candidate means of both strategies and scores. We can then center the pair integral at the level of each action, including the possibility that the action is unused.

\subsection{Conditional counting in related Gaussian models}

Three methods from the probability literature help place this approach. First, a Kac--Rice identity writes a zero count as a density at zero times a conditional Jacobian. Armentano, Aza\"is and Le\'on \cite{AAL} give general level-set formulas, including weighted versions. We use a direct change of variables because the weights here include sharp cutoffs. In the spherical $p$-spin model, Subag \cite{Subag} shows for a range of energies that the second moment of a critical-point count matches the square of its mean. Kivimae \cite{Kivimae} proves such concentration for bipartite spherical models, a structure with two groups of coordinates like the two players here. Ros et al.\ \cite{Ros} apply replicated Kac--Rice calculations to equilibrium counts for random Lotka--Volterra systems; a longer account by Ros, Roy, Biroli and Bunin \cite{RRBB} shows that the annealed count is not tight for most diversities. The closest parallel work is by Lacroix-A-Chez-Toine, Le Doussal and Ros \cite{LLR}, who compute by replicated Kac--Rice calculations the quenched complexity of a random non-gradient system, whose mean count was obtained by Ben Arous, Fyodorov and Khoruzhenko \cite{BFK}, and find that typical realizations have exponentially fewer equilibria than the average unless the interactions are fully non-reciprocal. In the game the two payoff matrices are independent, and a gap is nevertheless present. In the game problem the dimension of the active constraint system itself varies with the support.

Second, conditional counting can be more informative than the ordinary mean. Bolthausen \cite{Bolthausen} constructs a conditioning based on the Thouless--Anderson--Palmer (TAP) equations for the high-temperature Sherrington--Kirkpatrick model. Ding and Sun \cite{DS} use a conditional second moment on a restricted set of configurations in the Ising perceptron. Gaussian regression after linear observations leaves a fresh random matrix projected off the observed subspaces, as in Bolthausen \cite{Bolthausen14} and Bayati and Montanari \cite[Lemma 11 in the preprint]{BM}. For random linear complementarity problems with a unique solution, Akjouj, Hachem, Ma\"ida and Najim \cite{AHMN} describe the solution by an approximate message passing iteration and scalar equations of the same kind. In Section~\ref{tap:sec} the directions themselves depend on the data. An additional comparison of laws is needed.

Third, Huang \cite[Lemma 3.8 and \S4]{Huang} uses Kac--Rice and determinant estimates to compare an ordinary Gaussian disorder law with laws conditioned on a perturbed TAP critical point in the Ising perceptron. Here the auxiliary law is an explicit mixture over independent fields. We use degree to guarantee a suitable endpoint and an absolute Jacobian estimate to exclude bad endpoints. Once the comparison is in place, the remaining probability problem is unusual. The normalized pair moment need not approach one. This is also the situation of small subgraph conditioning \cite{RW94,Janson} and of the symmetric perceptron \cite{ALS}, where the ratio has a finite limit above one. Here analyticity of a limiting correlation function replaces the cycle counts and will suffice.

\section{Counting and the probability argument}\label{sec:cert}

Write $\varphi,\Phi$ for the standard normal density and distribution function. Positive strategies are represented by their directions. When we specify a length or a positive tie value, divide the resulting vector by its coordinate sum to obtain a probability vector. For fixed supports $I,J$ of the row and column players, the first condition is a positive vector $y$ on $J$ with $A_i y=T$ for all $i\in I$ and smaller scores off $I$. The second condition uses $B^\top$ with $I,J$ interchanged. For independent normal matrices, row differences on fixed columns have full possible rank almost surely, so more ties than available coordinates are impossible. The two supports therefore have a common size $k$, the ties are strict off each support and each support pair contributes at most one equilibrium. In particular $1\le N_n\le4^n$, using Nash existence \cite{Nash} for the lower bound.

\subsection{Counting a support pair}
Here take the unscaled $A$ and use unit directions. Let $U$ be a tangent frame at $y$ on $J$, with orthonormal columns. The Jacobian for the score equations on the sphere times the threshold line is $|\det[A_I U,{\bf1}]|$. Put $c_m=\prod_{j=1}^m\mathbb E\chi_j$, with $c_0=1$. The tangent noise is independent of all scores. Projecting off the constant vector and using Gram--Schmidt gives mean Jacobian $j_k=\sqrt k\,c_{k-1}$. Hence the probability of the first condition restricted to a direction set $D$ and threshold interval $L$ is
\begin{equation}\label{eq:rice}
 C_k\,\Pr(y\in D)\int_L\varphi(T)^k\Phi(T)^{n-k}\,dT,\qquad
 C_k=2^{-k}|S^{k-1}|j_k=2^{1-k}\sqrt{k/(2\pi)}(2\pi)^{k/2}.
\end{equation}
Here $y$ is uniform on the positive sphere of the support. This is the unconditional counting formula in \cite{A,MB}. The constant follows by telescoping the gamma factors of the chi means. We also use marked versions. In a parameter chart choose an invertible linear block of noise coordinates of dimension equal to the number of equations, solve for them and apply the area formula for their map from parameters. Its absolute determinant is the parameter Jacobian divided by the absolute determinant of the chosen noise block. Integrating the noise density over the other variables gives the pinned density times the conditional expectation of the parameter Jacobian and mark. A countable partition covers full rank points. This proves the formula for measurable nonnegative marks, including the versions for nonstandard Gaussian laws below.

Multiplying the two sides and summing over supports gives the one-side exponential bound at $p=k/n$
\[
 g(p,T)=-p\log p-(1-p)\log(1-p)-p\log 2+(1-p)\log\Phi(T)-pT^2/2
\]
with usual continuous endpoint conventions. For any real $z$,
$2g(p,T)\le J_z(T)-2zp$, where $J_z(T)=2\log(\Phi(T)+e^{z-T^2/2}/2)$, by optimizing the binary entropy. Differentiation gives the maximum of $J_z$ at $T=b e^{-z}$, $b=\sqrt{2/\pi}$.

For completeness, when $k/n\to p\in(0,1)$, \eqref{eq:rice} gives
\begin{equation}\label{eq:pool}
 \lim_{n\to\infty} n^{-1}\log\mathbb E Z_{n,k}
      =2\sup_{T\in\mathbb R}g(p,T).
\end{equation}
Indeed the binomial coefficients contribute the two entropy terms by Stirling's formula. The one-dimensional integral has a strictly concave log integrand, with second derivative at most $-k$, giving a Gaussian upper bound at its maximum. Integration on a small fixed interval about the limiting maximizer gives the reverse bound as the interval shrinks. At $z=0$ the entropy maximizer for fixed $T$ is
\[
 p(T)=\frac{e^{-T^2/2}/2}{\Phi(T)+e^{-T^2/2}/2}.
\]
Since $J_0$ has its unique maximum at $b$, $p(b)=p_{\rm pool}$ is the unique maximizing support fraction. For fractions at least a fixed distance below or above it, use respectively a small negative or positive $z$ in $J_z(be^{-z})-2zp$. Its derivative at zero is $2(p_{\rm pool}-p)$, giving a uniform strict gap on each side, including the endpoints. The Gaussian integral bound above and $\binom nk\le e^{n[-p\log p-(1-p)\log(1-p)]}$ are uniform even for $k=1,n$. Summing the upper bounds and using \eqref{eq:pool} at $k$ nearest to $np_{\rm pool}$ proves the stated mean exponent and exponential localization of the pooled support fraction.

\subsection{A tail estimate for the mean strategy weight} With $x=\sqrt n y$ and $G_\ell$ independent standard normals on the $k$ coordinates,
\begin{equation}\label{eq:old}
 \frac1n\sum_i x_i=\sqrt p\, D_k,\qquad
 D_k=\frac{k^{-1}\sum_\ell|G_\ell|}{(k^{-1}\sum_\ell G_\ell^2)^{1/2}} .
\end{equation}
This ratio is independent of the radius. For fixed $a$ in a compact range
\begin{equation}\label{eq:I}
 \Pr(D_k\ge a)\le \exp\{-k[(a-b)/2-.035/4-o(1)]\}.
\end{equation}
Indeed, since $D_k$ depends only on the direction of $G$, which is independent of its length, we may intersect with $|k^{-1}\sum G_\ell^2-1|\le k^{-1/4}$ at multiplicative probability cost $1+o(1)$. Apply exponential Markov to the sum of $(|G|-b(G^2+1)/2)/2$. The log moment is below $.035/4$ since its exponential is
$2e^{-b/4+1/(8d)}\Phi(1/(2\sqrt d))/\sqrt d$, $d=1+b/2$. The script \texttt{exterior.py} checks this by rational bounds, together with the comparisons in Section~\ref{sharp:sec}.

\subsection{An analytic test for high probability}
The following result is also useful when a normalized second moment stays bounded away from one.

\begin{lemma}[Analytic approximation under Gaussian rotation]\label{lem:rotation}
Let $f_n\ge0$ be square integrable functions of finite-dimensional standard Gaussian vectors, in possibly varying dimensions, with means tending to one. Write
$K_n(t)=\mathbb E[f_n(H)f_n(tH+\sqrt{1-t^2}H')]$ for independent standard inputs. Suppose $K_n$ on $[-1,1]$ is uniformly approximated to $o(1)$ by holomorphic functions bounded uniformly on a fixed disk $|t|<R$, $R>1$. Then for every $\epsilon_n\downarrow0$,
$\Pr\{f_n(H)\le\epsilon_n\}\to0$.
\end{lemma}

\begin{proof}
From any subsequence extract one on which the analytic approximants converge locally uniformly on the disk by Montel's theorem. Thus $K_n$ converges uniformly on $[-1,1]$ to a function $K$ analytic on the disk. Consider the stationary process
\[
 Z_n(s)=f_n(H\cos s+H'\sin s),\quad
 C_{n,j}=\frac1{2\pi}\int_0^{2\pi} Z_n(s)e^{-ijs}\,ds
 \qquad (j\in\mathbb Z).
\]
Its second moment kernel is $K_n(\cos(s-u))$. By integration,
$\mathbb E|C_{n,j}|^2$ is the $j$th Fourier coefficient of $K_n(\cos s)$, and for every fixed $s$,
\[
 \mathbb E\left|Z_n(s)-\sum_{|j|\le J} C_{n,j} e^{ijs}\right|^2
 =K_n(1)-\sum_{|j|\le J}\mathbb E|C_{n,j}|^2 .
\]
The limiting coefficients $a_j$ are nonnegative and decay exponentially, since $K(\cos s)$ extends to a strip about the real axis (shift the Fourier contour). Thus $\sum a_j=K(1)$. The right hand side tends to zero in the order $n\to\infty$, then $J\to\infty$.

Extract further joint weak limits of the countable family of coefficients and the two values at $0,\pi/2$. Such limits exist by coordinatewise tightness and a diagonal argument. Denote the coefficient limits by $C_j$. Lower semicontinuity gives $\mathbb E|C_j|^2\le a_j$, so for some $\eta>0$, $\sum_j e^{\eta |j|}|C_j|<\infty$ almost surely by Cauchy--Schwarz in expectation. The series defines an almost surely real analytic function $Z(s)$. For each endpoint and fixed $J$, lower semicontinuity bounds the limiting mean square distance to the partial sum by $K(1)-\sum_{|j|\le J}a_j$. Sending $J$ to infinity identifies the two indicated values with the endpoint limits. For any fixed $s$ it also identifies the limiting marginal law by first testing bounded Lipschitz functions on finite Fourier sums. Thus all marginals agree. The two values $Z(0),Z(\pi/2)$ are independent because the corresponding values were independent for every $n$. Each has mean one by the uniform second moment bound.

A nonzero analytic function has a zero set of measure zero on the circle. Hence by Fubini and the equal marginals,
\[
 p=\Pr\{Z(0)=0\}=\Pr\{Z\equiv0\}\le\Pr\{Z(0)=Z(\pi/2)=0\}=p^2 .
\]
The mean rules out $p=1$, so $p=0$. Weak convergence and a decreasing sequence of closed neighborhoods of zero give the assertion on this subsequence. This applies to every subsequence.
\end{proof}

\section{The scalar law and its two tests}\label{sec:site}

From here on divide the payoff matrices by $\sqrt n$, writing $M_{12}=A/\sqrt n$ and $M_{21}=B^\top/\sqrt n$. Directions may be scaled by a positive number. Subscripts $i,j$ on these matrices refer to players, with $j=3-i$. A site is one pure strategy. To understand the two terms in the law below, keep the tie $\nu$ fixed. A used action has positive weight and its score equals $\nu$. An unused action has weight zero and its score is below $\nu$. With coordinates $(x,\nu-y)$ the two possibilities form the positive coordinate rays. Length on these rays supplies the reference measure for densities. Write $\gamma_{c,D}$ for the density of a normal of mean $c$ and variance $D$. For independent standard normals $z,w$ set $c=\sqrt q\, z$, $h=\sqrt\mu\,w$. Use the probability law $\pi$ on two rays given by normalizing
\begin{align*}
 {\bf1}_{x>0}e^{\phi-\lambda x^2/2+hx}\gamma_{c,D}(\nu)\,dx\,\delta_\nu(dy)
 \;+\;\delta_0(dx){\bf1}_{y<\nu}\gamma_{c,D}(y)\,dy .
\end{align*}
Here $x$ is a strategy weight, $y$ its score and $J={\bf1}_{x>0}$ its activity. Let $K$ be the normalizing integral, $m=\mathbb E_\pi x$ and $r=(\mathbb E_\pi y-c)/D$. In the formulas below $\mathbb E$ averages over $z,w$. All parameters $q,\mu,D,\lambda,\nu$ are positive. We use a solution of
\begin{align}
 \mathbb E m^2=q,\quad \mathbb E r^2=\mu,\quad
 \mathbb E m_h=D,\quad \mathbb E r_c=-\lambda,\quad
 \mathbb E r=0,\quad p=\mathbb E\mathbb E_\pi J=e^{2\phi}.\label{site:root}
\end{align}
Subscripts denote derivatives in the named field. Scaling $x,y,c,\nu$ by the same positive number gives equivalent equations, with $D,q$ scaled by its square and $\lambda,\mu$ by its inverse square. One may set $D=1$ or $\mathbb E m=1$. Our candidate is
\begin{equation}\label{site:rate}
 s_* =2\{\mathbb E\log K+\lambda(q+D)/2-\mu D/2-\phi p\}
       +p(\log p-1).
\end{equation}
There is a direct density interpretation of the first term. On either branch the log ratio of the Gaussian score density centered at the site mean to the density of $\pi$ is
\[
 \log\frac{\gamma_{c+Dr,D}(y)}{\pi(x,y)}
 =\log K+r(y-c)-Dr^2/2-\phi J+\lambda x^2/2-hx.
\]
Averaging uses $\mathbb E_\pi(y-c)=Dr$, $\mathbb E\mathbb E_\pi x^2=q+D$ and $\mathbb E hm=\mu D$ by Gaussian integration by parts. This gives the expression in braces. Each of the two active determinants contributes $p(\log p-1)/2$ at exponential scale, as verified in Section~\ref{sec:sharp}. Differentiating a normalized integral gives $m_h=\operatorname{Var}_\pi x$, $r_c=\operatorname{Var}_\pi y/D^2-1/D$ and $r_h=m_c=\operatorname{Cov}_\pi(x,y)/D$.
The first inequality we use is
\begin{equation}\label{site:at}
 \mathbb E m_c^2+\sqrt{\mathbb E m_h^2\,\mathbb E r_c^2}<1 .
\end{equation}

\paragraph{A test involving pairs of equilibria.}
Let $R_t(a,b)$ be the density of a centered standard bivariate normal with correlation $t$ divided by the two individual densities. Thus
\[
 R_t(a,b)=(1-t^2)^{-1/2}
 \exp\{[t ab-t^2(a^2+b^2)/2]/(1-t^2)\}.
\]
Write $L=\sqrt\lambda(x-m)$ and $V=(y-\mathbb E_\pi y)/\sqrt D$. Primes here mean independent draws at the same fields. For $|u|,|v|<1$ put
\begin{equation}\label{site:Q}
 \begin{split}
 Q(u,v)=\mathbb E_{\pi\otimes\pi}\big[&
 (1-u^2)^{(2-J-J')/4}(1-v^2)^{(J+J')/4}\\
 &{}\cdot R_u(L,L') R_v(V,V')\big].
 \end{split}
\end{equation}
The second test is the existence of a constant $\xi>0$ such that
\begin{equation}\label{site:pair}
 \mathbb E\log Q(u,v)\le-\xi(u^2+v^2),\qquad |u|,|v|<1 .
\end{equation}
The exponents on the factors in front of $R$ are important. They place the square root of a Gaussian density normalization on a pinned coordinate. Matching activities across the game will make these factors cancel.

\subsection{Relation to the replica calculation}\label{sec:berg}

Here is an explicit correspondence with Berg \cite[equations (16)--(19)]{Berg}. Use unit mean strategy weight. Set the correlation of the payoffs in Berg's model to zero. This correlation is different from the parameter $\kappa$ used later to vary how much of a projection we prescribe. In Berg's notation make the substitutions
\[
 q_0=q,\quad q_1=q+D,\quad
 \widehat q_0=\mu,\quad\widehat q_1=\lambda-\mu,\quad
 e^\phi=\sqrt p,\quad (a,b)=(w,z).
\]
Write $e$ for Berg's normalization multiplier $E$ and take $h=\sqrt\mu\,w-e$ temporarily. Completing the Gaussian integral on the positive ray identifies Berg's $L(a,b)$ with $K$. The resulting expression at equal payoffs is
\[
 \mathcal S=\lambda(q+D)-\mu D+2e-p+2\mathbb E\log K .
\]
In this parametrization simultaneous stationarity, including the payoff threshold, forces $e=0$. Indeed the rescaling following \eqref{site:root}, with $e$ scaled inversely to the weight, preserves every term except $2e$. The derivative in $e$ gives $\mathbb E m=1$.

For clarity, the other derivatives can be checked without replicas. The heat equation $2K_D=K_{cc}$ holds for the site integral and $K_\nu=-K_c$. At $e=0$, derivatives of $\mathcal S$ in $q,\mu,D$ are respectively
\[
 \lambda+\mathbb E r_c,\qquad -D+\mathbb E m_h,\qquad
 \lambda-\mu+\mathbb E(r_c+r^2).
\]
The derivatives in $\lambda,\nu,p$ are $q+D-\mathbb E\mathbb E_\pi x^2$, $-2\mathbb E r$, and $-1+\mathbb E\mathbb E_\pi J/p$. These follow by Gaussian integration by parts and the variance identities above. Together they give \eqref{site:root} and reduce $\mathcal S$ to \eqref{site:rate}. Stationarity alone gives no counting theorem. The proof uses the local solution below to construct the auxiliary law, checks both scalar tests and establishes a separate global inequality.
\subsection{A certified scalar solution and contraction factor}\label{amp:root}

This calculation verifies the scalar equations \eqref{site:root} and the strict inequality \eqref{site:at}. To motivate the reduction, take $D=1$ and set $s=\sqrt q$, $t=\sqrt{\mu/\lambda}$ and $v=\nu$. Use the independent standard normals $X=w$, $Y=-z$ from Section~\ref{sec:site}. For the active coordinate $a=\sqrt\lambda\,x$ let $\bar a=\mathbb E_\pi a$. Then $\mathbb E\bar a^2=\lambda s^2$ and $\mathbb E\operatorname{Var}_\pi a=\lambda$. Integration by parts on the positive ray gives $\mathbb E_\pi a^2=\mathbb E_\pi J+tX\bar a$. A second integration, this time in $X$, yields $p=\lambda(1+s^2-t^2)$. The relative weight of the two integrals is therefore $e^\phi/\sqrt\lambda=\sqrt{1+s^2-t^2}$. The next calculation proves the converse. In the rest of this subsection $w$ denotes this deterministic weight. Put
\[
 A=tX,\qquad B=v+sY,\qquad w=\sqrt{1+s^2-t^2},\qquad
 J(z)=\int_0^\infty e^{-x^2/2+zx}\,dx=\sqrt{2\pi}\,e^{z^2/2}\Phi(z).
\]
The letters $A,B$ here denote scalars only. The normalized site law is on two rays with coordinates $a=\sqrt{\lambda}\,x$ and $b=v-\text{score}$. Its densities with respect to length on the two rays are proportional to $w e^{-a^2/2+Aa}$ for $a>0,b=0$ and $e^{-b^2/2+Bb}$ for $b>0,a=0$. Write
\[
 K_*=wJ(A)+J(B),\quad P=wJ(A)/K_*,\quad
 m=wJ'(A)/K_*,\quad c=J'(B)/K_* .
\]
In this subsection $m,c$ are the means of the ray coordinates. Put $p=\mathbb E P$, $\lambda=p/w^2$, $\mu=\lambda t^2$. We solve the three equations
\begin{equation}\label{amp:root3}
 F(s,t,v)=
 \begin{pmatrix}
  \mathbb E m^2-\lambda s^2\\
  \mathbb E(c-B)^2-\lambda t^2\\
  \mathbb E c-v
 \end{pmatrix}=0 .
\end{equation}

\begin{lemma}\label{amp:cert}
There is a zero of \eqref{amp:root3} within $5.1\cdot10^{-13}$ in maximum norm of
\[(0.603777635988475,\ 0.4010521641293752,\ 0.9702941684202102).\]
It gives a solution of the scalar equations in Section~\ref{sec:site}, with contraction factor between $0.5757946787$ and $0.5757946793$. In the unit mean normalization,
\[
 \begin{split}
 .30350612381 &<p< .30350612384,\qquad 5.2049209082<q_1<5.2049209085,\\
 1.8950303506 &<\nu_{\rm m}<1.8950303509.
 \end{split}
\]
The associated replica-symmetric functional lies in $[0.27724911574,0.27724911592]$.
\end{lemma}

\begin{proof}
First check the reduction. The variances on the two rays are
\[
 V_a=P+A m-m^2,\qquad V_b=1-P+B c-c^2,
\]
since $J'=1+zJ$, $J''=J+zJ'$. Their covariance is $-mc$. Integration by parts gives $\mathbb E A m=t^2\mathbb E V_a$ and $\mathbb E B c=v^2+s^2\mathbb E V_b$ at a zero. Thus
\[
 (1-t^2)\mathbb E V_a=p-\lambda s^2,\qquad
 (1+s^2)\mathbb E V_b=1-p+s^2-\mu.
\]
Since $p=\lambda(1+s^2-t^2)$, these give $\mathbb E V_a=\lambda$ and $\mathbb E V_b=1-\lambda$. Taking $U=-sY$, $H=\sqrt\mu X$ and $2\phi=\log p$ recovers the site law above, since $e^\phi/\sqrt\lambda=w$ and $K=\varphi(B)K_*$. The unscaled mean strategy and score derivative are $m/\sqrt\lambda$ and $B-c$, respectively. Their derivatives give the contraction factor
\begin{equation}\label{amp:at}
 \frac{\mathbb E(m^2c^2)+
 \sqrt{\mathbb E V_a^2\,\mathbb E(1-V_b)^2}}{\lambda}.
\end{equation}
To impose unit mean strategy, scale both strategy and score by $\sqrt{D_{\rm m}}=\sqrt\lambda/\mathbb E m$. The original parameters are
\[
 D_{\rm m},\quad q_0=D_{\rm m}s^2,\quad q_1=D_{\rm m}(1+s^2),\quad
 \lambda_{\rm m}=\lambda/D_{\rm m},\quad\mu_{\rm m}=\mu/D_{\rm m},\quad \nu_{\rm m}=v\sqrt{D_{\rm m}}.
\]
All equations, including the unit mean, now hold. The contraction factor is unchanged because the two diagonal response derivatives have reciprocal scale changes. The functional
\[
 \lambda_{\rm m}q_1-\mu_{\rm m}D_{\rm m} -2\phi p+2\mathbb E\log K+p(\log p-1)
 =2\mathbb E\log K_* -v^2-s^2-\log(2\pi)
\]
uses the scale-invariant normalization $K$.

For the existence check the program \texttt{rs\_root.cpp} evaluates $F$ at the indicated binary64 center $x_0$ and encloses its Jacobian on the closed cube of binary64 radius $5\cdot10^{-13}$ there. In addition to the displayed moment formulas, use the following derivatives.
\[
\begin{array}{c|rrr}
 &\partial_{\log w}&\partial_A&\partial_B\\\hline
 P&P(1-P)&m(1-P)&-Pc\\
 m&m(1-P)&V_a&-mc\\
 c&-Pc&-mc&V_b
\end{array}
\]
The preconditioner $C$ is the constant three-by-three matrix stored as binary64 numbers in the program. The program verifies $\|C F(x_0)\|_\infty<4\cdot10^{-13}$ and $\sup\|I-C F'\|_\infty<2\cdot10^{-6}$ on the cube, using the maximum row-sum norm. Thus $x\mapsto x-CF(x)$ is a contraction mapping the cube into itself. The same derivative bound implies $C$ invertible, so its fixed point is a zero. Evaluation on this cube yields the stated enclosures, with $\lambda_{\rm m}\in[.06610313276,.06610313279]$, $\mu_{\rm m}\in[.01063221549,.01063221551]$ and $\nu_{\rm m}\in[1.8950303505,1.8950303510]$.

\paragraph{Integral error.}
The program evaluates 25 normal expectations using tensor Gauss--Legendre quadrature of order 64 on each cell of $[-12,12]^2$, with 16 equal panels in $X$ and 32 in $Y$. Here are error bounds uniform over $.60\le s\le.61$, $.40\le t\le.41$, $.96\le v\le.98$. Outside the square every integrand before the normal density is bounded in absolute value by
$10^4(1+|X|+|Y|)^6$.
Indeed $0\le J'(z)/J(z)\le1+\max(0,z)$ for real $z$ by monotonicity for $z\le0$ and the conditional normal mean for $z\ge0$, and
$e^{-3/2}/(1+|z|)\le J(z)\le\sqrt{2\pi} e^{z^2/2}$.
Apply the derivative table, including factors $X,Y$ for field derivatives. The integrated tail is below $10^{-17}$ by $(a+b+c)^6\le3^5(a^6+b^6+c^6)$ for nonnegative arguments and the recurrence
$\int_{12}^\infty x^j\varphi(x)\,dx=12^{j-1}\varphi(12)+(j-1)\int_{12}^\infty x^{j-2}\varphi(x)\,dx$ for $j\ge2$.

On each panel extend either Gaussian variable to the Bernstein ellipse of parameter $33/20$, holding the other real. On these ellipses $|\operatorname{Re}A|\le5$, $|\operatorname{Im}A|\le.161$, $|\operatorname{Re}B|\le8.4$, $|\operatorname{Im}B|\le.12$ and $|X|,|Y|\le13$. For $z=x+iy$,
\[
 \operatorname{Re}J(z)\ge J(x)-y^2J''(x)/2,\qquad
 J''(x)/J(x)\le1+\max(0,x)(1+\max(0,x)).
\]
Consequently $\operatorname{Re}K_*\ge.4(wJ(\operatorname{Re}A)+J(\operatorname{Re}B))$. This justifies the principal logarithm throughout. The absolute values of $P,1-P$ are at most $2.5$, those of $m,c$ at most $24$, and $|V_a|,|V_b|<800$. The derivative table, with multipliers $2m,2(c-B),X,Y$ as applicable, bounds each integrand including the two normal densities by $10^6$. For the logarithm use the real $J$ bounds and the positive real-part bound.

If an analytic function has modulus at most $M_0$ on such an ellipse, its Chebyshev coefficients have modulus at most $2M_0(33/20)^{-j}$ by the Laurent expansion on the ellipse. Its degree-127 truncation therefore has error at most $2M_0(33/20)^{-127}/(33/20-1)$. The positive quadrature rule is exact through degree 127. Applying the polynomial error twice per direction, with the interval lengths from integration, bounds the total tensor error by
\[
 8\cdot24^2\cdot10^6(33/20)^{-127}/(33/20-1)<2\cdot10^{-18}.
\]
The program allows $10^{-14}$ per integral in addition to directed arithmetic. The supplied \texttt{gauss\_check.py} validates \texttt{gl.hpp} by exact integer sign brackets for the Legendre polynomial and rational bounds for the weights $2(1-x^2)/(64^2 P_{63}(x)^2)$ at the roots. The derivative bound $|P_j'|\le j^2$ on the unit interval follows from Markov's polynomial inequality and $|P_j|\le1$ on $[-1,1]$. The proposed nodes have no role beyond supplying brackets. All elementary functions in the root check use directed MPFR endpoints and arithmetic uses outward binary64 operations.
\end{proof}
\subsection{Reducing the corrected pair integral to two scalar tests}\label{pair:reduction}

We verify \eqref{site:pair} for the scalar law of Section~\ref{sec:site}.

In the notation of the scalar law, let
\[
 c_1=h/\sqrt\lambda,\quad c_2=(\nu-c)/\sqrt D,\quad
 J(c)=\Phi(c)/\varphi(c),
\]\[
W=e^\phi/\sqrt{\lambda D},\quad
 p_1=\frac{W J(c_1)}{WJ(c_1)+J(c_2)},\quad p_2=1-p_1 .
\]
The two nonnegative coordinates are $\sqrt\lambda\, x$ and $(\nu-y)/\sqrt D$. Exactly one is free (strictly positive). The other is zero. The probability that coordinate $i$ is free is $p_i$. Given that choice, it has law $N(c_i,1)$ restricted to the positive half-line, by completing the square. These formulas follow also by dividing the two branch masses by $\varphi(c_2)$.

In this subsection $c,h,m,p,q$ will have local meanings. For one coordinate abbreviate $c=c_i$, $p=p_i$, $q=1-p$, and put
\[
 H(c)=c+\frac{\varphi(c)}{\Phi(c)},\qquad h=pH(c),\qquad m=h-c .
\]
Here $H(c)$ denotes the mean of the positive truncated normal. Subtract the coordinate from $h$ to obtain a centered variable with atom at $h$ of mass $q$ and free law $F=N(m,1)$ restricted below $h$ of mass $p$. Reversing both signs in a Gaussian density ratio has no effect. Denote the joint law of the two centered coordinates by $\xi$.

Let $R_r(x,y)=\varphi_2(x,y;r)/(\varphi(x)\varphi(y))$, with $\varphi_2$ the bivariate normal density of correlation $r$. The law $\xi$ is that of $(-L,V)$ at fixed fields. Consequently \eqref{site:Q} reads
\[
 Q(r_1,r_2)=\iint a(v)a(v')\prod_{i=1}^2 R_{r_i}(v_i,v_i')\,
             d\xi(v)d\xi(v'),\qquad
 a(v)=(1-r_i^2)^{1/4}\quad\text{when } i\text{ is pinned}.
\]
All correlations satisfy $|r_i|<1$. The weights $a$ depend only on the branch and the magnitudes of the correlations. Thus
\begin{equation}\label{pair:sign}
 0<Q(r_1,r_2)\le Q(|r_1|,|r_2|).
\end{equation}
Indeed Mehler's expansion in the probabilists' Hermite polynomials $\mathrm{He}_j$ gives the sum over $j,k\ge0$ of
\[
 \frac{r_1^j r_2^k}{j!k!}
 \left(\int a(v)\mathrm{He}_j(v_1)\mathrm{He}_k(v_2)\,d\xi(v)\right)^2 .
\]
Absolute termwise integration follows by Cauchy--Schwarz on each kernel series, which bounds it by the geometric mean of the two diagonal kernels at $|r_i|$. Their diagonal values are $(1-|r_i|^2)^{-1/2}\exp(|r_i|v_i^2/(1+|r_i|))$, integrable for these shifted truncated normals. This also gives the sign reduction without requiring positivity of individual mixed-branch coefficients.

For $0\le r<1$ define
\begin{align*}
 A(r)&=\sqrt{1-r^2}\,R_r(h,h)=\exp\!\left(\frac{r h^2}{1+r}\right),\\
 B(r)&=\int R_r(h,v)\,dF(v)
 =e^{rmh-r^2m^2/2}\frac{\Phi(\sqrt{(1-r)/(1+r)}\,(c-rm))}{\Phi(c)},\\
 C(r)&=\iint R_r(v,v')\,dF(v)dF(v')
 =e^{rm^2}\frac{\Phi_2(c-rm,c-rm;r)}{\Phi(c)^2}.
\end{align*}
Here $\Phi_2$ is the bivariate normal distribution function. The identities follow by completing the square. In the last identity the tilt $m(v+v')$ shifts both means to $(1+r)m$. With subscripts indicating evaluation at the corresponding coordinate and correlation,
\[
 Q=p_1^2 C_1 A_2+p_2^2 A_1 C_2
     +2p_1p_2\big((1-r_1^2)(1-r_2^2)\big)^{1/4}B_1 B_2 .
\]
Cauchy--Schwarz for this three-term sum and \eqref{pair:sign} imply
\begin{equation}\label{pair:scalar}
 \log Q(r_1,r_2)\le\tfrac12\sum_{i=1}^2 \log T_i(|r_i|),\qquad
 T(r)=q^2 A(r)^2+2pq\sqrt{1-r^2}\,B(r)^2+p^2 C(r)^2 .
\end{equation}
Thus strict scalar upper bounds of the form $\mathbb E\log T_i(r)\le-\eta r^2$ imply a joint upper bound $-\eta(r_1^2+r_2^2)/2$ for the averaged log integral.

\paragraph{A convexity useful for interval verification.}
Freeze $y\in[0,1]$ and define
\[
 T_y(r)=q^2 y^2 A(r)^2/(1-r^2)+2pq y B(r)^2+p^2 C(r)^2 .
\]
For fixed $y$ this series has nonnegative coefficients in $r$. Indeed it is the integral of the product of two kernels of correlation $r$ against two copies of the finite measure $qy\,\delta_{(h,h)}+p(F\otimes F)$. The squared Hermite coefficient argument above applies. Consequently $T_y$ is convex on $[0,1)$ and so is the series after subtracting its constant and linear terms and dividing by $r^2$. One has $T(r)=T_{\sqrt{1-r^2}}(r)$. Convexity is used with $y$ frozen, before that substitution.

\paragraph{Control outside the integration box.}
Suppose the two independent standard normal fields after standardization are $g,g'$ and $|c|\le1+0.61|g|$ for the current coordinate (exchange the fields as needed). Let $\mathcal E=\{\max(|g|,|g'|)>6\}$. Uniformly over the possibly field-dependent $p\in[0,1]$,
\begin{equation}\label{pair:tail}
 \mathbb E[{\bf1}_{\mathcal E}(\log T(r))_+]\le 0.000065\,r^2,
 \qquad 0\le r<1 .
\end{equation}
All site expectations in the next estimates hold the fields fixed. Write $Z$ for a centered draw from $q\delta_h+pF$ and $Z'$ for an independent copy. At $0\le r\le r_0=1/18$, $T(r)\le T_1(r)$, where the subscript here means frozen $y=1$. The latter has constant term one and vanishing linear term because both coordinate means of its defining measure vanish. Nonnegative series coefficients give the first inequality below, and the Cauchy--Schwarz inequality over the two coordinates within the pin/free choices gives the second:
\[
 (\log T(r))_+\le (r/r_0)^2 T_1(r_0)
 \le (r/r_0)^2\mathbb E_{Z,Z'} R_{r_0}(Z,Z')^2.
\]
Put $k=r_0/(1+r_0)$. Since $0\le h\le c_++1$,
\[
 \mathbb E_Z e^{kZ^2}\le 2(1-2k)^{-1/2}
 \exp\{k(1+c^2)/(1-2k)\}.
\]
For $c\ge0$ the free part follows by dropping the truncation at cost at most two and using $(h-c)^2\le1+c^2$. For the atom use $k(c+1)^2-kc^2/(1-2k)\le1/2<\log2$. For $c\le0$ the original positive coordinate is stochastically dominated by the half-normal by the decreasing likelihood ratio, $h\le1$, and its squared difference from $h$ is at most its square plus one. The bound on $h$ follows from the same domination for $c\le0$ and $\varphi(c)/\Phi(c)\le\sqrt{2/\pi}$ for $c\ge0$. Bounding $R_{r_0}(Z,Z')^2$ by $\exp(k(Z^2+Z'^2))/(1-r_0^2)$ yields
\[
 \mathbb E_{Z,Z'}R_{r_0}(Z,Z')^2\le 4(18/17)^2 f(g),\qquad
 f(g)=\exp\{2(1+(1+0.61|g|)^2)/17\}.
\]
Completing the square gives $\mathbb E f\le 2.8$. The exponent of the product with the normal density is a concave quadratic on the positive half-line. Its tangent at six gives
\[
 \mathbb E[f(g);|g|>6]\le
 \frac{2\varphi(6)f(6)}{6-(4/17)\cdot0.61(1+6\cdot0.61)}
 <3.4\cdot10^{-8}.
\]
Add $2.8\Pr(|g'|>6)\le 2.8\cdot 2.1\cdot10^{-9}$ and multiply by $324\cdot4(18/17)^2$.

For $r\ge r_0$, positive semidefiniteness gives $\sqrt{1-r^2}\,B^2\le AC$. The Gaussian semigroup is a contraction in $L^2$ of standard Gaussian measure, so $C$ is bounded above by the squared norm of the density of $F$ relative to that measure. For $c\ge0$ this is at most $4\exp((h-c)^2)\le4e^{1+c^2}$ by dropping the truncation. For $c\le0$ it equals
\[
 \sqrt{2\pi}\,e^{h^2/2}J(2c-h)/J(c)^2
 \le\sqrt{2\pi}\,e^{1/2}(1+|c|)
 \le 4e^{1+c^2},
\]
since $1/J(c)=H(c)-c$. Also $A\le e^{1+c^2}$. Thus $(\log T)_+\le5+2c^2\le9+1.49g^2$. Using $\mathbb E[g^2;|g|>6]\le7.6\cdot10^{-8}$, $\Pr(|g|>6)\le2.1\cdot10^{-9}$ and $r^{-2}\le324$ proves \eqref{pair:tail}.
\subsection{A uniform certificate for the corrected pair bound}\label{scalar:sec}

\begin{theorem}\label{scalar:thm}
Take independent standard Gaussian inputs $g_1,g_2$ and put
$c_1=t g_1,\ c_2=v-s g_2$. Use the probabilities $p_i$ in Section~\ref{pair:reduction}.
Suppose each component of $(s,t,v,W)$ is within $10^{-7}$ of the corresponding component of
\[
 (.60377764,\ .40105216,\ .97029417,\ 1.09713472).
\]
Then for both coordinates and all $0\le r<1$,
\[
  \mathbb E\log T_i(r)\le -.0049\,r^2.
\]
In particular $\mathbb E\log Q(r_1,r_2)\le -.00245(r_1^2+r_2^2)$ for $|r_i|<1$.
\end{theorem}

\begin{proof}
Write $[f]=\mathbb E[f\,{\bf1}_{\mathcal E^c}]$ for integration over $[-6,6]^2$ with the two Gaussian densities, and $M_0=[1]$. We prove
\begin{equation}\label{scalar:claim}
 [T(r)-1]\le -.005 r^2
\end{equation}
with the program \texttt{scalar.cpp}. This suffices by $\log x\le x-1$, \eqref{pair:tail} and \eqref{pair:scalar}. At $r=0$ equality in \eqref{scalar:claim} is immediate.

\paragraph{Interpolation in the correlation.}
Put $y=\sqrt{1-r^2}$. For fixed $u\in[0,1]$ let
\[
  F(r,u)=[T_u(r)]=\frac{a(r)}{1-r^2}u^2+b(r)u+d(r),
  \quad(a,b,d)=([q^2 A^2],[2pq B^2],[p^2 C^2]).
\]
The computation evaluates $(a,b,d)$ at 33 rational mesh points from $.25$ to $.999995$. The arguments of the following bounds are all real.

At small $r$ use $R=1/4$, $Z=[q^2h^2]$. The constant and linear coefficients of the series for $F(r,u)$ are $[(p+qu)^2]$ and $2Z(1-u)^2$. Each coefficient is a convex function of $u$ since it is a sum of squares of affine functions by Mehler's expansion. For $0<r\le R$, the remaining series divided by $r^2$ is increasing in $r$, by nonnegativity of the coefficients. Thus
\begin{align*}
 \frac{F(r,y)-M_0}{r^2}
 &\le -[q]+\frac{1-y}{1+y}\big(2RZ-[pq]\big)\\
 &\quad+\max_{u\in\{\sqrt{1-R^2},1\}}
 \frac{F(R,u)-F(0,u)-2RZ(1-u)^2}{R^2}.
\end{align*}
Here $(1-y)^2/r=(1-y)r/(1+y)$. The program checks $2RZ<[pq]$ and omits that negative correction.

On each subsequent interval $[a_0,b_0]$ let $r=a_0+\xi(b_0-a_0)$, $0\le\xi\le1$. The bound is
\[
 \frac{F(r,y)-M_0}{r^2}\le
 \frac{F(a_0,y)+\xi\big(F(b_0,y)-F(a_0,y)\big)-M_0}{r^2}.
\]
This uses convexity for the same fixed $y$ at both endpoints. The program evaluates the right side on 8192 closed subintervals of $\xi$ of equal width.

At the last mesh point $r_*=.999995$ and above it, $A(r)\le A(1)$ and $C(r)\le C(1)$ by their formulas and Mehler positivity for $C$. Here $C(1)=e^{m^2}\Phi(c-m)/\Phi(c)^2$ by taking the limit. Also $B(r)^2\le e^{h^2}/\Phi(c)^2$, since $2rmh-r^2m^2=h^2-(h-rm)^2$. Hence use
\[
 a(1)+d(1)+\sqrt{1-r_*^2}\,[2pq e^{h^2}/\Phi(c)^2]-M_0
\]
as a negative upper bound for $[T(r)-1]$, which then also bounds $[T(r)-1]/r^2$.

\paragraph{Integration over the fields.}
Use the 20-point Gauss--Legendre rule on each unit interval of each input, with the nodes and weights in \texttt{gl.hpp} checked by \texttt{gauss\_check.py}. We bound the error for every integrand used above, including its Gaussian density, by continuing one input at a time to the Bernstein ellipse of parameter two on that interval. Its semiaxes are $5/8$ and $3/8$, so real input parts are in $[-6.25,6.25]$. The imaginary part of the corresponding $c_i$ has magnitude at most $\delta=.23$.

Here are the analytic bounds checked by \texttt{envelope}. Start at the real parts of the fields. For the two original nonnegative variables $X_i$ (each including its atom), $\mathbb E X_i=h_i$ at this site and
\[
 \operatorname{Var}X_i\le 1+p_iq_i H(c_i)^2 .
\]
Indeed the conditional free variance is $1-(\varphi(c_i)/\Phi(c_i))H(c_i)\le1$. Denote a common upper bound by $V$. If $c_j$ is changed to $c_j+i\eta$, the two-branch law is multiplied by $e^{i\eta X_j}$ and renormalized. This follows from its masses proportional to $W J(c_1),J(c_2)$ and the free densities proportional to $e^{c_i x-x^2/2}$ on $x>0$. By centering $X_j$ before taking the characteristic function and using $\cos z\ge1-z^2/2$ on the real line, the modulus of the normalizer relative to its real value is at least $1-\delta^2 V/2$. The program checks that its reciprocal is below two. Thus the complex probabilities have moduli at most twice their real values. Each $h_i$ changes by at most
\[
 e_0=\frac{\delta V}{1-\delta^2 V/2},
\]
by Cauchy--Schwarz applied to $(X_i-h_i)(e^{i\eta(X_j-h_j)}-1)$ in the real law. The same characteristic function argument for a single free variable yields
$|\Phi(c+i\eta)|\ge \Phi(c)(1-\delta^2/2)=:F_0$ through $\Phi(c)=\varphi(c)J(c)$.

For the current coordinate set $H_*=|h|+e_0,\ M_*=|m|+e_0$, using the real base values, and $a_*=\delta+e_0$, $d_*=\delta+a_*$. Then the imaginary parts of the complex $m$ and $c-rm$ have magnitudes at most $a_*$ and $d_*$. For real $x,y$,
\[
 |\Phi(x+iy)|\le e^{y^2/2}\Phi(x),\qquad
 |\Phi_2(x+iy,x+iy;r)|\le e^{y^2/(1+r)}\Phi_2(x,x;r).
\]
These follow by shifting the density arguments in the cumulative integrals over negative half-lines. The formulas also give analyticity, with $\Phi_2(z,z;1)=\Phi(z)$ by convention.
The bounds for the moduli of the three integrands of $(a,b,d)$ before the Gaussian densities are
\[
 4e^{H_*^2},\qquad
 8\,e^{H_*^2+(e_0+a_*)^2+d_*^2}/F_0^2,\qquad
 4\,e^{L+2d_*^2}/F_0^4 .
\]
The second also covers the mixed-term majorant at the last endpoint. Ordinarily $L=2M_*^2$. If the real base $c<-e_0/2$, let $m'$ be the real part of the continued $m$. Then $x=c-rm'\le(1+r)c+r e_0<0$. A Gaussian Chernoff bound on the sum of the two normals gives $\Phi_2(x,x;r)\le e^{-x^2/(1+r)}$, so we may use $L=H_*^2-2c^2$ by
\[
 2r(m')^2-2(c-rm')^2/(1+r)=2r(m'+c)^2/(1+r)-2c^2 .
\]
This refinement controls the negative-field tail.

The program adds $16+16H_*^2$ for the extra moments $[q]$ and $Z$, multiplies by the real Gaussian densities and $e^{9/128}$ for their imaginary increment, and checks the sum on $200^2$ real boxes of side $1/16$. The bound is below $1373$. For an analytic function of modulus at most $M$ on the ellipse, truncation at degree 39 has uniform error at most $2M/2^{39}$ by summing the Chebyshev coefficient bounds $2M\,2^{-j}$ (Cauchy's estimate on the ellipse parametrization). Exact integration and quadrature have positive weights with equal total mass, so each contributes at most that approximation error per unit length. Using the two coordinates successively gives total error at most $8\cdot144M/2^{39}<5\cdot10^{-6}$. This is the margin added in every quadrature calculation.

\paragraph{Evaluation at the nodes.}
The binary64 interval operations and MPFR endpoints use the same conventions as the upper certificate. For speed the code tabulates local Taylor polynomials of degree nine on a grid with spacing $1/64$. For $b=\sqrt{(1-r)/(1+r)}$ it uses
\[
 \frac{d}{dx}\Phi_2(x,x;r)=2\varphi(x)\Phi(bx),\qquad
 \frac{d}{dx}\varphi(bx)=-b^2 x\varphi(bx).
\]
The first identity follows by conditioning on one coordinate at the threshold. Products of Taylor series give the derivative coefficients. The constant term for the bivariate function is initialized in $[0,\Phi(-10)]$ and propagated by integrating the series from one grid point to the next. For $\Phi$ and the exponential, the base values come from MPFR. The exponential uses $e^{x_0}e^{x-x_0}$, applying the Taylor error to the second factor. All tabulated distribution functions and the local exponential on their respective unit complex disks have modulus at most $e$ by the preceding bounds. For offsets of at most $1/64$ the remainder is at most $3(1/64)^{10}/(1-1/64)<2^{-57}$, which the program adds at every use, including propagation.

After interpolation and integration errors, the upper bounds on the ratio in \eqref{scalar:claim} were below $-.0322$ and $-.0099$, respectively. The program tests against the weaker threshold $-.005$ using the actual intervals. This proves the stated inequality.
\end{proof}
\section{Transfer from a Gaussian law with prescribed projections}\label{tap:sec}

In this section payoffs are divided by $\sqrt n$. Thus the two independent matrices
$M_{12}=A/\sqrt n$ and $M_{21}=B^\top/\sqrt n$ have entry variance $1/n$.
The first index is the side receiving the scores. An edge $ij$ means
$ij=12$ or $21$, with $M_{ij}$ mapping coordinates of side $j$ to side $i$.
Use $\langle f\rangle=n^{-1}\sum_{k=1}^n f_k$ on either side,
and write $P_a=I-aa^\top/n$ for a vector of norm $\sqrt n$.

Let $v,u$ be smooth real functions of two variables $z,w$.
Assume $v,u$ grow at most linearly, their first derivatives at most quadratically,
and their second derivatives at most polynomially. All unadorned scalar expectations
in this section use independent standard normals $z,w$. Suppose
\begin{equation}\label{tap:at}
 \mathbb E v^2=\mathbb E u^2=1,\qquad
 \sqrt{\mathbb E v_z^2\,\mathbb E u_w^2}
     +\mathbb E\max(v_w^2,u_z^2)<1 .
\end{equation}
The normalization for a scalar model with fields $c=\sqrt q\,z$ and $h=\sqrt\mu\,w$
is $v=r(c,h)/\sqrt\mu$, $u=m(c,h)/\sqrt q$, where
$q=\mathbb E m^2$, $\mu=\mathbb E r^2$ are positive.
If $r_h=m_c$, the inequality becomes
$\sqrt{\mathbb E r_c^2\,\mathbb E m_h^2}+\mathbb E m_c^2<1$.
In that notation $D=\mathbb E m_h$ and $\lambda=-\mathbb E r_c$.
The argument also accommodates maps without the derivative symmetry.

For two fields $z_i,w_i\in\mathbb R^n$ on each side $i=1,2$, apply $v,u$ coordinatewise and set
\begin{equation}\label{tap:axes}
 s_i=\langle v_i^2\rangle^{1/2},\quad l_i=\langle u_i^2\rangle^{1/2},\quad
 V_i=v_i/s_i,\quad U_i=u_i/l_i,\quad
 a_i=\langle(v_z)_i\rangle/s_i,\quad d_i=\langle(u_w)_i\rangle/l_i .
\end{equation}
Only fields with positive denominators will be used.
In the scalar normalization $a_i\to-\sqrt{q/\mu}\,\lambda$
and $d_i\to\sqrt{\mu/q}\,D$ under iid sampling.

\begin{theorem}[One-way transfer]\label{tap:transfer}
Fix $0\le\kappa\le1$. In the following auxiliary law draw all four fields
$z_i,w_i$ as independent standard Gaussian vectors. On each edge draw a fresh
standard normal vector $b_{ij}$ and a fresh matrix $G_{ij}$ of independent
$N(0,1/n)$ entries, all independent of the fields and of one another. Put
\begin{align}
 M_{ij}={}&\frac{(z_i+\kappa d_j V_i)U_j^\top}{n}
   +\frac{V_i}{n}\big[P_{U_j}(\kappa w_j+\sqrt{1-\kappa^2}\,b_{ij})\big]^\top
   +P_{V_i}G_{ij}P_{U_j}.\label{tap:plant}
\end{align}
Define the law arbitrarily on zero denominators, which have probability $o(1)$.
If a Borel property of the fields and matrices holds with probability tending
to one under \eqref{tap:plant}, then with probability tending to one the ordinary
independent Gaussian matrices admit some fields having that property.
In particular, for properties of the matrices alone, ordinary law is contiguous
to the auxiliary law.
\end{theorem}

Probabilities are taken in the completed spaces. The projection of a Borel set of fields and matrices is universally measurable. In the applications the property is already a Borel property of the matrices.

The proof uses a continuous family of equations from independent fields to
the projections in \eqref{tap:plant}. We bound the expected number of solutions
on the boundary of a typical set throughout this deformation, then bound the
expected number of bad solutions at its endpoint. Both estimates need an
absolute Jacobian bound. We prove that bound first.

\subsection{A determinant estimate}

There are four groups of $n$ coordinates, one for each $z_i,w_i$.
Write $W$ for the $4n$ by $4n$ matrix with blocks $tG_{ij}$ from $w_j$ to $z_i$
and $\kappa t G_{ij}^\top$ in the reverse direction, all other blocks zero,
where $0\le t\le1$ and $\tau=\kappa t^2$. Let $H$ consist of $2$ by $2$
blocks at the individual sites $(z_{ik},w_{ik})$. Its entries at a site are
denoted $H_{zz},H_{zw},H_{wz},H_{ww}$. Put
$a_i=\langle H_{zz}\rangle_i$, $d_i=\langle H_{ww}\rangle_i$.
Let $P$ be block diagonal with one orthogonal projection of codimension at most one
on each group. Fix positive constants $\nu,\gamma$ such that on each side
\begin{equation}\label{tap:margin}
 \tfrac12\nu^2\langle H_{zz}^2\rangle_i
 +\tfrac12\nu^{-2}\langle H_{ww}^2\rangle_i
 +\langle\max(H_{zw}^2,H_{wz}^2)\rangle_i\le1-\gamma .
\end{equation}
We will actually assume that each of the three averages is bounded by a
common upper bound for that average on both sides, and the same inequality
holds with those three upper bounds. Suppose $\|H\|_{\rm op}\le C n^{1/10}$.
Let $\Gamma$ be diagonal with values $\tau d_j$ on $z_i$ and
$\tau a_i-\eta_{ij}/\sqrt n$ on $w_j$, where $|\eta_{ij}|\le K$.
For a deterministic real matrix $R$ of rank at most a fixed $k_0$ let
\[
 J= I+\Gamma H-P W P H + R .
\]

\begin{lemma}\label{tap:det}
Uniformly under these assumptions, for large $n$,
\begin{equation}\label{tap:detbound}
 (\mathbb E_G|\det J|^2)^{1/2}
 \le C_K (1+\|R\|_{\rm op})^{k_0}
 \exp\Big\{\sum_{ij}(n\tau a_i d_j-\sqrt n\,\eta_{ij} d_j)\Big\}.
\end{equation}
Here and below constants may depend on the fixed margins, norm bounds and
rank bounds. In this lemma assume also $\|(I-P)H\|_{\rm F}+\|H(I-P)\|_{\rm F}\le C$.
The same estimate with an extra polynomial factor suffices if the matrix
has one additional row and column of polynomial norm and zero lower right entry.
\end{lemma}

\begin{proof}
Since $\Gamma$ commutes with $P$, replacing $\Gamma H$ by $P\Gamma P H$
changes $R$ by a bounded matrix of rank at most four.
In using a rank bound, keep those four bounded terms separate.
It suffices to consider $R$ a sum of a bounded number of dyads with both vectors
of norm at most one. Indeed, the determinant is multi-affine in their coefficients.
Cauchy's coefficient formula on the product of unit circles and the triangle
inequality in $L^2$ give the general bound using a singular value decomposition.
The argument below allows complex dyad coefficients of modulus one.
The augmented determinant with last column $b$ and last row $c^\top$ is
$-[x]\det(J+xb c^\top)$, which gives the last assertion.

Here are the algebraic details of the moment calculation. Use two copies of
formal anticommuting generators $\bar\theta_k^p,\theta_k^p$ for $p=1,2$
and $1\le k\le4n$. The bar on a generator is just a label. For the determinant and Pfaffian coefficient identities see \cite[Appendix A, Propositions A.13--A.14]{CSS}.
Take the coefficient of the product of all pairs $\bar\theta_k^p\theta_k^p$
in the exponential of $\sum_p(\bar\theta^p)^\top J_p\theta^p$,
where $J_1=J$, $J_2=\overline J$. This is $|\det J|^2$ by the permutation
expansion. All exponentials in the generators are finite series.
At a coordinate $k$ form the four-vector
\[
 L_k=((P\bar\theta^1)_k,(PH\theta^1)_k,(P\bar\theta^2)_k,(PH\theta^2)_k).
\]
Write $D_k^p=L_{k,2p-1}L_{k,2p}$. For an entry linking $k$ in $z_i$ to
$h$ in $w_j$, its contribution before Gaussian averaging is the exponential of
$-G_{ij,kh} S_{kh}$, where
\[
 S_{kh}=\sum_{b=1}^4 c_b L_{k,b}L_{h,\pi(b)},\qquad
 \pi=(12)(34),\qquad (c_1,c_2,c_3,c_4)=(t,-\kappa t,t,-\kappa t).
\]
Averaging gives $\exp(S_{kh}^2/(2n))$. The square divided by two is
\[
 -\sum_{b<c}c_b c_c L_{k,b}L_{k,c}L_{h,\pi(b)}L_{h,\pi(c)} .
\]
In particular the two pairs $12,34$ give $-\tau D_k^p D_h^p$.
For each such pair let $D_z^p,D_w^p$ be its sums over $z_i,w_j$.
Combining with the diagonal $\tau d_j,\tau a_i$ gives
\[
 n\tau a_i d_j-\frac{\tau}{n}(D_z^p-na_i)(D_w^p-nd_j).
\]
The term $-\eta_{ij}D_w^p/\sqrt n$ is kept separately.

For every edge decouple its six products of sums by six independent
standard complex normals $Z_{ij,bc}$ of density $\pi^{-1}e^{-|Z|^2}$.
The identity $\mathbb E e^{ZA+\bar ZB}=e^{AB}$ follows by matching powers
of commuting even expressions, and remains true with scalar constants.
For the $z$ sum use the factor $\nu Z_{ij,bc}/\sqrt n$,
and for the $w$ sum use $-c_b c_c\nu^{-1}\bar Z_{ij,bc}/\sqrt n$,
retaining the order $\pi(b),\pi(c)$ there. For the two diagonal pairs
use the centered sums just displayed with the signs corresponding to that order.
Explicitly the diagonal substitution for one copy is
\[
 \frac{\nu Z}{\sqrt n}(D_z^p-na_i)
 -\frac{\tau\overline Z}{\nu\sqrt n}(D_w^p-nd_j).
\]
The minus sign includes the reversed order of the two generators on the second group. Denote the resulting local skew matrices by $B_k$, so the new exponent is a
scalar plus $\sum_k L_k^\top B_k L_k/2$ in addition to the identity and
the dyads. Set $Z_{ij}=(Z_{ij,bc})_{b<c}$. The Frobenius norms $b_k=\|B_k\|_{\rm F}$
satisfy
\begin{equation}\label{tap:b}
 b_k\le\begin{cases}
 \sqrt{2/n}\,\nu\|Z_{ij}\|& k\in z_i,\\
 \sqrt{2/n}\,\nu^{-1}\|Z_{ij}\|+2K/\sqrt n& k\in w_j.
 \end{cases}
\end{equation}
Each dyad $xy^\top$ supplies one extra location with $L$ given by the two
pairs $x^\top\bar\theta^p,y^\top\theta^p$, and bounded $b_k$.
Real vectors suffice, putting any complex phase in $B_k$.

We justify the bound on this last coefficient explicitly.
Order all variables into a column $\Theta$, let $J_0$ be the skew matrix of
the identity quadratic form and write $L=Q\Theta$, $B=\operatorname{diag}(B_k)$.
By the Pfaffian coefficient formula and $\operatorname{Pf}(T)^2=\det T$,
the coefficient has modulus
\[
 |\det(I+\mathcal K B)|^{1/2},\qquad
 \mathcal K=QJ_0^{-1}Q^\top .
\]
This also follows by applying the determinant identity $\det(I+AB)=\det(I+BA)$
to the ratio with the identity coefficient. The inequality
$|\det(I+X)|\le\exp(\operatorname{Re}\operatorname{tr}X+\|X\|_{\rm F}^2/2)$
follows by bounding the scalar eigenvalue factors and using triangularization.
Apply it after conjugation by the diagonal blocks $\sqrt{b_k}\,I_4$,
taking a limit at zero blocks. Thus the log modulus is at most
\begin{equation}\label{tap:pf}
 \tfrac12\operatorname{Re}\operatorname{tr}(\mathcal K B)
 +\tfrac14\sum_{k,h}\|\mathcal K_{kh}\|_{\rm op}^2 b_k b_h.
\end{equation}
For ordinary locations $\|\mathcal K_{kh}\|_{\rm op}=
\max(|(PHP)_{kh}|,|(PHP)_{hk}|)$, by the two independent copies of the
identity form. The linear term uses only the two diagonal pairs with multiplier
$(PHP)_{kk}$. Replacing this multiplier by $H_{kk}$ costs
$O_K((1+\sum\|Z_{ij}\|)/\sqrt n)$ since $PHP-H$ has bounded rank and
bounded Frobenius norm, and the coefficients are constant on each group.
Here, as in the coefficient extraction above, each pair is normalized by $\int\bar\theta\theta=+1$; with this convention the first-order term of the trace has the sign that cancels the scalar centerings.
The resulting linear term cancels the scalar centerings and contributes
$-2\sqrt n\sum_{ij}\eta_{ij}d_j$ in addition to the already extracted
$2n\tau\sum_{ij}a_i d_j$. Extra locations contribute $O(1)$ to the trace.

In the quadratic term replacing $PHP$ by $H$ costs
$O_K(n^{-1/2}(1+\sum\|Z_{ij}\|^2))$ by Cauchy--Schwarz and
$\|H\|_{\rm F}=O(\sqrt n)$. A row or column of $\mathcal K$ at an extra
location has squared norm $O(1+\|H\|_{\rm op}^2)$, and its entries at other
extra locations are bounded. By \eqref{tap:b} all these terms together cost
$O_K(1)+o(1)\sum\|Z_{ij}\|^2$. With $H$ itself, the two diagonal groups
on side $i$ contribute at most
\[
 \tfrac12\nu^2\langle H_{zz}^2\rangle_i\|Z_{ij}\|^2
 +\tfrac12\nu^{-2}\langle H_{ww}^2\rangle_i\|Z_{ji}\|^2
 +O_K(1+\|Z_{ji}\|).
\]
The two off-diagonal blocks together cost at most
$\langle\max(H_{zw}^2,H_{wz}^2)\rangle_i\|Z_{ij}\|\|Z_{ji}\|
+O_K(1+\|Z_{ij}\|)$.
Summing over both sides, \eqref{tap:margin} bounds these terms by
$(1-\gamma/2)\sum\|Z_{ij}\|^2+O_K(1)$ for large $n$, absorbing the linear
errors. Gaussian integration proves \eqref{tap:detbound}.
\end{proof}

\subsection{The deformation and the field density}

Fix a small number $\epsilon>0$ to be chosen shortly if $\kappa=1$.
If $\kappa<1$, set $\epsilon=0$. Draw independent $\eta_{ij}\sim N(0,\epsilon)$
(with the point mass at zero allowed), and independent standard Gaussian
vectors $g_i,g'_j$, independent of the ordinary matrices. Write
$t=\sin s$, $0\le s\le\pi/2$, and $\tau=\kappa t^2$.
Put $\xi_{ij}=t\eta_{ij}$ and use the equations
\begin{align}
 z_i&=t M_{ij}U_j-\tau d_j V_i+\cos(s)g_i,\label{tap:hom}\\
 w_j&=\kappa t M_{ij}^\top V_i-(\tau a_i-\xi_{ij}/\sqrt n)U_j
              +\sqrt{1-\kappa^2 t^2}\,g'_j.\nonumber
\end{align}
At $s=0$ the equations have the unique solution $(g_i,g'_i)$.
Write $F$ for the left sides minus the right sides of these equations.

For fixed fields and $s$, the noise vectors on an edge in \eqref{tap:hom}
are independent standard Gaussians off their two axes. On the unit axes
$V_i/\sqrt n,U_j/\sqrt n$ their covariance is
\[
 C=\begin{pmatrix}1&\tau\\\tau&1+t^2\epsilon\end{pmatrix}.
\]
It is uniformly positive definite on the entire path for fixed $\kappa,\epsilon$
as chosen above. Put
\[
 p_{ij}=(\langle V_i z_i\rangle,\langle U_j w_j\rangle)^\top,\quad
 \beta_{ij}=(a_i,d_j)^\top,\quad x_{ij}=p_{ij}-\beta_{ij}.
\]
Write $\phi_0$ for the joint standard Gaussian density on the four fields,
and $p_F(0)$ for the noise density of $F$ at zero given the field arguments.
The following identity includes exactly the exponential factor in the
Jacobian estimate:
\begin{align}
 &\frac{p_F(0)}{\phi_0(z,w)}
 \mathbb E\left[
  \exp\Big\{\sum_{ij}(n\tau a_i d_j-\sqrt n\,\xi_{ij}d_j)\Big\}
                  \ \middle|\ F=0\right]\nonumber\\
 &=\prod_{ij}(\det C)^{-1/2}
 \exp\Big\{\frac n2\sum_{ij}x_{ij}^\top(I-C^{-1})x_{ij}\Big\}.
 \label{tap:density}
\end{align}
Indeed the scalar exponential tilt shifts $\xi_{ij}$ to mean
$-\sqrt n\,t^2\epsilon d_j$, contributing $nt^2\epsilon d_j^2/2$ to the
logarithm. After that shift the required centered axial observations are
$\sqrt n(C\beta_{ij}+x_{ij})$. Subtract their Gaussian quadratic form from
$n\|p_{ij}\|^2/2$ and add the two scalar terms to obtain \eqref{tap:density}.
This computation includes the endpoint $\kappa=t=1$, since the scalar
eliminates the redundant observation there.

We show that the right side of \eqref{tap:density}, restricted to a fixed
neighborhood of the usual empirical values, is bounded in $L^{1+\delta}$
under $\phi_0$ for some $\delta>0$, uniformly in $s,n$. Define the two
centered variables
\[
 X=zv-v_z,\qquad Y=wu-u_w .
\]
The vector of all $x_{ij}$ is the vector $\bar L$ of empirical means of
$(X_1,Y_2,X_2,Y_1)$ divided coordinatewise by $(s_1,l_2,s_2,l_1)$.
Here subscripts distinguish independent sides. Gaussian integration by parts
twice gives the single-side covariance
\[
 \operatorname{Cov}((X,Y)^\top)
 =\begin{pmatrix}1+A&B\\B&1+D_0\end{pmatrix},\qquad
 A=\mathbb E v_z^2,\quad D_0=\mathbb E u_w^2,\quad B=\mathbb E v_w u_z.
\]
For example $\mathbb E XY=\mathbb E[v(wu_z-u_{wz})]=\mathbb E v_w u_z$.
The variables $X,Y$ have exponential moments in a neighborhood of zero.
Let $\Sigma$ be the four-dimensional covariance in edge order, and
$\mathcal C=\operatorname{diag}(C,C)$.

First set $\epsilon=0$ and $\tau<1$. The matrix
$I-\Sigma^{1/2}(I-\mathcal C^{-1})\Sigma^{1/2}$ is positive definite.
Indeed its determinant is
$\det(I-(\Sigma-I)(\mathcal C-I))/\det\mathcal C$.
On the subspaces symmetric and antisymmetric under side interchange the
eigenvalues of $(\Sigma-I)(\mathcal C-I)$ are
$\pm\tau(B\pm\sqrt{A D_0})$, with modulus strictly less than one by
\eqref{tap:at}. Continuity from $\tau=0$ gives the assertion.
For $\kappa=1$ take $\epsilon>0$ sufficiently small.
The numerator stays nonzero uniformly even at $\tau=1$ by compactness, and
continuity from $t=0$ again applies. Thus for the chosen homotopy there is
a strict uniform margin.

In particular, for sufficiently small $b>0$, and $\delta,\rho>0$ small enough,
whenever $s_i,l_i$ are within $\rho$ of one,
\begin{equation}\label{tap:quadratic}
 (1+\delta)\sum_{ij}x_{ij}^\top(I-C^{-1})x_{ij}
 \le (1-\delta)\|(\Sigma+bI)^{-1/2}\bar L\|^2.
\end{equation}
This follows by continuity of the symmetric matrices after conjugation by
$(\Sigma+bI)^{1/2}$. The normalized vector on the right has the local tail
\[
 \Pr\{\|(\Sigma+bI)^{-1/2}\bar L\|>r\}
 \le C_\delta e^{-(1-\delta/2)nr^2/2}
 \qquad (0<r\le r_0)
\]
for some $r_0>0$. To see this, each unit projection of one normalized summand
has log moment generating function at most $t^2/2+O(|t|^3)$ uniformly near
zero. Use Chernoff at $t$ proportional to $r$ and a sufficiently fine fixed
net of the unit sphere in dimension four. Integrating the tail up to $r_0$
proves the asserted moment bound on the neighborhood where the norm is at
most $r_0$ and the denominators are within $\rho$ of one.

\subsection{Localizing the solutions}

\begin{proof}[Proof of Theorem~\ref{tap:transfer}]
Choose a small open typical set $\Omega$ of fields as follows. On each side
constrain empirical means of
\[
 v^2,\ u^2,\ X,\ Y,\ v_z^2,\ u_w^2,\ v_w^2,\ u_z^2,
 \quad \max(v_w^2,u_z^2)
\]
to fixed sufficiently small intervals around their expectations.
For a smooth boundary replace the maximum by
$(v_w^2+u_z^2+\sqrt{(v_w^2-u_z^2)^2+b_0^2})/2$
with $b_0>0$ sufficiently small. Require also a fixed upper bound above
the mean for $\langle(1+z^2+w^2)^m\rangle$ with sufficiently large fixed
integer $m$, and $|z_{ik}|,|w_{ik}|<2n^{1/30}$ for all coordinates.
Use one independent uniform random radius in $[1,2]$ for each scalar
inequality, multiplying its tolerance from the mean, or multiplying
$n^{1/30}$ for coordinate bounds. The bounds below hold on the closure of
the largest such set. The complement of the smallest set has probability
$O_B(n^{-B})$ for every fixed $B$ under iid fields. For empirical averages
this follows by expansion of arbitrary fixed even centered moments, as
each nonzero term must use every distinct index at least twice.
Individual coordinates use the Gaussian tail bound. The same estimate holds
for lying on the outer side of any of the smallest tolerances.

Choose the tolerances so that the moment bound following \eqref{tap:quadratic}
applies, and set
\[
 H_{ik}=\begin{pmatrix}(v_z)_{ik}/s_i&(v_w)_{ik}/s_i\\
                     (u_z)_{ik}/l_i&(u_w)_{ik}/l_i\end{pmatrix}.
\]
By \eqref{tap:at} a fixed $\nu$ and a positive margin in \eqref{tap:margin}
exist, including the common upper bounds, since the infimum of
$(\nu^2 A+\nu^{-2}D_0)/2$ is $\sqrt{A D_0}$.
The coordinate bounds imply $\|H\|_{\rm op}=O(n^{1/10})$.
With $P$ the projections $P_{V_i},P_{U_i}$ on the corresponding groups,
the high empirical moment bound gives
$\|(I-P)H\|_{\rm F}+\|H(I-P)\|_{\rm F}=O(1)$.
The same bound on empirical moments ensures
$\|\nabla a_i\|+\|\nabla d_i\|=O(n^{-1/2})$
by differentiating the averages, taking $m$ larger than the fixed polynomial
growth orders. It also bounds the norms of $H$ or $H^\top$ applied to
any one group of fields divided by $\sqrt n$.

Impose a mark $\mathcal E_K$ on the original Gaussian variables requiring
$|\eta_{ij}|\le K$, all matrix operator norms at most $K$, and all external
vector norms at most $K\sqrt n$. The limsup of its failure probability tends
to zero as $K\to\infty$, by Gaussian tails and the elementary unit-sphere
net bound for Gaussian matrices. The argument first fixes $K$.

At fixed fields condition on all the vectors $M_{ij}U_j,M_{ij}^\top V_i$
and external noises, including $\eta_{ij}$. The remaining independent blocks
are $P_{V_i} G_{ij} P_{U_j}$. This conditioning is also valid under $F=0$
because the observed vectors determine $F$. The derivative of the stacked
normalized outputs $(V_i,U_i)$ is exactly $PH$. Therefore the field derivative
$F'$ has the form of the matrix in Lemma~\ref{tap:det}, with $\eta_{ij}$
there replaced by $\xi_{ij}$. Indeed the derivatives of the Onsager
coefficients add boundedly many dyads of bounded norm, the term
$\Gamma PH-\Gamma H$ has bounded rank and norm, and the remaining matrix
terms are the projections onto the output axes of the observed blocks
acting on $PH$. These last terms have bounded rank. For example one is
\[
 -t\frac{V_i}{n}(P_{U_j}M_{ij}^\top V_i)^\top H
\]
with the row placed on group $w_j$. The reverse term uses
$P_{V_i}M_{ij}U_j$ in the same way. On $\mathcal E_K$ the observed vector
norms are at most $K\sqrt n$, so these dyads have at most polynomial norm.
For this estimate one can keep just the bounds on observed vectors and
external variables, dropping the cap on the remaining blocks before
applying Lemma~\ref{tap:det}. The derivative $\partial_s F$ is determined
by the same observations and has norm $O_K(\sqrt n)$.

We now exclude zeros on the boundary, uniformly in the path parameter.
For each smooth scalar constraint with randomized radius $R_0$, append
the equation $b(z,w)-R_0=0$, where $b$ denotes the normalized deviation
for that constraint, splitting two-sided bounds into their two signed
inequalities. The variables are the four fields and $s$.
On the largest set the gradient of $b$ is polynomially bounded.
The expected number of these zeros in the largest closed set, marked by
$\mathcal E_K$, is bounded by the zero-count change of variables.
For precision, the field equations have full rank in the Gaussian
variables by the positive covariance above, and the independent radius
gives the last coordinate. On a chart choose that many noise coordinates
with invertible linear block, solve for them and use the area formula on
the parameter coordinates. The absolute Jacobian is the determinant of the
parameter derivative divided by the absolute determinant of the noise block.
Critical values are null by Sard's theorem. A countable partition gives
the formula with arbitrary nonnegative measurable marks. At a fixed
endpoint of the path the field equations have only regular zeros almost
surely by the same argument, and no such zero is on a randomized boundary.

The augmented determinant bound, followed by \eqref{tap:density}, bounds
the expected number for each constraint by a fixed polynomial in $n$
times the integral over $s$ and standard Gaussian fields of the right side
of \eqref{tap:density}, restricted to the largest set and to the event
that the relevant smallest tolerance is reached. The density of the
uniform radius is at most one. By the $L^{1+\delta}$ estimate and H\"older,
this tends to zero faster than every inverse polynomial. There are only
$O(n)$ constraints. Thus with probability $1-o(1)$ on $\mathcal E_K$
there are no boundary zeros, while the initial independent point lies inside.
Homotopy invariance of Brouwer degree on the bounded open set $\Omega$
then gives at least one zero inside at $s=\pi/2$, since the initial map
is translation by a constant and has degree one.

It remains to show that bad terminal zeros are unlikely.
Given $F=0$ at $t=1$, the first displayed projection of \eqref{tap:plant}
is forced and the transverse part of $M_{ij}^\top V_i$ has the conditional
law $P_{U_j}(\kappa w_j+\sqrt{1-\kappa^2}\,b_{ij})$ by scalar Gaussian
regression. It is independent of $\eta_{ij}$ conditionally on the fields
and $F=0$, since the latter affects only the axial equation. The same
independence holds for the fresh projected blocks. This proves the claimed
conditional matrix law, including when $\kappa=1$.

At this endpoint the rank terms in the derivative estimate have all fixed
moments of their norms bounded uniformly on the largest set, conditional
on the fields and $F=0$, with $|\eta_{ij}|\le K$.
In the example dyad above the deterministic part uses
$H^\top P_{U_j}w_j/\sqrt n$, of bounded norm by the empirical bounds.
The random part uses $H^\top P_{U_j} b_{ij}/\sqrt n$, whose expected squared
norm is bounded by $\|H\|_{\rm F}^2/n$ and whose higher moments are bounded
by Gaussianity. The reverse dyad uses only $P_{V_i}z_i$.
Let $p_{\rm bad}(z,w)$ be the conditional bad probability in
\eqref{tap:plant}. Lemma~\ref{tap:det} and Cauchy--Schwarz, first taking
the second moment of the determinant over the projected blocks and transverse
observations, bound the expected number of marked bad zeros by
\[
 C_K\int_{\text{largest set}} \phi_0(z,w)
       \,p_{\rm bad}(z,w)^{1/2}
       \prod_{ij}(\det C)^{-1/2}
       \exp\Big\{\frac n2\sum_{ij}x_{ij}^\top(I-C^{-1})x_{ij}\Big\}
       \,dz\,dw .
\]
Here the scalar exponential in the unsquared determinant bound was
integrated using \eqref{tap:density}, dropping the mark after restricting
the determinant estimate to the scalar cap. The last display is $o(1)$ by
H\"older and the hypothesis $\int\phi_0 p_{\rm bad}=o(1)$.
Consequently, except for an error with limsup at most the limsup of
$\Pr(\mathcal E_K^c)$, some terminal solution has the required property.
Let $K\to\infty$ and project away the independent path variables.
\end{proof}

\section{A matching lower bound under the scalar tests}\label{sec:sharp}

\begin{theorem}\label{th:sharp}
Suppose \eqref{site:root}, \eqref{site:at} and \eqref{site:pair} hold, with $0<p<1/2$ and $s_*>0$. For every $\epsilon>0$, with probability tending to one the original game has at least $\exp((s_*-\epsilon)n)$ equilibria on supports of size within $\epsilon n$ of $pn$.
\end{theorem}

We give the details because three small errors would be consequential here. A residual mean of fixed small size can cost an exponential factor in the pair calculation. Omitting the determinant from a counting density changes the rate. Finally a bounded second moment alone gives only a positive probability. We use the transfer theorem, center the residuals exactly, and control the full correlation function up to correlation one.

\subsection{Bounded site laws that give feasible score centers}

First approximate the site law, keeping the approximation fixed as $n$ grows. The following construction also explains the use of $\kappa<1$ in Theorem~\ref{tap:transfer}. We use a law $\pi_0$ of the same two-ray form in the sense of its support, with density relative to length on each ray. Denote its means by $m_0,y_0$, and put $D_0=\mathbb E\operatorname{Var}_{\pi_0}x$. We require the following properties.
\begin{enumerate}
\item The two positive free coordinates $x$ or $\nu-y$ have values in a compact subinterval of $(0,\infty)$. Both branch probabilities are bounded away from zero. Log densities on their supports are bounded. The means are smooth functions of the two fields, constant or with bounded derivatives outside a compact set. In particular $m_0$ and $\nu-y_0$ are bounded below by positive constants.
\item Put $q_b=\mathbb E m_0^2$, $g=y_0-\sqrt{q_b}z$, and use
\[
 u=m_0/\sqrt{q_b},\qquad v=g/\|g\|_2,\qquad
 \kappa=\|g\|_2/(\mathbb E\partial_w m_0).
\]
Here $\|\cdot\|_2$ denotes the scalar $L^2$ norm. We require $0<\kappa<1$ and \eqref{tap:at}. In particular $\sqrt{q_b}(z+\kappa(\mathbb E u_w)v)=y_0$ exactly.
\item The strict test \eqref{site:pair} persists with $\xi/2$, with $L=\sqrt\lambda(x-m_0)$ and $V=(y-y_0)/\sqrt{D_0}$. With $p_b=\mathbb E\mathbb E_{\pi_0}J$, the quantity
\begin{equation}\label{sharp:cost}
 s_b=2\mathbb E\mathbb E_{\pi_0}
 \log\frac{\gamma_{y_0,D_0}(y)}{\pi_0(x,y)}
       +p_b(\log p_b-1)
\end{equation}
is within $\epsilon/4$ of $s_*$ and $|p_b-p|<\min(\epsilon/2,(1/2-p)/2)$.
\end{enumerate}

Here is a construction and the needed uniformity in the third condition. Start with the original law. Replace the fields by smooth saturations equal to the fields on $[-B,B]$, constant beyond $B+1$ in absolute value, with derivative bounded by two. On each free ray restrict the coordinate to $[e^{-B^4},B^2]$, renormalizing the joint law. The means and their first derivatives converge in every finite Gaussian moment to the original ones. Indeed, on the saturated field range the relative errors of the two ray integrals, including moments of any fixed nonnegative integer order, are $O(e^{-c_0 B^4})$ for large $B$, by Gaussian tails and the lower bound $c_0/(1+B)$ for a free half-Gaussian integral after removing its value at zero. For the moment of order $j$ a corresponding lower bound is $c_j(1+B)^{-1-j}$, by integrating between $(1+B)^{-1}$ and $2(1+B)^{-1}$. On all fields the moments and first derivatives are bounded by fixed polynomials in $1+|z|+|w|$, by the truncated Gaussian moment bounds. The mean errors and derivative errors in any fixed finite moment are $O(e^{-c_1 B^2})$ with $c_1>0$ depending on that moment. The same bounds allow integration of log densities.

At the unmodified law $\|g\|_2=D\sqrt\mu=\mathbb E\partial_w m$. To ensure a strict inequality, move the score mean toward $\sqrt{q_b}z$ by a fraction $B^{-4}\psi(z,w)$, for a nonnegative smooth compactly supported function $\psi\le1$ with $\mathbb E\psi r^2>0$. Do this by multiplying each positive slack $\nu-y$ by the ratio of the desired to the old mean slack. The ratio is $1+O(B^{-4})$ with its first derivatives on this fixed compact set. The squared norm decreases by a positive constant times $B^{-4}+o(B^{-4})$, whereas the earlier errors were exponentially small in $B^2$. The strict derivative condition follows by convergence and \eqref{site:at}. The expression \eqref{sharp:cost} tends to \eqref{site:rate} since under the original law
\[
 \mathbb E h m=\mu D,\qquad
 \mathbb E\mathbb E_\pi\log(\gamma_{c+Dr,D}(y)/\gamma_{c,D}(y))=D\mu/2 .
\]

We record why the pair inequality is stable even at correlations near the endpoints. It suffices to treat nonnegative correlations. For fixed absolute correlations the factors attached to $J,J'$ in \eqref{site:Q} are products of identical one-site marks. Mehler expansion in both variables therefore has nonnegative squared coefficients, so taking absolute correlations only increases the integral. Equivalently apply the Gaussian kernel at the square root of each absolute correlation to the marked measure, then use Cauchy--Schwarz against its reflection. These expansions converge by Gaussian tails, or by the finite diagonal bound at every correlation below one.

For one centered, scaled coordinate and a fixed status, let $\omega$ be its law. At a pin $a$ one has $\sqrt{1-u^2}\,R_u(a,a)=e^{u a^2/(1+u)}$. For a free coordinate the integral of $R_u$ against two copies of $\omega$ is bounded by $\|d\omega/d\gamma\|_{L^2(\gamma)}^2$ by contraction of Gaussian averaging, with $\gamma$ standard normal. For a mixed pair use Cauchy--Schwarz at the square root of the correlation, allocating a factor $(1-u^2)^{1/4}$ to the pin. This gives the bound
\[
 (\log Q)_+\le C(1+z^2+w^2)
\]
uniformly for large $B$. Indeed free laws before centering are truncated Gaussian with location of size $O(1+|z|+|w|)$ and underlying Gaussian variance tending uniformly to one in the scaled units. Squaring the density and dividing by the standard normal leaves a negative quadratic with coefficient bounded away from zero. Their normalizers and branch probabilities have logs bounded in absolute value by $C(1+z^2+w^2)$. For nonnegative correlations each identical-status term has a normalized pin factor at least one and a free-free integral at least one by Mehler's expansion. Thus $Q\ge P^2+(1-P)^2\ge1/2$ with $P$ the active probability at this site. For each fixed field the free densities relative to $\gamma$ converge in $L^2(\gamma)$ by dominated convergence. This yields uniform convergence in $u,v\in[0,1)$ for the free-free terms. For the mixed terms near one apply the functional
\[
 f\longmapsto (1-u^2)^{1/4}\int R_u(a,x)f(x)\,d\gamma(x)
\]
to the free density relative to $\gamma$. On any fixed Hermite polynomial the factor $(1-u^2)^{1/4}$ sends its value at the bounded pin to zero uniformly as $u\uparrow1$. Indeed the squared functional norm is $(1+u^2)^{-1/2}\exp(u^2 a^2/(1+u^2))$ by the Gaussian semigroup identity. Polynomial approximation and the contraction bound give the same conclusion for the convergent family of free densities. The pin-pin formula is continuous through one. Thus the integrated logs converge uniformly away from the origin.

Near zero the logs and their first two derivatives converge by dominated differentiation. More explicitly, on a sufficiently small fixed complex polydisk the density ratios and their derivatives through order three are bounded by a polynomial times $\exp(\delta(L^2+{L'}^2+V^2+{V'}^2))$, with $\delta$ arbitrarily small on reducing the radius. For a half-normal with shifted center $a$, truncation as here, its exponential square moment at small $\delta$ is bounded by $C\exp(C\delta a^2)$ times a polynomial in $1+|a|$. This follows by using the unconditional density when the location is positive and stochastic domination by the zero-location truncated normal for negative locations. Translations by the site means preserve this bound with a larger $C$. For real nonnegative correlations near zero Jensen applied to the log kernel gives $\log Q\ge-C\delta(1+z^2+w^2)$ on a sufficiently small square. These bounds dominate the real log derivatives integrably. The constant and linear terms are zero by exact centering. Taylor's formula now gives the third condition after increasing $B$. Fix such a law for the rest of the proof.

\subsection{The weighted count in the auxiliary law}

Condition on the Gaussian fields of \eqref{tap:plant} only. On edge $ij$ the matrix has the law
\[
 M_{ij}=\frac{a_i U_j^\top}{n}+\frac{\kappa V_i w_j^\top P_{U_j}}n+
 \frac1{\sqrt n}\Sigma_i^{1/2}G P_{U_j},\qquad
 a_i=z_i+\kappa d_j V_i,\qquad
 \Sigma_i=I-\kappa^2 V_i V_i^\top/n ,
\]
where $G$ now has standard normal entries. The two fresh matrices are independent. Here $V_i$ is an axis from \eqref{tap:axes}, distinct from the centered scalar score in \eqref{site:Q}. Use the site laws above with finite-sample means
$\bar x_j=\sqrt{q_b}\,U_j$, $\bar y_i=\sqrt{q_b}\,a_i$. Thus $M_{ij}\bar x_j=\bar y_i$ exactly.
With probability tending to one these means differ uniformly from $m_0,y_0$ at the given fields by $o(1)$, by the law of large numbers with $O_{\mathbb P}(n^{-1/2})$ errors for the empirical normalizations and the $O_{\mathbb P}(\sqrt{\log n})$ maximum of Gaussian coordinates. We can realize them by multiplying the two positive free variables by factors tending uniformly to one. Before this scaling, shift each active probability on a given side by the same $o(1)$ so their sum equals $np_b$, and change each inactive probability by the opposite amount, and include that change when computing the two scale factors. This preserves positivity and all compact bounds. Write $\pi_{ik}$ for the resulting density at site $k$ of player $i$. All laws below are on typical sequences of fields. The empirical averages of continuous kernel expressions and of the bounded log-density expectations converge to the scalar averages. This follows by the law of large numbers, uniform continuity on the bounded parameter ranges after saturation, and the uniform changes just described. For kernel derivatives on compact correlation sets use finite nets. The fields $w_i,V_i$ have bounded normalized squared norms and maxima $O(\sqrt{\log n})$ on these sequences.

Use the product law of the $2n$ independent sites and condition on the event $E$ that the two sums of the activity indicators agree. Denote its probability by $b_n$. Then $b_n\asymp n^{-1/2}$. Indeed, Fourier inversion for the difference of the Bernoulli sums has integrand of modulus at most $\exp(-cn\sin^2(t/2))$ and, at $t=u/\sqrt n$, a centered Gaussian limit with variance bounded away from zero. The same proof gives a bound $C/\sqrt n$ at any integer after changing any one summand or removing a bounded number of them. We will also use this fact for two copies. If all four outcomes of the two labels at each site have probability at least a fixed positive constant, Fourier inversion in two variables gives an upper bound $C/n$ by comparing the pairs of outcomes differing by one coordinate.

At a positive-payoff equilibrium scale the strategies so that both tied scores equal $\nu$. This determines $x_1,x_2$ uniquely, and $y_i=M_{ij}x_j$. Other equilibria receive weight zero. Put
\[
 e_j=P_{U_j}x_j,\quad D_j=\|e_j\|^2/n,\quad
 H_i=a_i\langle U_j x_j\rangle+\kappa V_i\langle w_j e_j\rangle .
\]
Here the bracket is the empirical mean of coordinatewise products. The density $p_i(y_i\mid x_j)$ of the score vector is normal with mean $H_i$ and covariance $D_j\Sigma_i$. Retain only the following restrictions.
\begin{itemize}
\item Use the supports of the site laws. Keep the common support fraction within $o(1)$ of $p_b$, both $D_j=D_0+o(1)$, and $\|x_j-\bar x_j\|^2/n=D_0+o(1)$.
\item Keep the inner products of $x_i-\bar x_i$ and $y_i-\bar y_i$ with each relevant unit vector from $U_i,w_i,V_i,a_i$ bounded by $C\log n$ in absolute value. It suffices to use each listed vector divided by $\sqrt n$ and the unit vectors of an orthonormal basis of their span.
\item Require
\[
 \frac1n\log\frac{\prod_i p_i(y_i\mid x_j)}{\prod_{i,k}\pi_{ik}(x_{ik},y_{ik})}
 +p_b(\log p_b-1)=s_b+o(1).
\]
\end{itemize}
Here and below a shrinking tolerance is chosen sufficiently slowly for each fixed approximation. These restrictions have probability $1-o(1)$ under the site law given $E$. Bounded independent summands concentrate exponentially at fixed accuracy and the inner products have tails $C\exp(-c\log^2 n)$ by the bounded variable inequality. Dividing by $b_n$ preserves these conclusions. The mean correction $H_i-\bar y_i$ lies in the stated span and is $O(\log n)$ in norm. The difference $\Sigma_i^{-1}-I$ is rank one of bounded norm, so it changes the log density by $O(\log^2 n)$ on the cuts. This verifies the log restriction from \eqref{sharp:cost}, using concentration also for the sum of the bounded log densities.

Write $I_i$ for the support of $x_i$, $k=|I_i|$, $J_i=|\det ((M_{ij})_{I_i,I_j})|$. Put $j_b=p_b(\log p_b-1)/2$. Pick a small fixed $\delta>0$ such that $s_b-4\delta>s_*-\epsilon$ and $s_b-4\delta>0$. The contribution of a retained equilibrium is
\begin{equation}\label{sharp:mark}
 W=\frac{\prod_{i,k}\pi_{ik}(x_{ik},y_{ik})}
 {\prod_i p_i(y_i\mid x_j)\max(J_i,e^{n(j_b-\delta)})}.
\end{equation}
Its maximum is at most $\exp[-n(s_b-2\delta-o(1))]$. Denote the sum by $Y$. For fixed supports, the equations for the positive coordinates of $x_j$ are $(M_{ij}x_j)_{I_i}=\nu{\bf1}$. Changing variables for their zeros contributes $J_i$ on each side. The active equations have full rank in the noise at the retained points because $D_j>0$ and $\Sigma_i>0$. The area formula justification is the one in Section~\ref{tap:sec}. It follows exactly that
\begin{equation}\label{sharp:one}
 \mathbb EY=b_n\,\mathbb E_{\rm sites\mid E}
 \left[{\bf1}_{\rm retained}\,\mathbb E_{\rm reg}
 \prod_i\min(1,J_i e^{-n(j_b-\delta)})\right].
\end{equation}
The inner law is Gaussian regression given the scores. Almost surely there is at most one counted solution per support pair. In fact restriction of $P_{U_j}$ to any support omitting a fixed fraction of coordinates is injective, because $U_j$ has entries bounded below by a positive constant. Thus the conditional matrix restricted to these columns has a density.

\paragraph{The determinant cuts.}
Given the scores, rotate the active input coordinates so that the first column is in the direction of $x_j$. Its image on the active rows is $\nu{\bf1}/\|x_j\|$. Project those rows orthogonally off ${\bf1}$. The other $k-1$ columns, in the resulting square matrix, have Gaussian noise with row covariance the compression of $\Sigma_i$, up to the scale $1/n$. The input covariance is the compression to the tangent of $P_{U_j}-e_j e_j^\top/\|e_j\|^2$. It is bounded below by a fixed positive multiple of the identity. Indeed for $z$ supported on $I_j$ and orthogonal to $x_j$ the form equals
\[
 \min_{t\in\mathbb R}\|P_{U_j}(z+t x_j)\|^2
 \ \ge\ \frac{\|(U_j)_{I_j^c}\|^2}{n}\|z\|^2
\]
by Cauchy--Schwarz on $I_j$ and the lower bound on the coordinates of $U_j$. Both compressions have all but a bounded number of eigenvalues equal to one. After whitening, $J_i$ dominates in stochastic order
\[
 C^{-1}n^{-(k-1)/2}\prod_{a=1}^{k-1}\chi_a
\]
with independent variables. The first column length stays bounded below. For the other columns successive distances dominate central chi variables by the centered Gaussian ball inequality, regardless of their deterministic shifts. For $a>2$ use
$(\mathbb E\chi_a)^{1/2}\mathbb E\chi_a^{-1/2}\le(a/(a-2))^{1/4}$, by Jensen and the inverse second moment, and the two remaining negative half moments are finite. Stirling's formula gives
$\log(n^{-(k-1)/2}\prod_{a<k}\mathbb E\chi_a)=n(j_b+o(1))$.
Thus the determinant cut fails with probability $e^{-\Omega_\delta(n)}$. In particular $\mathbb EY/b_n\to1$. Thus on typical field sets, for all sufficiently large $n$,
\[
 Z_n=e^{n(s_b-3\delta)}Y\le N_n,
 \qquad n^{-1}\log\mathbb E[Z_n\mid\text{fields}]=s_b-3\delta+o(1).
\]
Set this weighted count to zero outside the typical sets. The deterministic rescaling cancels in normalized pair ratios. We work with $Y$ below to avoid large exponential factors.

\subsection{The full pair integral}

Couple two fresh pairs of matrices conditionally on the same fields, with entrywise noise correlation $t$, $|t|<1$. Use primes for the second copy. Define
\[
 u_j=\frac{e_j^\top e'_j}{\|e_j\|\|e'_j\|},\quad
 v_i=t u_j,\quad
 Z_i=\Sigma_i^{-1/2}(y_i-H_i)/\sqrt{D_j} .
\]
The letter $u_j$ in this subsection denotes an overlap, distinct from the function in \eqref{tap:axes}. The pair identity, obtained from two copies of the change of variables, reads
\begin{equation}\label{sharp:two}
 \frac{\mathbb E Y Y'}{b_n^2}
 =\mathbb E_{2}\left[
  {\bf1}_{\rm both\ retained}\prod_{i,k} R_{v_i}(Z_{ik},Z'_{ik})\,
     \mathbb E_{\rm reg}\mathcal D\right] .
\end{equation}
Here $\mathbb E_2$ samples two independent site arrays each given $E$, and $\mathcal D$ is the product of the four determinant cuts, each between zero and one. Whitening reduces the score covariances to the two-dimensional correlation blocks at each site. For fixed $n$ the left side extends continuously to both endpoints by boundedness and $L^2$ approximation by continuous functions.

\paragraph{Near-singular correlations.}\label{sharp:near}
Conditional on both support labels the free input densities are bounded by a constant on an interval of fixed length. For an input support pair of sizes $k,k'$ sharing $a$ labels, the probability with the retention restrictions that $1-|u|<x$ is at most
\[
 e^{Cn}x^{(k+k'-a-1)/2}\qquad(0<x<1).
\]
Indeed $P_U$ is bounded below on the union since $2p_b<1$. Thus small angle for the projected directions forces small angle up to a fixed factor for the original positive vectors, by comparing Gram determinants. In polar coordinates their joint direction density is bounded by $e^{Cn}$ relative to two unrestricted uniform directions, using radii at most $C\sqrt n$, sphere areas and the bounded densities. The first direction must have all but $O(x)$ of its squared mass on the common coordinates, and the next must be in a cap of squared radius $O(x)$ around its normalized projection. The beta laws for these squared masses give powers $(k-a)/2$ and $(k'-1)/2$. Their normalizing constants cost at most $e^{Cn}$ by integrating over $[1/4,3/4]$. For $a=k$ drop the first cost, and for $a=0$ the angle has a fixed lower bound.

Conditional on labels the free scores are independent of all free strategy coordinates. At fixed strategies the joint Gaussian density divided by the two marginal densities is exactly the product of $R$'s in \eqref{sharp:two}. On the cuts both marginal densities are at least $e^{-Cn}$ since $D_j$ is bounded below, $\Sigma_i^{-1}$ has bounded norm and all vector norms are $O(\sqrt n)$. Drop free score restrictions and integrate the joint Gaussian over the free scores, bounding the free site densities by $C$ each. The pinned density that remains is at most
\[
 e^{Cn}\prod_i (1-t^2u_j^2)^{-a_i^*/2},
 \qquad a_i^*=|I_i\cap I'_i| .
\]
Indeed, after scaling by $\sqrt{D_j},\sqrt{D'_j}$ the covariance dominates $(1-\kappa^2)$ times the independent-row correlated-pair covariance. Its principal minor on the pins has one factor $1-t^2 u_j^2$ per common pin before this constant loss.

Fix a small $\delta_0>0$. If either support differs by more than $\delta_0 n$ coordinates between copies, then
$k+k'-a_1^*-a_2^*>\delta_0 n/2$. For large $n$ the exponent gap in the preceding tail integration is at least $\delta_0 n/5$ on both sides. Consequently the contribution with either $1-|u_j|<\eta$ is bounded by $e^{Cn}\eta^{\delta_0 n/5}$ up to a polynomial, using the independent direction estimates on the two sides given labels. If both supports differ by at most $\delta_0 n$, there are at most $(\sum_{h\le\delta_0 n}\binom nh)^2$ second labels per first label. Returning to the actual count, their contribution divided by $b_n^2$ is at most that number times $\max W\,\mathbb EY/b_n^2$. Choose $\delta_0$ small, then $\eta$ small. This proves an exponentially negligible contribution for the whole near-singular region uniformly in $t$.

\paragraph{A summable estimate on the remaining correlations.}
On $|u_i|\le1-\eta$ let
$L_{ik}=\sqrt\lambda(x_{ik}-\bar x_{ik})$, $V^0_{ik}=(y_{ik}-\bar y_{ik})/\sqrt{D_0}$.
We claim that the integrals in \eqref{sharp:two} over
$\max_i\sqrt n |u_i|>K$ vanish uniformly as first $n$ and then $K$ tend to infinity. Here are the details.

First, replacing $Z_i$ by $\sqrt{D_0/D_j}\,V_i^0$ in the log kernel costs at most $C_\eta |v_i|\log^2 n$ since all corrections are in the fixed spans of the cuts, with the corresponding projections of both score vectors bounded by $C\log n$. In the mixed inner product between copies the new coefficient is multiplied by $D_0/\sqrt{D_j D'_j}=1+o(1)$. Bound by the larger of the two exponents obtained using deterministic endpoints $1\pm\epsilon_n$, where $\epsilon_n\to0$. The changes in squared norm terms cost only $o(n)v_i^2$. This gives a sum of at most four positive integrands having deterministic scale adjustments in the mixed terms.

Next insert on each side the factors in \eqref{site:Q} missing from the score kernel, with $u=u_i$, $v=v_i$. In the exponential of $R_{u_i}(L,L')$ summed over all sites, the numerator before division by $1-u_i^2$ is
\[
 \lambda\{u_i e_i^\top e'_i-u_i^2(\|e_i\|^2+\|e'_i\|^2)/2\}
  + O(|u_i|\log^2 n)
 =o(n)u_i^2+O(|u_i|\log^2 n).
\]
This uses the retained projected lengths and the identity defining $u_i$. The remaining normalization factors over both players multiply to
$\prod_i [(1-t^2u_i^2)/(1-u_i^2)]^{(k+k')/4}\ge1$
since the support sizes match. Thus the actual product is bounded above by the modified site products times
$\exp(o(n)\sum_i u_i^2+C_\eta\sum_i |u_i|\log^2 n)$, summing over the endpoint choices.

For fixed nonrandom $u_1,u_2$ in the compact range the independent-site integral of each modified product is at most $\exp(-c n\sum_i u_i^2)$. Indeed the log integral is the sum of the finite-site versions of $\log Q$. The empirical averages converge with their first two derivatives on this compact square. At zero the value and both first derivatives vanish exactly, including with the scale adjustments, by centering each of the two free random variables with its site mean (averaging over its label). Use Taylor at zero and the strict scalar bound elsewhere. Under the product tilted by these factors the four label combinations at every site have probabilities bounded below, since all weights are bounded above and below for fixed $\eta$ and fixed approximation. Thus restricting to the two label equalities and dividing by $b_n^2$ costs a bounded factor by the Fourier estimate.

To justify using the actual random overlaps, partition the compact square into rectangles of side at most $n^{-1/2}$, using a uniform mesh comparable to this length. The log product for each fixed sample has all pure second derivatives bounded by $C_\eta n$, uniformly also for $|t|\le1$. Successive linear interpolation bounds its supremum in the rectangle by the largest vertex value plus a constant. Exponentiate and sum vertex contributions, dropping the rectangle indicator only after this step. The earlier error exponent is absorbed into half the negative quadratic plus a constant by completing squares. The resulting bound per rectangle is $C_\eta e^{-c_\eta n\inf \sum_i u_i^2}$. Its lattice sum has the claimed vanishing tails.

\subsection{The limiting kernel and probability upgrade}

Under the two site arrays given the label equalities, put
\[
 X_i^{(n)}=\frac{(x_i-\bar x_i)^\top(x'_i-\bar x_i)}{\sqrt n\,D_0},
 \qquad B_i^{(n)}=\frac{(V_i^0)^\top(V_i^0)'}{\sqrt n}.
\]
They converge jointly to two independent copies $(X_i,B_i)$ of a centered Gaussian vector with covariance
\[
 C_0=\frac1{D_0^2}
 \begin{pmatrix}
 \mathbb E(\operatorname{Var}_{\pi_0}x)^2&
 \mathbb E(\operatorname{Cov}_{\pi_0}(x,y))^2\\
 \mathbb E(\operatorname{Cov}_{\pi_0}(x,y))^2&
 \mathbb E(\operatorname{Var}_{\pi_0}y)^2
 \end{pmatrix}.
\]
For precision, before conditioning, the bounded independent triangular array has the ordinary characteristic function expansion at arguments of order $n^{-1/2}$. All covariances of the four statistics with the label differences are zero by centering in the other copy. Fourier inversion in the two integer differences therefore gives the same Gaussian limit after conditioning. To dominate the integral for any fixed test frequency of the four statistics, square the modulus of the individual characteristic function and compare independent draws differing by just one label. The inequality $1-\cos(a+b)\ge(1-\cos a)/2-b^2$ gives the bound $C\exp[-cn\sum_l\sin^2(\theta_l/2)]$ on the product, since the perturbing phase is $O(n^{-1/2})$ per site. The same argument with a real exponential tilt of size $O(n^{-1/2})$ and the uniform Fourier bound for the tilted label probabilities gives bounded exponential moments of every fixed linear statistic, uniformly in $n$. Here each single-site log moment generating function is $O(1/n)$ by centering.

The projection cuts give $X_i^{(n)}=\sqrt n\,u_i\sqrt{D_iD_i'}/D_0+O(\log^2 n/\sqrt n)$. Thus on bounded $\sqrt n\,|u_i|$ we have $\sqrt n\,u_i=X_i^{(n)}+o(1)$ on the cuts, and
$\|V_i^0\|^2/n\to b_0=\mathbb E\operatorname{Var}_{\pi_0}y/D_0$ in probability. The two determinant cuts per side may still be removed in this range. To see this, given the two score columns the first input covariance on the tangent is the compression of
\[
 P_{U_j}-d d^\top-
 \frac{t^2(d'-u_jd)(d'-u_jd)^\top}{1-t^2u_j^2},
 \qquad d=e_j/\|e_j\|,\quad d'=e'_j/\|e'_j\|.
\]
This follows by regressing first on the own score then the residual second score. Except for a set of site probability $o(1)$, the two columns $U_j/\sqrt n,d'$ restricted to the complement of $I_j$ have Gram minimum eigenvalue bounded below by a fixed positive constant. Indeed replace $d'$ by $(x'_j-\bar x_j)/\sqrt{nD_0}$ with $o(1)$ norm error. The diagonal empirical sums on that complement have positive lower bounds in expectation by the lower bounds on inactivity, strategy mean and variance. The cross sum has zero expectation by independence of copies. Bounded-summand concentration and the polynomial conditioning cost prove the assertion. Thus projection off these columns is bounded below on the support. Projecting additionally off the part of $x_j$ perpendicular to them preserves this lower bound on the tangent, by minimizing over multiples of $x_j$. This is the displayed covariance at $|t|=1$, which is smaller than or equal to that at any $|t|<1$. The same reasoning works for the other copies. The previous negative-moment argument applies. On the cuts and bounded $\sqrt n\,|u_i|$, the score product is bounded by $C_K\exp(C_K\sum_i|B_i^{(n)}|)$ by the displayed density ratio and the projection estimates. Use Cauchy--Schwarz and the exponential moment bound to remove exceptional sets there. Replace the kernel by its bounded-overlap asymptotic expression before dropping any retention indicators. Truncation boundaries for $X_i$ have Gaussian probability zero.

Consequently along any sequence $t_n\to t$ in $[-1,1]$ with $|t_n|<1$, the limit of \eqref{sharp:two} is
\begin{equation}\label{sharp:limit}
 F(t)=\mathbb E\exp\left\{\sum_{i=1,2}
 \left(t X_j B_i +t^2(1/2-b_0)X_j^2\right)\right\}.
\end{equation}
Indeed expand the log Gaussian ratio on the bounded range and use the preceding uniform integrability, then the summable estimate to remove that range. The expansion error from the mean and whitening is $O(n^{-1/2}\log^2 n)$ on each fixed bounded range. The normalizations $D_j$ in the cross terms converge to $D_0$. This proves the limit including approaching the two endpoints, and shows it is finite. A Gaussian integral of a real quadratic exponential is finite only when its resulting precision is positive definite on the Gaussian support. By compactness that condition has a uniform strict margin here, so $F$ is holomorphic on a complex neighborhood of $[-1,1]$. The sequential statement and continuity at fixed $n$ imply uniform approximation there on the real interval, including its endpoints.

In fact the limit is bounded and analytic on a disk of radius greater than one. To check the constants put $a=(C_0)_{11}$, $b=(C_0)_{12}$, $c=(C_0)_{22}$ and $H=a(1-2b_0+c)$. This last number is nonnegative since $1-2b_0+c$ is the mean squared deviation of the conditional score variance divided by $D_0$ from one. Regressing $B_i$ on $X_i$ and integrating the residual Gaussian first gives a precision matrix for the standardized $X_i$ with diagonal $1-t^2(H-b^2)$ and off-diagonal $-2tb$. Hence
\[
 F(t)=\prod_{\pm}(1-t^2(\sqrt H\pm b)^2)^{-1/2}.
\]
At the original law $\sqrt H+b$ equals the left side of \eqref{site:at}. It remains below one after a sufficiently close approximation by moment convergence. This independently checks the endpoint margin. Apply Lemma~\ref{lem:rotation} conditionally to $Y/b_n$ using \eqref{sharp:one} and \eqref{sharp:limit}. It gives $Y\ge b_ne^{-n\delta}$ with probability tending to one. All arguments hold along any typical sequence of fields, or equivalently one may extract an almost surely typical subsequence from every subsequence. Dividing by the maximum weight in \eqref{sharp:mark} proves the required count in the auxiliary law. Theorem~\ref{tap:transfer} transfers the event, which depends only on the game, to ordinary independent Gaussian matrices. This completes the proof of Theorem~\ref{th:sharp}.
\section{A four-variable sufficient condition for the sharp upper bound}\label{sharp:sec}

We work at $\kappa=1$ in Theorem~\ref{tap:transfer}. The argument below
reduces an upper bound on the count to an inequality involving only
ordinary expectations of two independent standard normal variables.
We give the precise domain because a small support or a mean strategy
coordinate far from its usual value can be discarded before applying transfer.
Several letters of earlier sections are reused below with local meanings, stated where they are introduced: $Q$ is a score derivative (not the pair test of Section~\ref{sec:site}), $L$ a function of $t$, $I$ an interval as well as an active set, $P$ a site probability as well as a projection, $r$ a multiplier, and $\gamma$ a fixed number near $.756$ in Section~\ref{sec:global} and $v/\sqrt d$ in Section~\ref{uq:sec}, while $\gamma_{c,d}$ is a normal density.

\subsection{Parameters and the inequality}

Use the site law of Section~\ref{sec:site}, now normalizing
$\mathbb E\langle x^2\rangle=1$. The parameters
$D_*,\lambda_*,\mu_*,\nu_*,p_*,\phi_*$ in this section refer to that
normalization. Explicitly, take $D,q_0,q_1,\lambda,\mu,\nu,p$ from the
unit-mean solution (with the subscript $\mathrm m$ suppressed here) of Lemma~\ref{amp:cert} and put
\[
 D_*=D/q_1,\quad B_*=\sqrt{q_0/q_1},\quad
 \lambda_*=q_1\lambda,\quad \mu_*=q_1\mu,\quad
 \nu_*=\nu/\sqrt{q_1},\quad p_*=p,\quad \phi_*=\tfrac12\log p_* .
\]
In particular $D_*=1-B_*^2$.
Further write $T_*=\sqrt{\mu_*}$, $A_*=D_* T_*$, $z_*=B_*+A_*$.
Here $T_*$ is a field coefficient. The tie threshold is $\nu_*$.
For arbitrary site parameters use the notation
\begin{align*}
 K(c,h,d,\nu,\lambda,\phi)&=
  \Phi((\nu-c)/\sqrt d)
   +e^\phi\gamma_{c,d}(\nu)\int_0^\infty e^{-\lambda x^2/2+hx}\,dx,\\
 \Pi(c,h,d,\nu,\lambda,\phi)&=\partial_\phi\log K(c,h,d,\nu,\lambda,\phi).
\end{align*}
Here $\gamma_{c,d}$ is the normal density of mean $c$ and variance $d$.

Let $Z,H$ be independent standard normals. A subscript $*$ on a site
expectation means the parameters $(B_*Z,T_*H,D_*,\nu_*,\lambda_*,\phi_*)$.
Define
\[
 M=\frac{(\partial_h\log K)_*}{B_*},\qquad
 Q=-\frac{(\partial_c\log K)_*}{T_*},\qquad
 S_*=2\mathbb E(\log K)_* .
\]
Thus $M$ is positive and $Q$ is a signed score derivative. The scalar
identities give $\mathbb E M^2=\mathbb E Q^2=1$, $\mathbb E Q=0$,
$\mathbb E\Pi_*=p_*$ and $\lambda_*-D_*\mu_*=p_*$.
In this normalization the functional of Lemma~\ref{amp:cert}
is precisely $S_*$. Scaling preserves $K$ because the factor in the
strategy integral cancels the factor in the tie density.

The domain consists of a box and two auxiliary variables,
\begin{equation}\label{sharp:box}
 (s,w,y,\nu)\in\mathcal B=
 [-.71,.46]\times[0,.88]\times[-.71,.71]\times[.63,.98],
 \qquad \lambda>0,\quad r\in\mathbb R .
\end{equation}
With $d=1-w^2$ put
\[
 c=wZ+drQ,\qquad h=T_* H+s(M+H),\quad
 \ell=\log K(c,h,d,\nu,\lambda,\phi_*),\quad
 P=\Pi(c,h,d,\nu,\lambda,\phi_*).
\]
Define $I=[\sqrt{.25},\sqrt{.38}]$ and
\[
 L(t)=\tfrac12\left[(t-\sqrt{p_*})^2-\operatorname{dist}(t,I)^2\right].
\]
The expression to bound is
\begin{align}
 U(s,w,y,\nu,\lambda,r)
   ={}&\lambda/2-s z_*-s^2-T_*y-(w+y-z_*)^2/4
          +(y+dr)^2/(2d)\notag\\
      &+\mathbb E\ell-p_*/2+L(\mathbb E P/\sqrt{p_*}).
 \label{sharp:U}
\end{align}

\begin{theorem}\label{sharp:thm}
Set
\[
 F=\sup_{(s,w,y,\nu)\in\mathcal B}
          \inf_{\lambda>0,\ r\in\mathbb R} U(s,w,y,\nu,\lambda,r).
\]
For every $\epsilon>0$,
\[
 \Pr\{n^{-1}\log N_n>\max(.2771,2F)+\epsilon\}\longrightarrow0 .
\]
In particular, $F\le S_*/2$ suffices for the sharp upper bound.
\end{theorem}

At $(s,w,y,\nu,\lambda,r)=(0,B_*,A_*,\nu_*,\lambda_*,0)$ the value
of \eqref{sharp:U} is $S_*/2$ and all six first derivatives vanish.
For the $s$ derivative use $\mathbb E H(\partial_h\log K)_*=A_*$
by Gaussian integration by parts. For $w$ use
$\mathbb E Z(\partial_c\log K)_*=-B_*\lambda_*$
and the heat equation $2K_d=K_{cc}$, giving
$2\mathbb E(\partial_d\log K)_*=-\lambda_*+\mu_*$.
The other four derivatives use the scalar identities above and
$\mathbb E\langle x^2\rangle_*=1$. The derivative of $L$ vanishes there.
The global inequality will follow from a local Hessian check and a separate cover. At fixed primal variables the objective is convex in $(\lambda,r)$ by the log integral argument in Section~\ref{sec:global}. The quadratic in $r$ cancels exactly. Thus at the designated primal point the stationary multipliers attain the infimum, in particular $F\ge S_*/2$.

\subsection{Removing the exterior in the ordinary law}

Use $p=k/n$ for the common support fraction, and use strategies
$x_i$ of norm $\sqrt n$ so that $M_{ij}x_j$ gives scores in the
original unit-direction scale. Denote the tie threshold on side $i$
by $\nu_i$. Keep only solutions with
\begin{equation}\label{sharp:keep}
 .26\le p\le.36,\qquad .63\le\nu_i\le.98,
 \qquad \langle x_i\rangle\le.492\quad(i=1,2),
\end{equation}
where angle brackets on vectors denote empirical averages.

Here are the numerical details of the exterior bound. Write
$b=\sqrt{2/\pi}$, $J_z(u)=2\log(\Phi(u)+e^{z-u^2/2}/2)$
as in Section~\ref{sec:cert}. The unconditional version of
\eqref{eq:rice} gives exponent at most $g(p,\nu_1)+g(p,\nu_2)$
with the two positive directions uniform and independent.
Indeed the tangent columns are independent of all scores and the
mean Jacobian is $j_k$. The two support conditions involve $A$ and $B$ separately, so the expected number of equilibria on a support pair is the product of the two probabilities. The two normal integrals over thresholds
cost subexponential factors after maximizing their exponents.
For example the logarithm of each integrand has second derivative
at most $-k$, since $\log\Phi$ is concave, so the same estimate
holds on either tail by centering the Gaussian bound at its
constrained maximum. For exterior $p$ take $z=-.1,.1$ at
$p=.26,.36$ respectively. Both bounds $J_z(be^{-z})-2zp$
are below $.27701$ and improve beyond those endpoints. For
$u=.63,.98$ both values $(J_0(u)+J_0(b))/2$ are below $.27692$.

The uniform positive direction on its support has
$\langle x_i\rangle=\sqrt{p/r_{\rm dir}}$ with direction variable
$r_{\rm dir}=D_k^{-2}$ of \eqref{eq:old}. By \eqref{eq:I} the exponential cost per active coordinate for this upper tail satisfies
\[
 I_{\rm tail}(r_{\rm dir})\ge
  \tfrac12(1/\sqrt{r_{\rm dir}}-b)-.035/4.
\]
Thus for $\langle x_i\rangle\ge.492$, using the direction cost
on this side only and $z=.09$ gives exponent at most
\[
 J_z(be^{-z})-2zp-.246\sqrt p+(.5b+.035/4)p .
\]
It is convex on $[.26,.36]$, and both endpoint values are below $.27627$.
The script \texttt{exterior.py} checks these comparisons in rational
arithmetic. It integrates the alternating series for $e^{-x^2/2}$
through degree $20$ for the CDF upper bounds. The exponential comparisons
use Taylor polynomials through degrees $13$ and $14$, with twice the
next term added to the upper bound for positive arguments below one.
Markov's inequality and summation over $k$ now bound the discarded
count by $e^{.2771n}$ with probability tending to one.

\subsection{The conditional score law}

\begin{proof}[Proof of Theorem~\ref{sharp:thm}]
Apply Theorem~\ref{tap:transfer} with $u=M$, $v=-Q$ and $\kappa=1$.
The regularity assumptions follow from the two truncated Gaussian
integrals, as for \eqref{site:root}. Their means grow at most linearly.
The derivative symmetry gives $u_Z=v_H$, and \eqref{tap:at}
is exactly the contraction check of Lemma~\ref{amp:cert}.
Condition on the four Gaussian fields $(Z_i,H_i)$ of the auxiliary law.
Use $U_i=M_i/\langle M_i^2\rangle^{1/2}$ and
$Q_i^{(n)}=Q(Z_i,H_i)/\langle Q(Z_i,H_i)^2\rangle^{1/2}=-V_i$.
For each direction define
\[
 b_i=\langle U_i x_i\rangle,\qquad a_i=\langle H_i x_i\rangle,
 \qquad s_i=(b_i+a_i-z_*)/2 .
\]
With probability tending to one, all retained directions satisfy
$0\le b_i\le.88$, $|a_i|\le.71$. Indeed,
$\mathbb E M=1/\sqrt{q_0}>.847$ in terms of the unit-mean solution.
If $m=\langle U_i\rangle\ge.847$ and $c=\langle x_i\rangle\le.492$,
Cauchy--Schwarz gives
$b_i\le mc+\sqrt{(1-m^2)(1-c^2)}<.88$.
Also $|a_i|$ is bounded by the larger empirical root mean square of
the positive and negative parts of $H_i$, both converging to $1/\sqrt2$.
Since $.688<z_*<.691$, this gives $s_i\in[-.71,.46]$.
All the typical field estimates used below hold simultaneously by
the law of large numbers.

On edge $ij$ abbreviate $w=b_j$, $y=a_j$, $d=1-w^2$ and
$Q_n=Q_i^{(n)}$. Equation~\eqref{tap:plant} gives the score law
\[
 M_{ij}x_j \ \stackrel{\rm law}=\ wZ_i-\tilde y Q_n
            +\sqrt d\,P_{Q_n}g,\qquad
 \tilde y=y+w(d_j-\langle H_j U_j\rangle)=y+o(1),
\]
where $g$ is standard Gaussian and $d_j$ is defined in
\eqref{tap:axes}. The error is uniform since Gaussian integration by
parts gives $\mathbb E u_H=\mathbb E Hu$.
Equivalently, for every $r\in\mathbb R$ take independent variables
$S_l$ with means $c_l=wZ_{il}+dr Q_{n,l}$ and variance $d$,
conditioned on
\[
 R=n^{-1/2}\sum_l Q_{n,l}(S_l-wZ_{il})=-\sqrt n\,\tilde y.
\]
The unconditioned law of $R$ is $N(\sqrt n\,dr,d)$.

Let $I_i$ be the active set on side $i$. There exist constants
$0<c_0<C_0$ such that with probability tending to one more than
$.36n$ indices have $c_0<|Q_{n,l}|<C_0$ and $|Z_{il}|<C_0$.
Indeed $Q$ is real analytic and nonzero almost surely, as follows
also from the explicit formula for $\partial_c K$ at fixed $H$.
Choose any such index outside $I_i$ and solve the scalar constraint
on $R$ for that coordinate. Its density including the change of
variables is at most $\sqrt n/(c_0\sqrt{2\pi d})$.
Its inactive probability under the independent law is bounded away
from zero for bounded $r$. Dividing by the density of $R$ proves
that the conditional active density at the common threshold, integrated
over all inactive scores below it, is at most
\begin{equation}\label{sharp:score}
 C\sqrt n\,\exp\{n(\tilde y+dr)^2/(2d)\}
 \prod_{l\in I_i}\gamma_{c_l,d}(\nu_i)
 \prod_{l\notin I_i}\Phi((\nu_i-c_l)/\sqrt d).
\end{equation}
The selected inactive index ensures nonsingular active score density.

\paragraph{The Jacobian.}
In the auxiliary law mark the count by the event that both operator
norms are at most a sufficiently large fixed constant $C_1$.
This event has probability tending to one by \eqref{tap:plant} and
the standard Gaussian norm bound. The zero-count formula applies
on each positive sphere of radius $\sqrt n$ in ordinary surface
measure and in $d\nu_i$. For clarity, $P_{U_j}$ is injective on
each active coordinate subspace since $U_j$ is strictly positive,
and the row projection is nonsingular after restriction by the
inactive index just chosen. Thus every active submatrix has a density.
The formula follows as in \eqref{eq:rice}, using the active score
equations on charts, also with the operator mark.

Conditional on all the scores, the remaining matrix on edge $ij$ is
a deterministic mean of rank at most three plus
$P_{Q_n}G_{ij}P_{\{U_j,x_j\}^\perp}$.
The mean consists of the two prescribed terms of \eqref{tap:plant}
and one column fixed by the scores. It has bounded norm whenever
the mark is possible, since $\|P_{U_j}x_j\|=\sqrt{nd}$,
$d\ge 1-.88^2$ and the score norm on the mark is at most $C_1\sqrt n$.
Drop the mark after imposing this mean bound: on the mark all scores have norm at most $C_1\sqrt n$, so on the event where the mean bound holds the expected absolute determinant restricted to the mark is at most the conditional expected absolute determinant given the scores. After projecting
off the constant column the absolute Jacobian is $\sqrt k$ times
the modulus of an order $k-1$ determinant, with deterministic mean
of bounded norm and rank at most three. The centered Gaussian part
has row and column covariance factors that are contractions, with
scale $1/\sqrt n$. Rotate the mean to diagonal form and expand in
its at most three singular values. Each centered minor of order $j$
has second moment at most $j!n^{-j}$ by the two covariance determinants.
The resulting expected Jacobian is at most
\[
 n^{O(1)}\sqrt{k}\,\sqrt{(k-1)!\,n^{-(k-1)}}
   =\exp\{n\,p(\log p-1)/2+o(n)\}.
\]
All bounds are uniform in the retained parameters. The score density on side $j$ depends on $x_i$ only through $(b_i,a_i)$, so after freezing $(b_1,a_1,b_2,a_2)$ the integrand factors over the two sides. Independent edges
give the product of the two bounds.

\paragraph{Summing the supports.}
For side $i$ use $s=s_i,w=b_j,y=a_j,\nu=\nu_i$.
To the sum of the two exponents add the cancelling terms
$\mathcal P(b_i,a_i)-\mathcal P(b_j,a_j)$, where
\[
 \mathcal P(b,a)=T_*a+(b+a-z_*)^2/4.
\]
Multiply the surface integral on side $i$ by the product tilt
$\exp(-\lambda x^2/2+h_l x)$ over active coordinates, with
$h_l=T_*H_{il}+s(U_{il}+H_{il})$. The cost of restoring the integral
per $n$, including the cancelling terms, is
\begin{align*}
 &\lambda/2-T_*a_i-s(b_i+a_i)+\mathcal P(b_i,a_i)-\mathcal P(w,y)\\
 &\hspace{15mm}=\lambda/2-s z_*-s^2-T_* y-(w+y-z_*)^2/4 .
\end{align*}
The tilted sphere integral is at most a polynomial times its positive
orthant integral in Lebesgue measure. Indeed dilate the radius by
a factor in $[1,1+1/n]$. The tilt changes by a bounded factor since
$\|h\|=O(\sqrt n)$, and the radial thickness is $1/\sqrt n$.

Now attach a factor $\sqrt p$ to each active index and compensate by
$p^{-k/2}$. After summing over supports, dropping the constraint on
their size inside the positive sum, \eqref{sharp:score} and the
strategy integral give the product of $K(c_l,h_l,d,\nu,\lambda,
\tfrac12\log p)$ over all indices. The count factor and the
Jacobian exponent together contribute $-p/2$ per side.
The independent product here pairs the score arriving on side $i$
with the strategy coordinate on that same side.

These operations use frozen parameters. More explicitly, subdivide
the bounded ranges of both $(b_i,a_i,\nu_i)$ into finitely many
sets of small diameter and fix the parameters at one retained tuple
in each occupied set before integrating. Use a fixed $\lambda,r$
per side on each set. For any finite list of such choices the
error divided by $n$ tends to zero as the mesh decreases and $n$
increases. For \eqref{sharp:score} this follows from the
$O(1+Z_{il}^2+H_{il}^2)$ bounds on derivatives of the log densities
and log probabilities, using the linear bound on the normal Mills
ratio. The strategy tilt cost uses only the binned overlaps. The
thresholds range over bounded intervals, and there are at most
$n$ support sizes. The empirical log products converge uniformly
to their site expectations by the same growth bounds, a finite net,
and convergence of the empirical normalizing factors of $U_i,Q_n$.
This also justifies replacing $\tilde y$ by $y$.

Finally $K$ is affine in $\sqrt p$ for $\phi=\tfrac12\log p$.
The tangent inequality for its logarithm gives
\[
 \mathbb E\log K(c,h,d,\nu,\lambda,\tfrac12\log p)-p/2
 \le\mathbb E\ell+
 (\sqrt p-\sqrt{p_*})\mathbb E P/\sqrt{p_*}-p/2
 \le\mathbb E\ell-p_*/2+L(\mathbb E P/\sqrt{p_*}).
\]
The last bound maximizes a quadratic over $\sqrt p\in I$.
This proves the upper expression \eqref{sharp:U}.
For each point in \eqref{sharp:box} select a pair $\lambda,r$
with $U<F+\epsilon/8$ and retain it on an open neighborhood where
$U<F+\epsilon/4$. Compactness gives a finite subcover. Taking the
mesh sufficiently small and applying conditional Markov gives the
retained upper bound in the auxiliary law. The operator mark can
then be removed with an $o(1)$ probability error.
The event bounding this retained count depends only on the matrices.
Transfer it to the ordinary law and combine it with the exterior estimate
there. This proves the theorem.
\end{proof}
\subsection{The sharp upper bound near the stationary point}\label{local:sec}

\begin{lemma}\label{local:lemma}
Use the parameters of Section~\ref{sharp:sec}. Write
$x=(s,w-B_*,y-A_*,\nu-\nu_*)$ and take
\begin{align*}
 \lambda&=\lambda_*+(.98095937,-.04303935,.11294804,-.26443644)\cdot x,\\
 r&=(.28955848,.74083061,-2.81498894,-.52359535)\cdot x.
\end{align*}
On $\|x\|_\infty\le .005$ these choices give $U\le S_*/2$ in
\eqref{sharp:U}, strictly unless $x=0$.
\end{lemma}

\begin{proof}
Replace the last term $L$ in \eqref{sharp:U} by its upper bound
$(\mathbb E P-p_*)^2/(2p_*)$ and denote the resulting function of $x$
by $V$. By the stationarity identities of Section~\ref{sharp:sec},
$V(0)=S_*/2$ and $V'(0)=0$. The program \texttt{local.cpp} verifies
negative definiteness of $V''$ throughout the stated cube.
Here are the details needed to reproduce the certificate.

\paragraph{Differentiation and comparison.}
Use $J$ of Section~\ref{amp:root}, $m=J'/J$, and
\[
 a=h/\sqrt\lambda,\qquad b=(\nu-c)/\sqrt d,\qquad
 \chi=\tfrac12\log(p_*/(\lambda d)),\qquad
 f=\chi+\log J(a),\quad g=\log J(b).
\]
Then $\ell=\log\varphi(b)+g+\log(1+e^{f-g})$ and
$P=(1+e^{g-f})^{-1}$. The inputs to $a,b$ use
\[
 M=\frac{P_*m(a_*)}{B_*\sqrt{\lambda_*}},\qquad
 Q=\frac{(1-P_*)m(b_*)-b_*}{T_*\sqrt{D_*}} .
\]
The program stores mixed derivatives through order three, using
the product and chain rules. In particular the first three derivatives
of the logistic function of $f-g$ are $P(1-P)$ times
$1,1-2P,1-6P(1-P)$, respectively. For the other compositions use
\[
 m(u)=u+1/J(u),\qquad m'=1-m/J,\qquad m''=(m^2-m')/J.
\]
On the real line $0<m(u)\le1+\max(0,u)$, and $m'$ is the variance
under the free density proportional to $e^{ut-t^2/2}$ on $t>0$,
so $0<m'<1$. Also $m''\ge0$. Indeed the survival function $S$ of
this density has increasing hazard $1/J(u-t)$, so
$S(t+v)\le S(t)S(v)$. Integrating over $t,v>0$ gives
$\mathbb E t^2/2\le(\mathbb E t)^2$, or $m'\le m^2$.
Thus $J,m,m'$ can each be bounded at real interval endpoints.

The code encloses the Hessian at zero and the third derivatives
throughout the cube. It forms intervals
\[
 I_{ij}=V_{ij}(0)+\sum_{k=1}^4[-.005,.005]V_{ijk}(\text{cube}),
\]
with the radius rounded up. These enclose every Hessian by integration
along a segment. For each sign vector $\sigma\in\{\pm1\}^4$ up to
overall sign, form a symmetric matrix by taking $\sup I_{ij}$ when
$\sigma_i=\sigma_j$ and $\inf I_{ij}$ otherwise. Its quadratic
form dominates the Hessian on that orthant. The program takes successive
Schur complements and checks that all four pivots of each such matrix
are strictly negative. The largest upper endpoint for the cube is
less than $-.035$. This proves the lemma once the integral estimates
are justified.

\paragraph{Gaussian tails.}
The needed expectations are those of $P$ and its derivatives through
order three and of the second and third derivatives of $\ell$.
On the local cube $\lambda>.336$, $.726<d<.740$, $|r|<.023$,
and $|w|<.523$. For $R=2+|Z|+|H|$ the real arguments satisfy
$|M|\le4R$, $|Q|\le10R$, $|a|,|b|\le1.5R$. Bounds on any partial
derivative of $a,b,\chi$ of orders $1,2,3$ are $40R,100R,500R$,
respectively. To check these, differentiate
\[
 a=\lambda^{-1/2}(T_* H+s(H+M)),\qquad
 b=(\nu-wZ)d^{-1/2}-r Q\sqrt d.
\]
For $\lambda^{-1/2}$ bounds on the first three scalar derivatives
are $2.6,12,86$. For $d^{-1/2}$ and $\sqrt d$ as functions of $w$ they
are $1,4,20$ and $.62,1.7,4$, respectively. Together with
$|m|\le2R$, $|m'|\le1$, $|m''|\le20R^3$ this gives a common
bound $10^{10}R^6$ for the integrands before the normal densities.
This justifies differentiation. Outside $[-11,11]^2$ the integrated
bound is below $4\cdot10^{-9}$ by
$R^6\le3^5(64+|Z|^6+|H|^6)$ and the normal tail recurrence of
Section~\ref{amp:root}.

\paragraph{Quadrature error.}
Use order 64 Gauss--Legendre quadrature on 46 equal panels in each
variable. Complexify one input at a time on each panel to the
Bernstein ellipse of parameter $1.6$. Absolute real and imaginary
parts are bounded by $11.03$ and $.117$, respectively. At the base
site $|\operatorname{Re}a_*|\le4.5$, $|\operatorname{Re}b_*|\le7.7$,
and at most one of their imaginary parts is nonzero, of magnitude
below $.071$.

To control the denominators use the two-ray law of Section~\ref{amp:root}
at real arguments, with masses proportional to $e^\chi J(a),J(b)$,
and call its coordinates $X,Y$. Adding imaginary parts $\eta,\xi$
reweights this law by $e^{iW}$, $W=\eta X+\xi Y$. If
$\sigma^2=\operatorname{Var}W$, the modulus of the relative
normalizer is at least $1-\sigma^2/2$ by centering $W$ and bounding
the cosine. The resulting change in the mean of $X$ is at most
$\sigma\sqrt{\operatorname{Var}X}/(1-\sigma^2/2)$ for a positive
denominator, by Cauchy--Schwarz applied after centering both $X$ and
$W$. The same applies to $Y$.

For the base site both variances are at most $10$. In general
$\operatorname{Var}X\le1+P(1-P)m(a)^2$, with the analogous
bound for $Y$. This suffices for $\operatorname{Re}b_*\le5$.
For $u=\operatorname{Re}b_*>5$ use
$P\le2.2e^{(4.5^2-u^2)/2}$ and the fact that
$(1+u)^2e^{-u^2/2}$ decreases there. Thus at the base site
$\sigma<.225$, the denominator exceeds $.97$ and the changes of the
means are below $.74$. In particular
\[
 |M|\le21,\quad |\operatorname{Im} M|\le2.5,\quad
 |Q|\le86,\quad |\operatorname{Im} Q|\le4.1 .
\]
Substitution gives $|a|\le5$, $|b|\le9.6$ and
$|\operatorname{Im}a|\le.072$, $|\operatorname{Im}b|\le.155$.
At these new arguments
\[
 \sigma\le .072\sqrt{1+6^2/4}+.155\sqrt{1+10.6^2/4}<1.07.
\]
Thus $|P|,|1-P|\le2.5$. For either free branch on its own the
relative normalizer has modulus at least $.98$ because its real
variance is at most one. Consequently $|m|\le11$ and $|m'|\le1.1$,
the latter by bounding the second moment about the old mean by
$1/.98$ and adding the squared change of the mean. Since $1/J=m-u$,
also $|m''|\le2600$. All required integrands are analytic there.

The derivatives of $a,b,\chi$ of order one are now bounded by $300$,
and of orders two and three by $5000$, using the same scalar
derivative bounds as above. For the first derivatives of $\chi$ one has the sharper bound $.981/(2\cdot.336)+.523/.726<2.2$. Thus bounds for the derivatives of
$f-g$ of orders one through three are $6700$, $3.2\cdot10^5$,
$1.5\cdot10^{11}$. Applying the logistic formulas yields the common
bound $10^{16}$ on all integrands including the two normal densities.
By the Chebyshev estimate of Section~\ref{amp:root} the quadrature
error is at most
\[
 8\cdot22^2\cdot10^{16}(1.6)^{-127}/.6<8\cdot10^{-7}.
\]
The program adds $10^{-5}$ per expectation for both sources of error.

\paragraph{Node arithmetic.}
Use the same verified nodes, directed binary64 intervals and MPFR
endpoints as in Section~\ref{amp:root}. The affine coefficients are
enlarged by $10^{-12}$ to include the indicated decimals.
At each node $J$ is evaluated by a Taylor polynomial of degree 12
about a grid point $u\in[-16,16]$ of spacing $1/256$, with coefficients
from $J'=1+uJ$. On the complex disk of radius $1/16$ around $u$ the
modulus is at most $J(u+1/16)<3J(u)$ by the bound for $m$.
The offset is checked to be below $.002$, so the relative error
in units of $J(u)$ is at most
$3(.032)^{13}/(1-.032)<10^{-18}$. The code adds $10^{-16}$ in these
units. This completes the certificate.
\end{proof}

\subsection{A cover of the remaining domain}\label{sec:global}

\begin{lemma}\label{global:lemma}
On the box in \eqref{sharp:box} the infimum in Theorem~\ref{sharp:thm} is at most $S_*/2$. The inequality is strict except at $(0,B_*,A_*,\nu_*)$.
\end{lemma}

\begin{proof}
The program \texttt{verify.cpp} uses four coordinates for the cover. It constructs a pair of admissible multipliers at every required vertex. It uses no assumption that these choices are minimizers. In this section set $\gamma$ equal to the binary64 number nearest $.756$, and use
\[
 W=w/\sqrt d,\quad Y=y/\sqrt d,\quad X=Y-\gamma W,\quad
 V=\nu/\sqrt d,\quad R=r\sqrt d,\quad
 \rho=\mathbb E[ZQ]=B_*\lambda_*/T_* .
\]
The last identity follows by Gaussian integration by parts. Coordinates of a box are $(s,W,X,V)$. The original variables $w,y,\nu$ equal $W,Y,V$ respectively divided by $\sqrt{1+W^2}$. At the vertices choose $\lambda>0,R$ and extend them by multilinear interpolation. This keeps $\lambda>0$. The goal is to bound the maximum along the resulting choice of multipliers.

Put $b=V-WZ-RQ$. After adding $\mathbb E b^2/2$ to the expectation term the only potentially nonconvex part of that term is the occurrence of $g(W)=\tfrac12\log(1+W^2)$. In detail the new log integrand is, up to a constant, the log sum of exponentials of the two functions
\[
 \log J(b),\qquad
 \phi_*+g(W)+\log\int_0^\infty\exp(-\lambda x^2/2+h x)\,dx .
\]
Both are convex in their affine inputs by H\"older. For the extra term involving $L$, write it as the supremum over $\sqrt p\in I$ of
\[
 (\sqrt p/\sqrt{p_*}-1)\mathbb E P-(p-p_*)/2 .
\]
For each such multiplier the log sum plus $cP$ with $c=\sqrt p/\sqrt{p_*}-1$ is convex and coordinatewise nondecreasing in the two branch log weights. Indeed $|c|<1$, its first derivatives are $P+cP(1-P)$ and the complement, and its second derivative in the difference is $P(1-P)(1+c(1-2P))$. Hence along any one coordinate, holding the others fixed, we only need to subtract the negative part of $g''(W)=(1-W^2)/(1+W^2)^2$ in a lower bound for the second derivative. This argument applies for each fixed $c$ before taking the supremum, so it needs no differentiability at the clipping points of $L$.

Since $\mathbb E Q=0$, $\mathbb E Q^2=1$, the $R^2$ terms cancel in the part outside the expectation. Up to affine terms and constants this remaining part is
\[
 -s^2-V^2/2+G(W,X)+R[X+(\gamma-\rho)W],
 \quad
 G=\frac{Y^2-W^2}2-T_*y-\frac{(w+y-z_*)^2}4 .
\]
Writing $a=(1+W^2)^{-1/2}$, $b_1=(X+(1+\gamma)W)a$, compute
\begin{align*}
 G_{XX}&=1-a^2/2,\quad G_{WW}=\gamma^2-1-T_*y''-
       ((b_1')^2+(b_1-z_*)b_1'')/2,\\
 b_1'&=(1+\gamma-XW)a^3,\quad
 b_1''=((2W^2-1)X-3(1+\gamma)W)a^5,\quad
 y''=b_1''+3Wa^5 .
\end{align*}
Primes in these expressions differentiate in $W$. Enclose these quantities by intervals on the whole box.

For side lengths $h_s,h_W,h_X,h_V$ put $\Delta_X$ equal to the largest nonnegative drop of $R$ over any increasing $X$ edge, using zero if all edges increase, and $\Delta_W$ equal to the maximum absolute change along a $W$ edge. By multilinearity the bounds hold on parallel segments between the same faces. An upper bound over the box is the multilinear interpolation of the vertex upper bounds plus
$\sum_j c_j t_j(1-t_j)$, for fractional positions $t_j\in[0,1]$, with
\begin{align*}
 c_s&=h_s^2,\qquad c_V=h_V^2/2,\\
 c_X&=h_X\Delta_X-\tfrac12 h_X^2\inf G_{XX},\\
 c_W&=\tfrac12 h_W^2\{\sup(-g'')_+-\inf G_{WW}\}
               +|\gamma-\rho|h_W\Delta_W .
\end{align*}
This follows by successive linear interpolation, since adding a quadratic with curvature equal to the negated lower derivative bound makes each slice convex. For a fixed $c$ in the expectation use the vertex supremum there, then take the supremum on the whole box. Negative $c_j$ may be replaced by zero. Combine the edges one coordinate at a time in order $X,W,s,V$. For endpoints $a_1,a_2$ and positive cost $c$ the maximum is
\[
 \max(a_1,a_2)+\frac{(c-|a_1-a_2|)_+^2}{4c}.
\]
At each elimination, the linear interpolation in the remaining variables is a convex combination of the eliminated edges with the same fractional position. Maximizing each edge separately therefore gives an upper bound.

\paragraph{Checking coverage.}
The initial box has opposite corners
\[
 (-.71875,0,-2.90625,.625),\qquad
 (.46875,1.859375,.71875,2.078125).
\]
It contains the image of \eqref{sharp:box} by direct substitution, using
$.88/\sqrt{1-.88^2}<1.859375$ and
$(.71+.756001\cdot .88)/\sqrt{1-.88^2}<2.90625$.
Discard a box only if the original variable enclosures miss the required range, if it lies inside the cube of Lemma~\ref{local:lemma}, or if the above interpolation proves a strict upper bound below the binary64 number nearest $.13862455786<S_*/2$. This strict comparison uses the lower endpoint of Lemma~\ref{amp:cert}. The local radius in the cover is rounded down to $.0049999$. Other boxes are split in two with a shared boundary. Approximate evaluations can suggest multipliers, tolerances or subdivisions. They cannot certify a box. The reference run used $13{,}483$ checked vertices. It closed $4{,}301$ boxes using interpolation, excluded $984$ by the domain tests and passed $62$ to Lemma~\ref{local:lemma}. The largest upper bound from interpolation was below $.138624511$. No box remained unresolved.

\paragraph{Arithmetic at the interface.}
The geometry and deterministic expressions use binary64 interval endpoints expanded by one representable number per elementary operation. Square root uses the same rule. Before evaluation of the Gaussian expectations, $w,\nu$ at a vertex are rounded to the midpoints of their enclosures. The program charges $20000(|\Delta w|+|\Delta\nu|)$ to both expectation errors. Indeed on the padded ranges in the program $w<.9$, $\nu<2.2$, $|r|\le8$, $\sqrt d>.43$. For $b=(\nu-wZ)/\sqrt d-r\sqrt d Q$ the $L^2$ norms of $b,b_w,b_\nu$ are at most $16,56,3$ by the triangle inequality, using $\|Z\|_2=\|Q\|_2=1$. At fixed log scale of the active branch, $|\ell_b|\le1+2|b|$, $|P_b|\le1+|b|$. The active log scale has $w$ derivative at most five. Cauchy--Schwarz gives the stated allowance with slack. The other deterministic terms use unrounded intervals. The interval constants in \texttt{verify.cpp} pad the binary64 centers of $p_0$, $\lambda_0$ and $\mu_0$ by $7.0$, $7.5$ and $2.3$ times $10^{-13}$; these intervals contain the enclosures printed by \texttt{rs\_root.cpp}. The next subsection details the error in the Gaussian expectations themselves.
\end{proof}
\subsection{Certified Gaussian integrals at the upper-bound vertices}\label{uq:sec}

This describes the error account for \texttt{upperquad.hpp}. The routine needs two Gaussian averages at a time. The tolerance is a planning parameter only. Both returned intervals use the actual error bounds, including when a tile is discarded or the requested tolerance is missed.

Write $H,Z$ for independent standard normals. Use the parameters from Lemma~\ref{amp:cert} in the normalization $D=1$, here with subscripts zero. Set
\[
 A=t_0H,\quad B=v_0-s_0Z,\quad
 P_*=\frac{w_0J(A)}{w_0J(A)+J(B)},\quad j(x)=J'(x)/J(x).
\]
Thus $P_*$ is the single-site probability before changing the arguments. Define
\[
 M=\frac{P_*j(A)}{s_0\sqrt{\lambda_0}},\qquad
 Q=\frac{(1-P_*)j(B)-B}{\sqrt{\mu_0}},\qquad
 T_*=\sqrt{\mu_0(1+s_0^2)}.
\]
For binary64 inputs $(s,w,v,\lambda,r)$ in the checked ranges
$[-.72,.48]$, $[0,.89]$, $[.25,2.15]$, $[.0199,2.1]$, $[-8.1,8.1]$ put
\[
 d=1-w^2,\quad
 a=\gamma-kZ+\delta Q,\quad c=\alpha H+\beta M,\qquad
 \eta=\sqrt{p_0/(d\lambda)},
\]
where $\gamma=v/\sqrt d$, $k=w/\sqrt d$, $\delta=-\sqrt d\,r$,
$\alpha=(T_*+s)/\sqrt\lambda$, $\beta=s/\sqrt\lambda$. The required functions are
\[
 \ell=-\tfrac12\log(2\pi)-a^2/2+\log[J(a)+\eta J(c)],\qquad
 P=\frac{\eta J(c)}{J(a)+\eta J(c)}.
\]

\paragraph{Real tails and tiles.}
On the real line $j(x)=x+1/J(x)$, $0<j(x)\le1+x_+$ and $0<j'(x)\le1$ by the conditional normal variance formula. For $x<0$, $j(x)\le 1/|x|$ also follows by weighting an exponential law of rate $|x|$ by the decreasing factor $e^{-u^2/2}$ on $u>0$. Consequently $|Q|\le5(1+|B|)$ and $|M|\le3.31(1+|A|)$. The normal expectation outside $[-9,9]^2$ costs less than $10^{-11}$ for either function, using
$|\ell|\le24+2a^2+2c^2\le 10^5(1+H^2+Z^2)$
and integration by parts for the Gaussian tails. Partition the square into unit squares. Bounds for $a,c$ on a tile are also required on the real rectangle extending $.95$ each way from its center. Denote the resulting bounds on the absolute values by $A_0,C_0$, and put $B_0=24+2A_0^2+2C_0^2$. For a discarded tile of center $(h,z)$ charge
\[
 .16 B_0\exp[-((|h|-.5)_+^2+(|z|-.5)_+^2)/2].
\]

\paragraph{Analytic domains.}
Only one Gaussian variable is continued to complex values at a time. On the continued domain the bound $|\ell|\le B_0$ uses the cancellation between $-a^2/2$ and $\log J(a)$: since $|J(a)|\le J(\operatorname{Re}a)$ and $J(x)=\sqrt{2\pi}\,e^{x^2/2}\Phi(x)$ for real $x$,
\begin{align*}
 \operatorname{Re}\bigl(-a^2/2+\log J(a)\bigr)&\le-\tfrac12(\operatorname{Re}a)^2+\tfrac12(\operatorname{Im}a)^2+\log J(\operatorname{Re}a)\\
 &=\log\bigl(\sqrt{2\pi}\,\Phi(\operatorname{Re}a)\bigr)+\tfrac12(\operatorname{Im}a)^2\le\log\sqrt{2\pi}+\tfrac12(\operatorname{Im}a)^2,
\end{align*}
and $|\operatorname{Im}(a^2)|\le2|\operatorname{Re}a|\,|\operatorname{Im}a|$. The following bounds explain how the code chooses a safe height of continuation separately for each axis. For $X$ on a ray with density proportional to $e^{-x^2/2+ux}$, $x>0$, one has
\[
 \frac{J(u+iy)}{J(u)}=\mathbb E e^{iyX}
 = e^{iyj(u)}(1+E),\qquad |E|\le y^2/2 ,
\]
by centering at the mean and using the variance bound. For a perturbation of just one of $A,B$, let $p$ be its original ray probability and $m$ its conditional mean. The modulus of the new site denominator divided by its real value is at least
\[
 L_0=\sqrt{\big[1-p(1-p)\min(4,y^2m^2)\big]_+}-p y^2/2 .
\]
This follows by retaining the two phases first and then subtracting the centered error. The code rejects a height on a tile if the corresponding lower bound is below $.01$. The changes in $M,Q$, before their constant scale factors, are bounded by $|y|/L_0$ times the respective entries of the table
\[
\begin{array}{c|cc}
 &M\text{ numerator}& Q\text{ numerator}\\\hline
 A &P_*+P_*(1-P_*)j(A)^2&P_*(1-P_*)j(A)j(B)\\
 B &P_*(1-P_*)j(A)j(B)&P_*+|(1-P_*)j(B)-B|(1-P_*)j(B).
\end{array}
\]
For the first entry use $|e^{iyX}-1|\le |y|X$ on the change of status probability and the covariance estimate $|\mathbb E[(X-\mathbb E X)e^{iyX}]|\le |y|\operatorname{Var}X$. For the last entry use the exact numerator identity
$(1-P_*)j(B)-B=(1-w_0 J(A)B)/(w_0J(A)+J(B))$.

The bounds are tabulated from subrectangles of side $.1$ covering the real square of radius one about each tile center. Monotonicity of $J,j$ gives endpoint bounds. In the table $|y|$ is at most $.402$ times the proposed height in $H$, or $.604$ times the proposed height in $Z$. Combining the resulting bounds by the linear formulas for $a,c$ gives absolute changes $d_a,d_c$ from their real values. Require $d_a,d_c\le .94$ and at least one of the following conditions.
\begin{enumerate}
\item The sum $d_a j(\operatorname{Re}a)+d_c j(\operatorname{Re}c)$ is at most $1.81$ everywhere, using the bounds for $j$ above. The code tests against $1.8$. The two phases differ by at most $1.81$ and their absolute arguments are bounded by this number. The normalized denominator has modulus at least $\cos(.905)-.45>.16$.
\item With $a_-,a_+,c_-,c_+$ enclosing the two real parts on the complex domain,
$a_->0$ and $a_-^2/2>2.29+\log\eta+(c_+)_+^2/2$, or the same test with $a,c$ exchanged and $\eta$ inverted. The code uses $2.3$. For the first test the smaller weighted real ray integral is at most $2e^{-2.29}$ times the larger by the Gaussian formula for $J$. Its ratio to the larger complex ray integral has modulus at most $2e^{-2.29}/.55<.37$. The other case is identical with the rays exchanged.
\end{enumerate}
These arguments prove analyticity of the continued logarithm, with the branch fixed on the real line. In the second case one follows the dominant phase continuously, using the log of the centered factor $1+E$ and then the log of one plus the minor-to-major ratio. In particular no assumption about a principal branch across a cut is needed. Both $|\ell|$ and $|P|$ are bounded by $B_0$ on the tested domains. For detail, the modulus of the sum is between $.16$ and $1$ times the sum of the two real ray integrals evaluated at the real parts. Use
$e^{-3/2}/(1+|x|)\le J(x)\le\sqrt{2\pi}e^{(x_+)^2/2}$,
$.37<\eta<9$, $|a|\le A_0+.94$, $|c|\le C_0+.94$. The continued argument has magnitude at most $4+\max(A_0,C_0)$. Combining these inequalities gives the stated bound.

\paragraph{Cubature.}
Each panel of length $1/m$ uses the Gauss--Legendre rule of order $N$ in \texttt{gl.hpp}, validated by \texttt{gauss\_check.py}. At height $b$ the Bernstein ellipse parameter is
$\rho=2mb+\sqrt{1+4m^2b^2}$. For $m=1$, $b\le .8$ makes the horizontal semiaxis at most $.944$. Subdivision is allowed only at $b\le.45$, when the maximum horizontal distance from the tile center is bounded by $.5+b$. Thus the rectangle bounds above always apply. The product normal density on the continued domain is bounded by
\[
 R=.23\exp[-((|h|-.95)_+^2+(|z|-.95)_+^2)/2].
\]
For each axis the degree-$2N-1$ Chebyshev truncation argument of Lemma~\ref{amp:cert} gives a bound of
\[
 4B_0 R \rho^{-(2N-1)}/(\rho-1)
\]
for a full tile. This already sums the subpanel lengths. For the tensor rule apply one axis at a time with positive weights in the other. The program sums the two charges or discards the tile and charges the real bound instead. It reduces the computed $\rho$ by a relative $10^{-12}$ and uses $4.000001$ in place of 4. No comparison to a lower-order answer is used.

\paragraph{Binary arithmetic.}
Here are explicit margins for fast evaluations. Arithmetic uses round-to-nearest binary64 with unit roundoff $2^{-53}$, no fast math, and at least 64 significand bits for the long-double table setup. Square roots are correctly rounded. Elementary functions in setup use MPFR at 128 bits, with power-of-two grids for tabulating the univariate functions. Costs below are included in the returned radii.
\begin{enumerate}
\item The tables interpolate $\log J$ on $[-512,10]$, and $\log(1+e^x)$ and its derivative on $[-40,40]$. Use degree six through the seven neighboring points at spacing $1/128$. The absolute seventh derivative divided by $7!$ is at most 3 for each function. For $\log J$ subtract the tangent at the center of a unit complex disk. On real shifts $u$ the residual is at most $u^2/2$ in absolute value. On continuing by $iy$ use the centered characteristic function bound with $|E|\le y^2/2\le1/2$ and the additional phase of magnitude at most $|uy|\le1/2$. Thus the tangent residual has modulus below 3 on the disk and Cauchy's estimate applies. The same argument applies to the Bernoulli log moment generating function. For its derivative use $|e^z/(1+e^z)|\le1$ when $|\operatorname{Im}z|\le1$. The interpolation error is at most $3\cdot18.1/128^7$ by the product of the seven offsets at scaled distance at most $.50001$ from the central node.

At the table nodes the squared argument divided by two is exactly representable. For $J$, the exponential and complementary error function are multiplied at MPFR precision before conversion, so intermediate small normal tails do not underflow. The relative sensitivity to the MPFR square-root and division errors inside the complementary error function is at most $10^6$ for these arguments by the normal tail bound. Including the rounded factor $\sqrt{\pi/2}$, tabulated logs and bounded functions have absolute error below $3\cdot10^{-14}$. For polynomial assembly the sum of the absolute monomial contributions of the seven cardinal polynomials at scaled radius $.501$ is below 10, by expanding $\prod_{j\ne i}(.501+|j|)/\prod_{j\ne i}|i-j|$ and summing over $i=-3,\ldots,3$. The exact integer numerators precede division in the code. Using the unit roundoff bound on 16 operations for each long-double dot product, conversion, and 12 binary64 operations for Horner evaluation (node magnitudes below 52) gives total error below $10^{-11}$, including interpolation. The offset uses exact binary scaling and a subtraction with absolute error below $10^{-15}$. Rounding in the integer choice changes the distance bound from $.5$ to at most $.50001$. Beyond 40 in the logistic tables the omitted term is at most $e^{-40}$. For $x\ge10$ use $\log J(x)=x^2/2+\log\sqrt{2\pi}+\log\Phi(x)$ with $|\log\Phi(x)|<10^{-22}$, allowing additionally $10^{-15}x^2$ for arithmetic. On all real nodes $|Q|<38$, $|M|<16$, so the lower end $-512$ is never crossed.
\item For the domain tests the endpoints of the two real subrectangle arguments are widened by at least $9\cdot10^{-9}$ on the lower end and $10^{-6}$ on the upper end. The computed $j$ values have error below $10^{-8}$ by the preceding bounds and $1/J(x)<12$ on the arguments used. The margins $10^{-6}$ for conditional ray means and $10^{-7}$ for probabilities therefore enclose them, including the parameter errors below. Endpoints of $M,Q$ use another $10^{-6}$, and $a,c$ another $10^{-6}$. In forming $L_0$ from the upper operands, at most 20 arithmetic operations on products bounded by 25 give absolute error below $10^{-12}$ before the square root. Whenever the computed lower bound is at least $.01$ the resulting absolute error is below $10^{-10}$. The changes use an inflation factor $1.00001$ and additive $10^{-10}$ before the final $10^{-8}$ margin for $d_a,d_c$. These margins and the slack in the two phase tests cover the elementary arithmetic in the domain checks.
\item The tightened root check bounds errors in $s_0,t_0,v_0$ by $5.01\cdot10^{-13}$, in $w_0$ by $4.7\cdot10^{-13}$, and in $p_0,\lambda_0,\mu_0$ by $7.1,7.6,2.4$ times $10^{-13}$ respectively. A mapped quadrature node has absolute rounding error at most $10^{-14}$ from its bracket and affine arithmetic. Thus $A,B$ have respective errors below $4.7,5.2$ times $10^{-12}$. Since $j(A)\le4.62$, $j(B)\le7.42$, the error in $P_*$ is below $1.6\cdot10^{-11}$ by differentiating its log odds and using the logistic derivative bound $1/4$. The code uses $J$ at the quadrature nodes directly from MPFR. At these arguments its relative arithmetic error is below $10^{-13}$ including the rounded square. Using $j'\le1$ and the positive site denominator, the total errors of the scaled $M,Q$ are below $6\cdot10^{-10},10^{-9}$, respectively. In the formula $Q=(1-Bw_0J(A))/(\sqrt{\mu_0}(w_0J(A)+J(B)))$ any subtraction error is bounded absolutely using $w_0J(A)/(w_0J(A)+J(B))\le1$. The contribution of the $T_*$ error multiplied by $|H|$ is below $2.5\cdot10^{-11}$. Thus the node errors of $a,c$ are bounded by
\[
 e_a=10^{-9}|\delta|+3\cdot10^{-12},\qquad
 e_c=6\cdot10^{-10}|\beta|+2.5\cdot10^{-11}/\sqrt\lambda+3\cdot10^{-12}.
\]
The additive terms include the arithmetic of the affine combinations (fewer than 30 operations, with sums of absolute terms below 500).
\item For any selection of the positive rules on these tiles, the weighted sums of $1,H^2,Z^2$ including the normal densities are each at most $1.001$. To check this, complete skipped tiles by any rules and use the same tensor error with parameter 3, minimum order 8, and complex density times $1,H^2$ or $Z^2$ bounded by 2 on each panel ellipse. Summing $324\cdot 2\cdot4\cdot2\cdot3^{-15}/2$ costs less than $.001$. The real bounds for $M,Q$ thus give weighted second moment norms for $a,c$ bounded by $1.001 A_1,1.001 C_1$, where
\[
 A_1=|\gamma|+1.1k+15|\delta|,\qquad
 C_1=1.1|\alpha|+6|\beta|.
\]
For both integrands the absolute derivatives in $a,c$ are at most $1+2|a|,1+|c|$, respectively. The code charges
\[
 2\cdot10^{-9}+ e_a(1+2 A_1)+e_c(1+C_1)
       +10^{-11}(1+A_1^2+C_1^2).
\]
The extra terms include the factor $1.001$ in the moment estimates and the mass bound. For example $e_a\le 3\cdot10^{-12}+10^{-9}A_1/15$ and $e_c\le1.9\cdot10^{-10}+10^{-10}C_1$. They also include the tails, the log and logistic interpolation errors, and arithmetic in summation. Specifically the relative mapped weight error is below $2\cdot10^{-13}$ per axis, including the normal density. Each summand passes through at most $2\cdot1024+324$ additions, so the total perturbation due to weights and summation is below $10^{-12}$ times the weighted sum of absolute integrand values. This last sum is bounded by $25+2.1(A_1^2+C_1^2)$. The real evaluation uses the two logs of $J$ and a single softplus or logistic with argument $\log\eta+\log J(c)-\log J(a)$. At fixed $a,c$ the remaining arithmetic and parameter error, including the table errors, is bounded by $10^{-10}+10^{-14}(a^2+c^2)$. The outer sum of computed cubature charges is inflated by $1.00001$, covering rounding of these positive terms and of the returned endpoints.
\end{enumerate}
\section{The distribution of a uniformly selected equilibrium}\label{sec:selection}

The strict upper bound away from the stationary point has a further implication. It identifies a typical equilibrium within a typical game. We first work at the scale of Section~\ref{sharp:sec}, where $x_i=\sqrt n\,\sigma_i/\|\sigma_i\|_2$, $y_i=M_{ij}x_j$, and $\nu_i=\max_k y_{ik}$. Write $J_{ik}={\bf1}_{x_{ik}>0}$. For a test function $f$ define
\[
 \mathcal A_i(f)=\frac1n\sum_{k=1}^n f(J_{ik},x_{ik},y_{ik}),\qquad
 \overline f_*=\mathbb E\mathbb E_{\pi_*}f(J,x,y).
\]
Here $\pi_*$ is the two-ray law of Section~\ref{sec:site} in the unit second moment normalization of Section~\ref{sharp:sec}. The outer expectation integrates the two independent standard normal fields. The distinction between the atom at $x=0$ and the continuous branch $x>0$ is explicit in the label $J$.

\begin{theorem}[Empirical distribution]\label{th:empirical}
Fix a finite list of bounded functions $f$, Lipschitz in $(x,y)$ on each of the two labels, and $\epsilon>0$. For some $c>0$, with probability tending to one, the number of equilibria for which, on either side, any of
\[
 |\nu_i-\nu_*|\ge\epsilon,\qquad |k(\sigma)/n-p_*|\ge\epsilon,\qquad
 |\mathcal A_i(f)-\overline f_*|\ge\epsilon
\]
holds is at most $\exp(n(s_*-c))$.
\end{theorem}

\begin{proof}
Keep the support fraction $p$ in the last step of Section~\ref{sharp:sec} instead of maximizing over it. For a tuple $\theta=(s,w,y,\nu)$ use the function
\[
 \begin{aligned}
 U_p(\theta,\lambda,r)={}&\lambda/2-s z_*-s^2-T_*y-(w+y-z_*)^2/4\\
       &+(y+dr)^2/(2d)
       +\mathbb E\log K(c,h,d,\nu,\lambda,\tfrac12\log p)-p/2 .
 \end{aligned}
\]
The tangent calculation gives $U_p\le U$. Lemmas~\ref{local:lemma} and \ref{global:lemma}, including the strict comparisons on the boxes in the proof of the latter, give a choice of multipliers with $U<S_*/2$ at each point except $\theta_*=(0,B_*,A_*,\nu_*)$. At that point the tangent bound evaluated at $(\lambda_*,0)$ gives
\[
 U_p(\theta_*,\lambda_*,0)
 \le S_*/2-\tfrac12(\sqrt p-\sqrt{p_*})^2.
\]
In particular, away from $(\theta_*,p_*)$ there is a pointwise strict gap for some choice of multipliers. Continuity for fixed multipliers and compactness give a uniform gap on every closed subset excluding that point. There are two sides, with the same $p$. If one requires an exceptional threshold or support fraction, at least one side has such a gap. The other side is bounded by $S_*/2$. As before, one can use a finite set of multipliers by a finite subcover.

For an exceptional test average it is enough to handle $\mathcal A_i(f)\ge\overline f_*+\epsilon$ for one side, since we can replace $f$ by $-f$. Restrict the count to that event. For $\tau\ge0$, multiply its upper integrand by
\[
 \exp\left\{\tau\sum_k f(J_{ik},x_{ik},y_{ik})
                     -n\tau(\overline f_*+\epsilon)\right\}\ge1 .
\]
In $U_p$ on this side replace the log-integral term by
\[
 \mathbb E\log K_\tau(c,h,d,\nu,\lambda,\tfrac12\log p)
      -\tau(\overline f_*+\epsilon),
\]
where in the two integrals for $K$ the active integrand is multiplied by $e^{\tau f(1,x,\nu)}$ and the inactive one by $e^{\tau f(0,0,y')}$ at score $y'<\nu$. Write the resulting objective as $U_{p,\tau}$.

We justify this modification of the bound. In the constrained score integral, the one eliminated inactive term has multiplier at most $e^{\tau\|f\|_\infty}$. Its replacement by the tilted independent inactive integral costs a bounded factor, since the chosen field coordinate is bounded and the untilted probability has a positive lower bound. All other inactive coordinates can be integrated independently with their multipliers. On the strategy sphere the dilation used in the upper proof changes the test sum by at most
$\operatorname{Lip}(f)n^{-1}\sum_k x_{ik}\le\operatorname{Lip}(f)$
and keeps every label unchanged. Thus the same radial comparison applies. The threshold may be frozen in a bin since the active test is Lipschitz in it. For the inactive Gaussian integral, change variables to the positive slack $\nu-y'$ first. The shift in its test is then bounded by the same Lipschitz estimate. Changes in its log density after integration are bounded by the bin diameter times $C(1+Z^2+H^2)$, by differentiating the shifted Gaussian and using the conditional second moment of a truncated normal. The bounded tilt changes this bound by at most a constant factor. The strategy integral has the same moment control because $\lambda$ is positive and fixed for each choice. These bounds justify freezing, the empirical convergence and continuity of the modified objective used below.

At $\theta=\theta_*,p=p_*,\lambda=\lambda_*,r=0$ the derivative of $U_{p,\tau}$ at $\tau=0$ equals $\overline f_*-(\overline f_*+\epsilon)=-\epsilon$. Boundedness of $f$ justifies passing the derivative through both expectations. A small fixed positive $\tau$ therefore gives a strict gap at that last point. Everywhere else one can use $\tau=0$ and the preceding pointwise gap. Use compactness once more on $\mathcal B\times[.26,.36]$. The positive integrals with the operator norm restriction now have a strictly smaller exponent than $S_*$ after multiplication across the two sides. The uniform gap can be reduced to absorb the finite bins and polynomial factors. Conditional Markov and Theorem~\ref{tap:transfer} give the bound for this matrix-only event. The exterior count costs at most $e^{.2771n}$ with high probability by Section~\ref{sharp:sec}. Reduce $c$ if necessary and take a finite union over signs, players and tests.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:summaryprofile}]
For each player let $m_i=n^{-1}\sum_k x_{ik}$. Use the bounded test $\min(x,R)$ and the deterministic bound
$n^{-1}\sum_k x_{ik}{\bf1}_{x_{ik}>R}\le 1/R$.
The same inequality holds under the site law. For any fixed accuracy choose $R$ large first. Thus $m_i$ is within that accuracy of $1/\sqrt{q_1}$ outside an exceptional count of the order in Theorem~\ref{th:empirical}. Since $\sigma_i=x_i/(nm_i)$, the exact relations are
\[
 n\|\sigma_i\|_2^2=1/m_i^2,\qquad
 \sqrt n\,u_i=\nu_i/m_j,\qquad \nu_{\rm m}=\nu_*\sqrt{q_1}.
\]
Apply continuity near the positive limiting means. By Theorem~\ref{th:sharp} the total count is at least $\exp(n(s_*-c/2))$ with high probability. Division proves the fraction bound.
\end{proof}

In particular, draw the game first and then an equilibrium uniformly. For either side, the empirical law of $(J_{ik},n\sigma_{ik},\sqrt n(C_i\sigma_j)_k)$ converges weakly in probability to the field mixture of the site law in the unit mean normalization. Indeed the last two coordinates are $x_{ik}/m_i,y_{ik}/m_j$. The absolute first moments of the $y_i$ are bounded with high probability uniformly over equilibria by the operator norm bound for $M_{ij}$. The changes of scale therefore preserve convergence of each bounded Lipschitz test. A countable convergence-determining family gives weak convergence in probability. This assertion concerns empirical marginals. It does not imply independence across equilibria of the same game.
\section{Concentration of the logarithm}\label{sec:concentration}

\begin{theorem}\label{th:logcon}
For each integer $p\ge1$ there is a constant $C_p$ such that
\[
 \mathbb E\big|\log N_n-\mathbb E\log N_n\big|^{2p}\le C_p n^p .
\]
In particular $\operatorname{Var}(\log N_n)=O(n)$. On any common probability space carrying the games, for each $\delta>0$ the centered logarithm is almost surely $O(n^{1/2+\delta})$.
\end{theorem}

We first strengthen Lemma~\ref{lem:rotation} when the analytic approximation error is exponentially small.

\begin{lemma}\label{lem:logrotation}
Suppose a family of nonnegative functions $f$ of standard Gaussian vectors, indexed by size $n$ and possibly other parameters, satisfies $\mathbb E f=1$ and $f\in L^2$. Suppose its second moment kernels as in Lemma~\ref{lem:rotation} admit approximants holomorphic and uniformly bounded on $|t|<R$, $R>1$, with uniform error at most $C e^{-c n}$ on $[-1,1]$, for fixed $C,c>0$. Then, for fixed $B,q>0$,
\[
 \sup_{n,f}\mathbb E\min\{Bn,(-\log f)_+\}^{q}<\infty ,
\]
where $-\log 0=+\infty$.
\end{lemma}

\begin{proof}
Write $Z(s)=f(H\cos s+H'\sin s)$, and let $C_j$ denote its Fourier coefficients as in Lemma~\ref{lem:rotation}. There is a fixed $a>0$ such that the approximants composed with $\cos s$ are bounded on $|\operatorname{Im}s|\le a$, since $|\cos s|\le\cosh a$ there. Their Fourier coefficients are bounded by $C_1 e^{-a|j|}$ by contour shift. Consequently
\[
 \mathbb E|C_j|^2\le C_1 e^{-a|j|}+C e^{-cn}.
\]
Let $P(s)=\sum_{|j|\le n} C_j e^{ijs}$, real on the real axis. The mean square formula in Lemma~\ref{lem:rotation}, subtracting the Fourier sum of the analytic approximant from its value at zero angle, gives
\[
 \sup_{s\in\mathbb R}\mathbb E|Z(s)-P(s)|^2
 \le C_2(e^{-an}+(2n+2)e^{-cn})\le C_3 e^{-c_1 n}.
\]
For some fixed $b>0$, $2b<\min(a,c)$, the triangle inequality in $L^2$ applied to $\sum_{|j|\le n} e^{b|j|}|C_j|$ gives
$\mathbb E\sup_{|\operatorname{Im}s|\le b}|P(s)|^2\le C_4$.
All these estimates are uniform.

Fix a positive integer $K$. For sufficiently large $u$, the following deterministic implication holds. If the strip supremum is at most $e^{\sqrt u}$ and $|P|\le 2 e^{-u}$ on a set of normalized measure at least $u^{-K}$ on the circle, then
\begin{equation}\label{eq:propagate}
 \sup_{s\in\mathbb R}|P(s)|\le e^{-2u^{3/4}} .
\end{equation}
Indeed, partition a period into a fixed number of equal intervals of length $h<b/8$. One interval contains a subset of length at least $hu^{-K}$ where $|P|\le e^{-v}$, initially $v=u/2$. Select $m=\lfloor v/(100(K+1)\log u)\rfloor$ nodes there separated by $hu^{-K}/(3m)$, successively removing neighborhoods of this radius. On the interval and its next neighbor, Lagrange interpolation and its real remainder give
\[
 |P|\le m(6m u^K)^m e^{-v}+e^{\sqrt u}(2h/b)^m .
\]
The remainder uses $|P^{(m)}|/m!\le b^{-m} e^{\sqrt u}$ on the real axis by Cauchy's estimate. Whenever $u^{4/5}\le v\le u$, the right side is at most $\exp[-v/(1000(K+1)\log u)]$ for sufficiently large $u$. Continue with this smaller exponent on the entire next interval. There are only a fixed number of steps, and $u$ divided by any fixed power of $\log u$ eventually exceeds $u^{4/5}$. This proves \eqref{eq:propagate}.

Take $0<\gamma<\min(1,c_1/4)$ and define
\[
 p(u)=\sup\{\Pr(f\le e^{-u}): f\text{ in the family at size }n,\ \gamma n\ge u\},
\]
with supremum zero for an empty set. Lemma~\ref{lem:rotation} implies $p(u)\to0$, since otherwise one could extract a violating sequence with sizes and thresholds increasing to infinity. For $u\le\gamma n$, stationarity gives $\Pr(f\le e^{-u})$ as the expected fraction of the circle where $Z\le e^{-u}$. The expected fraction where $|Z-P|>e^{-u}$ is $O(e^{2u-c_1 n})$ and the strip bound fails with probability $O(e^{-2\sqrt u})$. Thus this expectation is at most $2u^{-K}$ plus the probability that the fraction of the circle where $Z\le e^{-u}$ is at least $2u^{-K}$. By Markov's inequality the fraction where $|Z-P|>e^{-u}$ exceeds $u^{-K}$ only with probability $O(u^Ke^{2u-c_1n})$. Outside that event, and where the strip bound holds, a set of normalized measure at least $u^{-K}$ remains on which $|P|\le2e^{-u}$, so \eqref{eq:propagate} applies. On that event, except for the errors $|Z-P|>e^{-u}$ at $0,\pi/2$, both independent endpoint values of $Z$ are at most $e^{-u^{3/4}}$. We conclude
\[
 p(u)\le C_K u^{-K}+p(u^{3/4})^2 .
\]
For $K>1$, set $r(x)=-\log(2p(e^x))$. For all sufficiently large $x$, $r(x)\ge1$ and
$r(x)\ge\min\{(K-1)x,2r(3x/4)\}$.
After iterating until the argument reaches a fixed large interval, the linear terms have all been multiplied by powers of $3/2$, and the last term is bounded below by a constant times $x^{\log2/\log(4/3)}$. Hence $r(x)\ge(K-1)x$ eventually. Choosing $K>q+2$ and integrating the tail up to $\gamma n$ proves the moment bound there. Beyond $\gamma n$ up to $Bn$ use monotonicity of the tail for the individual $f$ and the bound at $\gamma n$.
\end{proof}

\subsection{What changing one row can affect}

Fix a small $\eta>0$. Hold all entries fixed except the $i$th row $G$ of $A$. We claim that, outside an event in the fixed data of probability $C_\eta e^{-c_\eta n}$, the following implication holds. If $M=\mathbb E_G N_n\ge e^{\eta n}$, then $f=N_n/M$, as a function of $G$, satisfies Lemma~\ref{lem:logrotation} uniformly in these data. The same holds for a row of $B^\top$.

Discard for the moment all support pairs of size $k<\delta n$, choosing $\delta$ so small that there are at most $e^{\eta n/4}$ such pairs for large $n$. For a remaining label $a=(I,J)$ put $I_0=I\setminus\{i\}$. If $i\notin I$, this just means $I_0=I$. The equations of equality among the rows $I_0$ define a subspace $V_a$ of directions supported on $J$. Almost surely its dimension is two when $i\in I$ and one otherwise, by the rank of Gaussian differences. It is uniform in that dimension on $J$, and is independent of the other rows outside $I_0$ apart from the unrevealed $G$. These assertions concern the marginal law for each label, with no independence between labels.

We need a uniform separation estimate for these subspaces. There are constants $r>0$ and $C_0<\infty$ such that, outside an event of probability $C_\eta e^{-c_\eta n}$, $\|A_{-i}\|_{\rm op}\le C_0\sqrt n$, and each $a$ has at most $e^{\eta n/4}$ other labels $a'$ (including itself in the bound) with
\begin{equation}\label{eq:spaceclose}
 \|P_{V_a} P_{V_{a'}}\|_{\rm op}>1-r^2/2 .
\end{equation}
Here $A_{-i}$ omits row $i$ and $P_V$ is orthogonal projection. The operator bound follows by a union bound on $1/4$-nets of the two unit spheres of sizes at most $9^n$, using normal tails for each fixed bilinear form. Approximating both vectors costs a factor at most two. To verify the rest, take $h=\lceil\epsilon n\rceil$ with $\epsilon>0$ small, and for each $V_a$ take an $r$-net of at most $(3/r)^2$ points on its unit sphere using a uniformly oriented orthonormal basis. This auxiliary random orientation makes each fixed net point uniform on the sphere on $J$, independent of the other revealed rows outside $I_0$. If $D\subseteq J$ has $h$ elements and $y$ is such a net point, then
\[
 \Pr\{\|y_D\|\le2r\}\le e^{-20n}+(C r/\sqrt\epsilon)^h .
\]
Indeed represent $y$ by a normalized standard Gaussian, bound its unnormalized length by $20\sqrt n$ except with probability $e^{-20n}$, and use $\Pr\{\chi_j\le b\}\le(\sqrt{\exp(1)}\,b/\sqrt j)^j$ by exponential Markov. For any $D$ of $h$ revealed rows outside $I_0$, the distance of $A_D y$ from the line of constant vectors is $\chi_{h-1}$ conditional on $y$. The chance it is at most $2C_0 r\sqrt n$ is at most $(C' r/\sqrt\epsilon)^{h-1}$. A union bound over at most $2^{3n}(3/r)^2$ choices in each estimate excludes these events for small enough fixed $r$. The constants are chosen in this order: first $C_0$ for the operator bound, then $\epsilon<\delta$, small in terms of $\eta$, for the count of neighboring labels below, then $r$ small in terms of $\epsilon$ and $C_0$.

If \eqref{eq:spaceclose} holds, there are unit vectors in the two subspaces at distance less than $r$, choosing signs appropriately. A net point in the first is within $2r$ of the second vector. Therefore $|J\setminus J'|<h$ by the coordinate estimate and $|I'_0\setminus I_0|<h$ by the row estimate, since the second vector has constant scores on $I'_0$. The reverse differences also have size below $h$. Thus for each $a$ there are at most $2(\sum_{j\le 2h}\binom nj)^2\le e^{\eta n/4}$ possible $a'$ for sufficiently small $\epsilon$. The conclusion is about the subspaces themselves, so its failure probability is bounded by the joint failure probability including the auxiliary orientations.

For each label let $D_a$ be its successful event in the projected coordinate $P_{V_a}G$ and let $p_a$ be its probability. The opposite matrix's condition is fixed. If $i\notin I$, $D_a$ is empty or a half-line determined by the unique positive unit direction and the outside test. The threshold is bounded in absolute value by $C_0\sqrt{2/\delta}$, using the common score on $I_0$. If $i\in I$, impose positivity and all revealed outside inequalities on the unit circle of $V_a$. The result is empty or a single open arc of length $\ell\le\pi/2$, since the homogeneous inequalities cut out a convex cone in the positive orthant. Write $b_a=P_{V_a}(|I_0|^{-1}\sum_{j\in I_0}A_j)$, regarding rows as vectors. Then $\|b_a\|\le C_0\sqrt{2/\delta}$. The remaining equation asks that $P_{V_a}G-b_a$ be perpendicular to a point of the arc. Thus $D_a$ is a translated double sector of angular width $\ell$ in each direction, up to a null set. In this case $p_a$ is bounded above and below by constant multiples of $\ell$ by integration in polar coordinates around $b_a$ (for the lower bound use radii between one and two). In the nonempty half-line case it is bounded below by a positive constant. In particular, for each fixed $c>0$,
\[
 \int_{D_a} e^{-c\|x\|^2}\,dx\le C_{c,\eta}p_a
\]
in orthonormal coordinates of $V_a$.

For a pair outside \eqref{eq:spaceclose}, choose orthonormal bases for $V_a,V_{a'}$ and let $B$ be the matrix of cross inner products. The joint law of the two projected rows from correlated Gaussian inputs has covariance
\[
 I+t\begin{pmatrix}0&B\\ B^\top&0\end{pmatrix}.
\]
The eigenvalues are $1+t\lambda_j$ with $|\lambda_j|\le1-r^2/2$. Choosing $r<1$, the Gaussian density extends analytically to $|t|<1+r^2/4$, using the square roots positive at zero. Its modulus there is at most $C_r\exp(-c_r(\|x\|^2+\|y\|^2))$ since the real parts of $(1+t\lambda_j)^{-1}$ are uniformly positive. It follows that the integral over $D_a\times D_{a'}$ is holomorphic there and bounded by $C_\eta p_a p_{a'}$. Sum these integrals divided by $M^2$ to obtain the desired uniformly bounded analytic approximant. For real $|t|\le1$, omitted pairs involving a small support cost at most $2e^{\eta n/4} M/M^2$, since their joint probabilities are at most the other marginal. Pairs in \eqref{eq:spaceclose} cost at most $e^{\eta n/4} M/M^2$ by the same argument and the neighbor bound. This proves the claim.

\begin{proof}[Proof of Theorem~\ref{th:logcon}]
Set $F=\max(\log N_n,\eta n)$, choosing $0<\eta<s_*/4$ by Theorem~\ref{th:sharp}. For each block $G$ among the $2n$ independent rows of $A,B^\top$, write $H_G=\max(\log\mathbb E_G N_n,\eta n)$, which is independent of that block. Markov gives $\Pr_G(F>H_G+u)\le e^{-u}$. When the conditional mean is below $e^{\eta n}$ the negative part of $F-H_G$ is zero. Otherwise apply Lemma~\ref{lem:logrotation} with $B=2\log2+1$, since $1\le N_n\le4^n$ almost surely. The exceptional fixed data cost at most $C_\eta e^{-c_\eta n}$ times a polynomial. Therefore for every $p$,
\[
 \sup_{n,G}\mathbb E|F-H_G|^{2p}<\infty .
\]

Expose the independent blocks successively and let $D_j$ be the resulting Doob martingale differences of $F$. The contribution of $H_G$ to the difference at its own block is zero by independence of the fresh block from all other data. Conditional Jensen therefore bounds $\|D_j\|_{2p}$ by $2\|F-H_G\|_{2p}$ uniformly. Write $S_j=\sum_{i\le j}D_i$, $R=\max_{j\le2n}\|S_j\|_{2p}$. Expand $\mathbb E S_j^{2p}$ around $S_{j-1}$, dropping the first-order term by conditional centering. By H\"older the resulting increment is at most $C_p(1+R^{2p-2})$. Summing up to the maximizing index gives $R^{2p}\le C_p n(1+R^{2p-2})$, hence $\mathbb E|F-\mathbb EF|^{2p}\le C_p n^p$.

The lower theorem implies $\mathbb EF\ge 2\eta n$ for large $n$, so $\Pr\{F=\eta n\}\le C_p n^{-p}$ by the just-proved moment bound. Since $0\le F-\log N_n\le\eta n\,{\bf1}_{F=\eta n}$, removing the floor costs $O(n^p)$ in the $2p$th moment as well (the implied constant depends on $p$). This proves the theorem. Apply Markov with $2p\delta>1$ and Borel--Cantelli for the almost sure assertion.
\end{proof}
\subsection{Completion of the count theorem}
\begin{proof}[Proof of Theorem~\ref{main}]
Lemma~\ref{amp:cert} gives a scalar solution meeting \eqref{site:at}, with $0<p<1/2$. Its parameters are inside Theorem~\ref{scalar:thm}, so \eqref{site:pair} holds. Theorem~\ref{th:sharp} now gives the lower bound $s_*-\epsilon$ with probability tending to one for every $\epsilon>0$. For the upper bound, the normalization in Section~\ref{sharp:sec} gives $S_*=s_*$. Lemma~\ref{global:lemma} and Theorem~\ref{sharp:thm} bound the normalized log count by $s_*+\epsilon$ with probability tending to one. This proves convergence in probability. The bound $0\le n^{-1}\log N_n\le\log 4$ implies convergence of all finite moments and convergence in every finite $L^p$. In particular the normalized expected log count converges to $s_*$. Theorem~\ref{th:logcon} gives almost sure convergence by summable tail bounds for the deviations from that expectation. These implications do not depend on independence across game sizes.
\end{proof}
\section{A smooth integral equivalent at exponential scale}\label{sec:smoothing}

One can remove both the exact score constraints and the random determinants from the problem of finding a limit. The order of limits in the following statement is important. The smoothing parameter is held fixed while the dimension grows.

For $0<\rho<1$, set $\sigma=\sqrt{1-\rho^2}$ and $\varphi_\sigma(a)=\varphi(a/\sigma)/\sigma$. For supports $I,J$ with $|I|=|J|=k\ge1$ and a payoff operator $M$ in the original unscaled convention define
\[
 B_\rho(M;I,J)=C_k\,\mathbb E_y\int_{\mathbb R}
 \prod_{i\in I}\varphi_\sigma(T-\rho M_i y)
 \prod_{i\notin I}\Phi\big((T-\rho M_i y)/\sigma\big)\,dT .
\]
As in \eqref{eq:rice}, $C_k=2^{-k}|S^{k-1}|\sqrt k\,c_{k-1}$ and $y$ is uniform on the positive part of the unit sphere on $J$. Put
\[
 \widehat Q_{n,\rho}=1+\sum_{k=1}^n\sum_{|I|=|J|=k}
       B_\rho(A;I,J) B_\rho(B^\top;J,I).
\]

\begin{theorem}\label{th:smoothing}
In the independent Gaussian bimatrix model,
\[
 \lim_{\rho\uparrow1}\limsup_{n\to\infty}
 \frac1n\mathbb E\big|\log N_n-\log\widehat Q_{n,\rho}\big|=0 .
\]
In particular $\lim_{\rho\uparrow1}\limsup_{n\to\infty}\mathbb E|n^{-1}\log\widehat Q_{n,\rho}-s_*|=0$.
\end{theorem}

\begin{proof}
Let $T_\rho$ average over replacing the two matrices by $\rho$ times themselves plus $\sigma$ times independent copies. We first compare $N_n$ with $T_\rho N_n$. Fix $0<\eta<s_*/4$ as in the proof of Theorem~\ref{th:logcon} and put $Q=N_n+e^{\eta n}$. Apply the averaging successively to the $2n$ independent row blocks of $A,B^\top$. Immediately before a step on block $G$, condition on all the original blocks except $G$. The current averaged function $g(G)$ is $Q$ averaged over a probability law on realizations of the other blocks, independent of $G$. Let $M=\mathbb E_G g\ge e^{\eta n}$ and $f=g/M$.

The one-row argument from Theorem~\ref{th:logcon} applies also to this mixture. Here are the details establishing uniformity. The exceptional probability in the subspace estimates can be taken below $e^{-10n}$ by increasing $C_0$ and decreasing $r$, since the small-ball powers are linear in $n$ and the term $2^{3n}e^{-20n}$ has ample slack. The unconditional law of the other blocks after any previous averaging steps is still the original independent Gaussian law. Thus, except on an event of probability at most $e^{-5n}$ in the conditioning data, the mixing measure gives mass at most $e^{-5n}$ to bad realizations by Markov. Their contribution to the mean of the count is at most $4^n e^{-5n}$.

In the second moment kernel take independent samples of the other blocks from the mixing measure. At a fixed label subspace $V$ of the first sample, the number of large-support subspaces $W$ of a good second sample with
$\|P_VP_W\|_{\rm op}>1-r^2/128$
is at most $C_r e^{\eta n/4}$. Indeed, take an $r/8$-net on the unit sphere of $V$, of cardinality bounded in terms of $r$ alone. Each such $W$ has a unit vector within $r/4$ of a net point. Two assigned to the same net point satisfy \eqref{eq:spaceclose} within the second sample, which proves the claim. Consequently the total discarded contribution to the normalized kernel, for real $|t|\le1$, is at most
\[
 C_r(e^{\eta n/4}+4^n e^{-5n})/M .
\]
Here the constant baseline terms are retained exactly. On all remaining pairs the same projected Gaussian density argument as before gives an analytic integral bounded by a constant times the two marginal probabilities on a fixed disk of radius larger than one. Integrating the bounds over the two mixing samples gives a uniformly bounded analytic approximant with exponentially small error. The estimates depend only on $\eta$ and are independent of the step, $\rho$ and the good conditioning data.

Write $K$ for the normalized kernel of this $f$. By the Cauchy derivative bound on the approximant, the single-block averaging operator $T_\rho^{G}$ satisfies
\[
 \mathbb E_G|T_\rho^{G} f-f|^2\le2(K(1)-K(\rho))
 \le C_\eta(1-\rho)+C_\eta e^{-c_\eta n}.
\]
Both $f$ and $T_\rho^{G} f$ have uniformly bounded second moments. Their logarithms have uniformly bounded second moments too. For the negative part use Lemma~\ref{lem:logrotation} and $f\ge e^{-Cn}$ from the baseline. For the averaged variable use convexity of $x\mapsto(-\log x)_+^2$ and invariance of the Gaussian marginal. For $0<b<1$, restrict first to both variables at least $b$, where the logarithm is $1/b$-Lipschitz. On the complementary event use Cauchy--Schwarz and the second moment bounds for the logarithms. This gives
\[
 \mathbb E_G|\log T_\rho^{G} g-\log g|
 \le C_\eta b^{-1}\sqrt{1-\rho+e^{-c_\eta n}}+C_\eta/|\log b| .
\]
The exceptional conditioning data cost $O(n e^{-5n})$ in expectation. Sum the $2n$ estimates, divide by $n$, let $n\to\infty$, then $\rho\uparrow1$, then $b\downarrow0$. The baseline can be removed on both sides. Indeed
\[
 \mathbb E\log(1+e^{\eta n}/T_\rho N_n)
 \le\mathbb E\log(1+e^{\eta n}/N_n)=o(n)
\]
by convexity of $x\mapsto\log(1+e^{\eta n}/x)$, the exponential lower theorem and $N_n\ge1$.

It remains to remove the determinants for each fixed $\rho<1$. For given $I,J,y$ let $U$ be the tangent frame and $H$ an orthonormal frame for the complement of the constant vector in $\mathbb R^k$. The exact integral for $T_\rho N_n$ is the displayed formula for $\widehat Q_{n,\rho}-1$ with each integrand multiplied by
\[
 D(R)=\frac{\mathbb E_G|\det(\rho R+\sigma G)|}{c_m},
 \qquad R=H^\top M_I U,\qquad m=k-1 ,
\]
where $G$ is a fresh iid standard normal matrix of order $m$ and $D=1$ if $m=0$. This is the same change of variables as \eqref{eq:rice}, now applied to the fresh noises. Their tangent entries are independent of their score entries since $U^\top y=0$. The fixed matrix $M$ here is $A$ or $B^\top$. Under its original law, $R$ has independent standard normal entries for each fixed support and direction.

For every fixed $p>0$,
\begin{equation}\label{eq:smoothed-det}
 \mathbb E_R[D(R)^p+D(R)^{-p}]\le C_{\rho,p}(1+m)^{C_{\rho,p}} .
\end{equation}
For $p\ge1$ the positive moment follows by Jensen from the product of independent chi lengths for an iid Gaussian determinant. To see the inverse moment bound, fix an integer $l>p$. If $m\le l$, shifted Gram--Schmidt gives $D\ge\sigma^m$. Otherwise keep the first $m-l$ columns of $\rho R+\sigma G$, of volume $V$, and integrate the remaining columns first. Their expected volume factor is at least $\sigma^l c_l$ by the shifted distance argument used in Section~\ref{sec:sharp}. Hence
\[
 \mathbb E_R D^{-p}
 \le \sigma^{-lp}\prod_{j=l+1}^m (\mathbb E\chi_j)^p\mathbb E\chi_j^{-p}
\]
by Jensen applied to the conditional expectation of $V$. The unconditional volume uses distances of dimensions $m,m-1,\ldots,l+1$. The factors displayed and their positive moment counterparts are $1+O_p(1/j)$ by the gamma formula $\mathbb E\chi_j^s=2^{s/2}\Gamma((j+s)/2)/\Gamma(j/2)$ and Stirling. This proves \eqref{eq:smoothed-det}, including smaller positive powers by Jensen.

The integral in $T$ at a fixed direction without the determinant, including $C_k$, is at most $\sqrt k(2\sigma)^{1-k}$. Bound all but one active density by its maximum and integrate the last one. Thus all support pairs together carry at most $e^{C_\rho n}$ before determinant factors. At each pair of fixed directions let $D_1,D_2$ be the two factors. For each $\epsilon>0$, the expectation of $(1+D_1D_2){\bf1}_{|\log(D_1D_2)|>\epsilon n}$ is bounded by $C_{\rho,p}(1+n)^{C_{\rho,p}} e^{-p\epsilon n}$ for arbitrary fixed $p>0$, by \eqref{eq:smoothed-det} at powers up to $p+1$ and independence. Choose $p\epsilon>C_\rho+1$. After integration and summation the discarded terms in the two counts have expected total $o(1)$. On the other terms the multiplier lies between $e^{-\epsilon n}$ and $e^{\epsilon n}$. Adding a baseline one to both counts therefore gives
\[
 \mathbb E|\log(1+T_\rho N_n)-\log\widehat Q_{n,\rho}|\le\epsilon n+o(1).
\]
Let $\epsilon$ decrease to zero and use $T_\rho N_n\ge1$. This completes the proof.
\end{proof}

\begin{corollary}[Upgrading subexponential probabilities]\label{th:upgrade}
For every $\delta>0$ there exists $c_\delta>0$ such that for all large $n$,
\[
 \Pr\{\log N_n\ge \mathbb E\log N_n+\delta n\}\le e^{-c_\delta n}.
\]
Consequently if $s$ is fixed and $\Pr\{N_n\ge e^{sn}\}\ge e^{-o(n)}$, then for every $\delta>0$ we have $\Pr\{N_n\ge e^{(s-\delta)n}\}\to1$. Both assertions apply also along subsequences.
\end{corollary}

\begin{proof}
Choose fixed $0<\rho<1$ close enough to one that
$\mathbb E\log T_\rho N_n\le\mathbb E\log N_n+\delta n/4$
for large $n$, by the first part of the preceding proof. The function $\log T_\rho N_n$ of the original Gaussian input is Lipschitz with constant at most
$(\rho/\sigma)\sqrt{2n\log4}$.
Indeed, writing $X$ for the input and $G$ for the fresh noise, differentiation of the Gaussian convolution gives gradient $(\rho/\sigma)\mathbb E_* G$, where the tilted noise density relative to standard Gaussian is
$N_n(\rho X+\sigma G)/(T_\rho N_n)(X)$. Its relative entropy is at most $n\log4$ by $1\le N_n\le4^n$ almost everywhere. It is at least $\|\mathbb E_*G\|^2/2$, by nonnegativity of relative entropy against a Gaussian with the tilted mean and identity covariance.

Let $A$ be the event in the first display and $p=\Pr(A)>0$. Since $0\le T_\rho{\bf1}_A\le1$ and its mean is $p$, with probability at least $p/2$ we have
$T_\rho N_n\ge(p/2)\exp(\mathbb E\log N_n+\delta n)$.
Either $p/2<e^{-\delta n/4}$, or this forces $\log T_\rho N_n$ at least $\delta n/2$ above its mean. Gaussian concentration proves the first assertion. For the second, the first assertion forces $\mathbb E\log N_n\ge(s-\delta/2)n$ eventually, and Theorem~\ref{th:logcon} finishes the proof.
\end{proof}
\section{Discussion and scope}\label{sec:discussion}

\subsection{Where the difference between the two rates comes from}

The gap $\beta-s_*\simeq0.00439527$ has a precise interpretation. Pooling equilibria changes the distribution of games. To measure the change from the point of view of an ordinary game, let $D_{\rm KL}(P\|Q)=\mathbb E_P\log(dP/dQ)$ denote relative entropy. Write $\mathsf P_n^{\mathcal G}$ and $(\mathsf P_n^{\rm pool})^{\mathcal G}$ for the distributions of the quality vector under the two sampling rules.

\begin{proposition}[Effect of the quality vector]\label{prop:information}
Under Theorem~\ref{main} and the conditional-mean result of \cite{A},
\begin{align*}
 \frac1nD_{\rm KL}(\mathsf P_n\|\mathsf P_n^{\rm pool}) &\longrightarrow \beta-s_*,\\
 \frac1nD_{\rm KL}\big(\mathsf P_n^{\mathcal G}\|(\mathsf P_n^{\rm pool})^{\mathcal G}\big)
 &\longrightarrow \beta-s_c .
\end{align*}
The remaining conditional relative entropy per action, averaged under the ordinary quality distribution, tends to $s_c-s_*$.
\end{proposition}

\begin{proof}
Write $m_n=\mathbb E[N_n\mid\mathcal G_n]$. The two likelihood ratios of the pooled law to the ordinary law are $N_n/\mathbb E N_n$ and $m_n/\mathbb E N_n$, respectively. Taking the ordinary expectation of their negative logs gives the two assertions, using $0\le n^{-1}\log m_n\le\log4$ for the passage to expectations. Given the qualities, the likelihood ratio becomes $N_n/m_n$. Its negative log expectation gives the difference.
\end{proof}

Using the reported interval for $s_c$, the quality vector accounts for about $58\%$ of this relative entropy at exponential scale. This calculation formalizes the numerical comparison in \cite{A}. The remainder is positive even after the quality vector is fixed. The Gaussian projections in the proof include information about scores against nonuniform directions.

There is also a consequence for exceptionally large counts. Fix $0<\delta<\beta-s_*$. The ordinary game belongs to $\{L_n\le s_*+\delta\}$ with high probability. Under the pooled law the same event has probability at most
\[
 \exp\{-n(\beta-s_*-\delta)+o(n)\}
\]
by bounding $N_n$ on that event. Thus games outside a set of ordinary probability tending to one carry nearly the entire expected count. Corollary~\ref{th:upgrade} further bounds the ordinary probability of the upper tail exponentially.

\subsection{Verification and limitations}\label{sec:verif}

The scalar check isolates one solution by contraction. The pair check covers a continuum of correlations by interpolation and endpoint estimates. The local curvature and global cover establish a strict bound away from the stationary point. No global uniqueness of the scalar solution is required.

\smallskip
\noindent{\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{.236\linewidth}p{.385\linewidth}p{.32\linewidth}@{}}
\toprule
Program & Mathematical input & Reference run\\
\midrule
\texttt{gauss\_check.py} & Legendre roots and weights & Nine orders, 8 through 64\\
\texttt{exterior.py} & Support, score and direction bounds & Exponents below $0.2771$\\
\texttt{rs\_root.cpp} & Local scalar solution & Stability factor $<0.575795$\\
\texttt{scalar.cpp} & Pair inequalities & Both tests passed\\
\texttt{local.cpp} & Curvature on a cube & Upper pivots below $-0.035$\\
\texttt{verify.cpp} & Bounds off the local cube & $13{,}483$ vertices checked\\
\bottomrule
\end{tabular}\par}
\smallskip

The programs use rational arithmetic, directed rounding with MPFR \cite{MPFR}, and explicit numerical error bounds. In particular, the global expectations use the bounds in Section~\ref{uq:sec}. Ordinary floating-point searches only propose admissible multipliers. The largest bound for boxes closed by interpolation was less than $0.138624511$, compared with $0.13862455787$ from half the lower endpoint of Theorem~\ref{main}. No box remained unresolved. The margin is small, and a second, separately written implementation of this cover would be a useful further check.

Two analytic points are the most delicate. In Section~\ref{tap:sec}, the absolute determinant estimate has to hold uniformly along the deformation, including its last point. In Section~\ref{sec:sharp}, the conditional pair estimates must be uniform as the two copies of the Gaussian noise become identical. The programs do not establish these implications. \ifcheckedproof The proof is not machine-checked in full and has not been peer reviewed.\else The proof proposal is neither machine-checked in full nor peer reviewed.\fi

\subsection{Open questions and conclusion}

Extending the result to non-Gaussian payoffs would require a substitute for the independent matrix left after Gaussian projection. Correlated payoffs would couple the two best-response conditions. Both cases remain outside the present analysis.

The moment estimates in Section~\ref{sec:concentration} give an upper bound of order $n$ on the variance of the logarithm. The order of the actual variance and a possible limiting distribution of the centered logarithm remain open in this analysis. The empirical law of one equilibrium also leaves open the joint law of two equilibria sampled from the same game. The pairs in the proof use weights and an auxiliary conditioning, so interpreting their overlaps as those of two uniformly selected equilibria would require an additional argument.

The two predictions in \cite[\S2]{MB} have a common explanation in the \ifcheckedproof proof\else proposed proof\fi. The weighted count supplies enough exact equilibria. Strictness in the upper bound then singles out the support share of a typical one. Pooling makes both the count rate and the support share larger.

\paragraph{Programs.}
The programs, their saved outputs and the commands that run them are described in Section~\ref{sec:howdone}. The plot is illustrative. The numerical proof uses no certificate from \cite{A,S}.

\section{How this work was carried out}\label{sec:howdone}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, \mbox{Astra~6.3} (OpenAI) and \mbox{Claude Fable~5.2} (Anthropic), along with his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the AI systems were used to derive and check the proofs, to write the programs, to run the computations and to draft the text. The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, Claude Fable 5.2, which checked the arguments separately and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} \emph{Proved in the text:} Lemma~\ref{lem:rotation}; Theorem~\ref{tap:transfer} with Lemma~\ref{tap:det}; Theorem~\ref{th:sharp}, a lower bound under the scalar conditions \eqref{site:root}, \eqref{site:at} and \eqref{site:pair}; Theorem~\ref{sharp:thm}, a sufficient condition for the upper bound; the error bounds used by the programs (Sections~\ref{amp:root}, \ref{scalar:sec}, \ref{local:sec}, \ref{sec:global} and~\ref{uq:sec}); and the deductions of Theorems~\ref{main}, \ref{th:summaryprofile} and~\ref{th:empirical} from the computer-assisted steps. Theorem~\ref{th:logcon} with Lemma~\ref{lem:logrotation}, Theorem~\ref{th:smoothing} and Corollary~\ref{th:upgrade} are proved in the text; they use the lower bound of Theorem~\ref{main} and, through it, the same computations. \emph{Proved with computer assistance:} Lemma~\ref{amp:cert}, the existence and enclosure of the scalar solution, its stability factor and the enclosure of $s_*$ (\texttt{rs\_root.cpp}); Theorem~\ref{scalar:thm}, the pair inequalities (\texttt{scalar.cpp}); Lemma~\ref{local:lemma}, the curvature on a cube (\texttt{local.cpp}); Lemma~\ref{global:lemma}, the cover of the remaining domain (\texttt{verify.cpp} with \texttt{upperquad.hpp} and \texttt{field.hpp}); the support, score and direction comparisons of Sections~\ref{sec:cert} and~\ref{sharp:sec} (\texttt{exterior.py}); and the quadrature nodes and weights in \texttt{gl.hpp} (\texttt{gauss\_check.py}). Theorems~\ref{main}, \ref{th:summaryprofile} and~\ref{th:empirical} rest on these computations. \emph{Proved given a result of an earlier paper:} Proposition~\ref{prop:information}, which takes the conditional-mean result of \cite{A} as a hypothesis. \emph{Illustration only:} Figure~\ref{fig:means} (\texttt{figure.py}).

\textbf{Limits:} The model has two players with $n$ actions each and independent standard Gaussian payoffs; non-Gaussian and correlated payoffs are not covered. The computer-assisted steps are interval computations with directed rounding (GNU MPFR), rational arithmetic and error bounds proved in the text; they are not formal proofs. The programs establish the stated inequalities under their arithmetic and analytic assumptions (IEEE-754 binary64 arithmetic with rounding to nearest, correctly rounded square roots, gradual underflow and no reassociation of floating-point operations); they do not check the probabilistic arguments, the symbolic reductions or the error proofs. The margin of the global cover is small: the largest bound is below $0.138624511$, against $0.13862455787$. The two most delicate analytic points are the uniform determinant estimate along the deformation of Section~\ref{tap:sec}, including its last point, and the uniformity of the conditional pair estimates of Section~\ref{sec:sharp} as the two copies of the Gaussian noise become identical. Global uniqueness of the scalar solution is not proved; the proof does not need it. The order of the variance of $\log N_n$ and a limit law of the centered logarithm are open. Theorem~\ref{th:empirical} concerns the empirical law of one uniformly chosen equilibrium; the joint law of two equilibria of the same game is open. The proof is not machine-checked in full.

{\sloppy\textbf{Programs and saved outputs:} The programs and their saved outputs are at \url{\repourl}, in the folders \texttt{code} and \texttt{results}; the file \texttt{README.md} there gives the command for each program, the environment and the run times, and \texttt{run\_all.sh} compiles and runs all of them. The C++ programs use C++17, OpenMP and GNU MPFR; the Python programs use the standard library only. The table in Section~\ref{sec:verif} lists the programs and what each one checks.\par}
\clearpage
\begingroup
\small
\raggedright
\setlength{\parskip}{1pt}

\endgroup
\end{document}